\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{hyp}[thm]{Hypothesis}
\newtheorem{example}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}

\title[Integral Tate classes for mirror quintics]{Integral Tate classes and intersection pairings\\ on products of mirror quintics}
\hypersetup{pdftitle={Integral Tate classes and intersection pairings  on products of mirror quintics},pdfauthor={Santiago Pineda Montoya}}
\begin{document}
\begin{abstract}
For the split toric mirrors of the Dwork pencil at nonzero smooth rational parameters, we derive an integral cycle basis on every product from Pineda Montoya's simultaneous arithmetic monodromy theorem. The same list gives bases in all codimensions over every number field, at each coefficient prime covered by that theorem. Two unitriangular minors establish saturation even at primes where the intersection pairing of these cycles is singular modulo the prime. We determine the primes of imperfect duality and the complete primary group when a prime at least five first occurs. Under the same monodromy input, the exponent of the duality cokernel determines the exact denominator for equivariant extraction of cycle coordinates. For a fixed smooth projective auxiliary variety we bound the number of exceptional parameters uniformly in the coefficient prime, using four consecutive Hodge numbers. Taking OpenAI's period orbit theorem as input, we also obtain integral Hodge surjectivity on the mirrors and an integral Hodge transfer theorem for complex auxiliaries with torsion-free cohomology. We construct Chow projectors on the original quintic, determine the denominator of the invariant middle projector, and treat good mirror reductions with maximal Frobenius torus. We compute all elementary divisors of the Frobenius graph inclusion in arbitrary powers when subtracting a scalar and dividing by a power of the coefficient prime gives a residually cyclic matrix. At a fixed coefficient prime different from the residue characteristic, the torus hypothesis and cyclicity of residual Frobenius at each repeated label suffice for integral Tate in all such products. The key matching rank formula holds in every even dimension over every field, including characteristic two. We also obtain algebraicity and extension of rational Tate classes on open ordered configuration spaces.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
\subsection{The index problem}
Consider the smooth split toric model $W_t$ of the mirror of
$D_t=\{\sum_{j=1}^5x_j^5=5t\prod_{j=1}^5x_j\}\subset\PP^4$,
with the fan of Pineda Montoya, \emph{Simultaneous arithmetic monodromy and Tate classes for rational mirror quintics} \cite[\S2]{PM}. An arithmetic label is
$t\in\Q\setminus\{0,1\}$. The value zero is smooth but has a different monodromy group. For distinct arithmetic labels let
$X=\prod_t W_t^{m_t}$, with $m_t\ge1$. Choose an embedding $\overline\Q\hookrightarrow\C$.
Theorem~B of that work identifies the rational Tate algebra in all degrees by generators. Passing to integral coefficients raises a question even when the target is torsion-free. Do the cycles in
\cite[Theorem~B]{PM} leave a nontrivial finite index? An inverse Lefschetz map built from a chosen polarization can introduce primes, and a rational invariant-theory argument can lose track of the lattice.

\begin{hyp}[Joint monodromy]\label{input}
Let $S$ be the set of distinct labels of $X$ and $G_{\ell,S}$ the Zariski closure of the Galois action on
$\bigoplus_{t\in S}V_t$, where $V_t=H^3_{\mathrm{\acute et}}(W_{t,\overline\Q},\Q_\ell)$. For this tuple and coefficient prime we assume the first inclusion in
\[
 \prod_{t\in S}\Sp(V_t)\ \subseteq\ G_{\ell,S}^{\circ}\
 \subseteq\ \left\{(g_t)\in\prod_{t\in S}\mathrm{GSp}(V_t):
        \nu(g_t)=\nu(g_s)\ \text{for all }s,t\right\}.
\]
The second follows from cup product into $\Q_\ell(-3)$. The common multiplier $\nu$ on Galois elements is $\chi_\ell^{-3}$ for the cyclotomic character $\chi_\ell$.
We invoke \cite[Theorem~A]{PM} for this assertion, including when it is needed at every prime. Restricting to a finite extension preserves the identity component.
\end{hyp}
We take the arithmetic input as given. No assertion about the residual image is needed.
An integral Tate class here is a Galois-fixed class in twisted geometric
$\Z_\ell$-cohomology. We use the cycle map from the Chow group tensored with $\Z_\ell$.
For a fixed tuple and a single coefficient prime all arithmetic conclusions concern that prime. Simultaneity in the prime requires Hypothesis~\ref{input} at every prime unless an explicit argument changes primes. Indeed the Zariski closure of the image of a finite-index subgroup has the same identity component, since finitely many translates of the smaller closure cover the larger one and have the same dimension.
On the Hodge side we distinguish rational algebraicity from the saturation of the algebraic lattice.

Put $D=\dim X=3\sum_{t\in S}m_t$. Let $P^a(X)$ denote the part in degree $2a$ of the unital integral Betti algebra generated by pullbacks of boundary divisors and diagonals between copies of the same fibre. Write $P_\ell^a(X)$ for its scalar extension to $\Z_\ell$, transported by comparison with twist $a$. We write $\Gamma_K=\operatorname{Gal}(\overline\Q/K)$ and use $\operatorname{Hdg}^{2a}_\Z(X)$ for the integral classes of type $(a,a)$.
\begin{introtheorem}\label{intro:A}
Suppose Hypothesis~\ref{input} holds at $\ell$. For every $0\le a\le D$ and every number field $K\subset\overline\Q$ one has
\[
 \mathrm{cl}_{\ell}\big(\CH^a(X_K)\otimes\Z_\ell\big)
 =P^a_\ell(X)=H^{2a}_{\mathrm{\acute et}}(X_{\overline\Q},\Z_\ell(a))^{\Gamma_K}.
\]
One list of cycles over $\Q$ gives bases at all primes satisfying this hypothesis. The assumption at one prime suffices for
\[
 \mathrm{cl}_{B}\big(\CH^a(X_\C)\big)=P^a(X),\qquad
 \operatorname{Hdg}^{2a}_\Z(X)/P^a(X)\ \text{free abelian}.
\]
Thus in each codimension the rational Hodge cycle map is surjective if and only if the integral one is.
\end{introtheorem}
The precise statements are Theorem~\ref{int:main}, Proposition~\ref{int:ring} and Corollary~\ref{int:hodge}. The Hodge equivalence uses Hypothesis~\ref{input} at just one prime and requires no assumption on periods. Combined with the conditional rational Hodge result of \cite[Theorem~E]{PM}, it gives integral Hodge surjectivity under the same period hypothesis. The mixed version below likewise upgrades \cite[Theorem~19.3]{PM} when the auxiliary cohomology is torsion-free.

There is a second index that is easy to mistake for the first. Pair a cycle with all cycles of complementary dimension. To extract its coordinates integrally by this operation, the resulting matrix must have unit determinant. A primitive vector in a unimodular lattice can have nonunit norm, even when it generates the entire fixed part. The next theorem measures this difference for arbitrary multiplicities.

\begin{introtheorem}\label{intro:B}
Put $N=\max_t\lfloor m_t/2\rfloor$, with $N=0$ for the empty product.
Define $\delta_X$ by the integral intersection pairing
\[
 \bigoplus_{a=0}^D P^{D-a}(X)\longrightarrow
 \bigoplus_{a=0}^D\operatorname{Hom}_{\Z}(P^a(X),\Z),
 \qquad \beta\longmapsto\left(\alpha\mapsto\int_X\alpha\cup\beta\right)
\]
on complementary summands. The group $C_X=\operatorname{coker}(\delta_X)$ is finite and
\[
 \{p:p\mid |C_X|\}=
 \begin{cases}
 \varnothing&N=0,\\
 \{2\}&N=1,\\
 \{2,5\}&N=2,\\
 \{p\ \text{prime}:p\le N+3\}&N\ge3 .
 \end{cases}
\]
If $p=N+3$ is prime and $p\ge5$, the $p$-part of the exponent is $p^h$, where $h$ counts the labels with $\lfloor m_t/2\rfloor=N$. Formula~\eqref{int:smith-series} gives every $p$-primary elementary divisor in each degree.
Under Hypothesis~\ref{input} at $\ell$ the $\ell$-part of the
exponent of $C_X$ is the least power of $\ell$ by which one must
multiply every integral cycle coordinate to extend it to a
$\Gamma_K$-equivariant functional on the full twisted cohomology,
for any number field $K$.
\end{introtheorem}
The computation of $C_X$ in Proposition~\ref{int:gram} is independent
of Hypothesis~\ref{input}. Its interpretation by equivariant maps
is given in \eqref{int:coordinate}. For example,
$\operatorname{rank} P^3(W_t^2)=2+2\cdot101^2+1=20405$,
where $P$ denotes the ring just described. For two distinct labels the last summand disappears. In the square the extra generator has self-intersection $-4$ and is primitive even at $2$. Thus a failure of perfect duality can coexist with integral surjectivity.

A mixed product brings both indices into play. On the cohomological side we can extend a primitive basis to an integral basis before taking coordinates. On the cycle side only a coordinate given by an algebraic correspondence automatically sends an algebraic class to another algebraic class. The exponent above controls the difference. To make this useful one must first rule out mixed rational invariants. We do so uniformly for a fixed auxiliary variety.
\begin{introtheorem}\label{intro:C}
Let $Y/K$ be smooth projective over a number field. Assume Hypothesis~\ref{input} for every finite tuple at every prime. There is a set $E(Y)\subset\Q\setminus\{0,1\}$ with
\[
             4|E(Y)|\le 1+\sum_i b_i(Y)
\]
such that, whenever $S\cap E(Y)=\varnothing$, one has
\[
 \mathrm{IT}_\ell(Y_L^b/L)
 \quad\Longleftrightarrow\quad
 \mathrm{IT}_\ell(X_L\times_L Y_L^b/L)
\]
for every finite $L/K$, every $b\ge1$, all $m_t$ and every $\ell$ for which $H^*_{\mathrm{\acute et}}(Y_{\overline K},\Z_\ell)$ is torsion-free. Here $\mathrm{IT}_\ell(Z/L)$ denotes surjectivity onto $\Gamma_L$-fixed classes with the codimension twist in all degrees. One can take $E(Y)=\varnothing$ if for every $i,a$ one has
\[
                \prod_{j=0}^3 h^{a+j,i-a-j}(Y)=0
\]
with out-of-range Hodge numbers set to zero.
\end{introtheorem}
See Corollary~\ref{int:coker}, Proposition~\ref{ext:aux} and Corollary~\ref{ext:pack}. We give a computable bound on the number of exceptions even for a disconnected weight spectrum. The rational auxiliary cases of \cite[Theorem~C and \S19]{PM} are prior inputs for comparison. The last sections record geometric applications and their coefficient restrictions.
The sharp Chow lifts of Proposition~\ref{aux:chow} extend to prime
degree. Section~\ref{bk:sec} identifies their subgroup geometrically.
It computes the integral torsion for every intermediate diagonal
quotient and proves potential integral Tate on each individual
resolved threefold, including its torsion classes.
The reduction problem has a separate integral difficulty. Distinct characteristic-zero roots can merge modulo the coefficient prime. For a cyclic operator with a single residual eigenvalue, the leading parts of the four graph classes are antidiagonal tensors. Theorem~\ref{red:nil} computes the rank of their products in every tensor degree over an arbitrary field. In characteristic two a restriction map on covariants replaces the unavailable projection by skew symmetrization. Its surjectivity follows from lifts of highest weight vectors given by products of principal minors. Theorem~\ref{aux:finite} gives a sufficient criterion using \eqref{aux:max} and cyclicity on the residual lattice. Proposition~\ref{prop:bounded} gives an exact root test for graph generation over a field of characteristic zero at prescribed multiplicities. We impose no semisimplicity assumption on that residual operator.

\begin{introtheorem}[Hodge transfer]\label{intro:D}
Use Hypothesis~\ref{input} at two for all finite lists and
OpenAI's period orbit theorem \cite[Theorem 7.3 and \S8.1]{Orbit}
on direct sums of the mirror third cohomologies and a Tate line.
Let $Y$ be smooth projective over $\C$ with torsion-free integral
cohomology. For some $E_B(Y)\subset\Q\setminus\{0,1\}$ with
$4|E_B(Y)|\le\sum_i b_i(Y)$, every $X$ with labels outside $E_B(Y)$
and every $b\ge1$ satisfy
\[
 \operatorname{Hdg}^{2j}_\Z(X\times Y^b)=
 \bigoplus_{a+c=j}P^a(X)\otimes_\Z\operatorname{Hdg}^{2c}_\Z(Y^b).
\]
Thus integral Hodge surjectivity in all codimensions on $X\times Y^b$
is equivalent to that on $Y^b$. In particular
$\operatorname{Hdg}^{2a}_\Z(X)=P^a(X)$ for every arithmetic list.
For $Y$ over a number field, taking the period input also on the
joint sum with $H^*(Y)$ allows the same exceptional set as in
Theorem~\ref{intro:C}.
\end{introtheorem}
\noindent\hyperref[proof:hodAux]{Proof in Section~\ref*{sec:hodAux}.}
This is a use of the stated result of a recent preprint. The
integral Tate theorem in characteristic zero does not use the
period input.

\begin{introtheorem}[Reduction and the index of graphs]\label{intro:E}
Let $Z_t$ be the simultaneous split good reductions over $\F_p$
of the factors of $X$. Suppose the four eigenvalues of geometric Frobenius on $H^3$ at each
label are two opposite pairs $\alpha_{ti},p^3/\alpha_{ti}$, $i=1,2$,
with $p$ and all $\alpha_{ti}$ multiplicatively independent modulo
torsion. Fix $\ell\ne p$. Write $L_t=H^3_{\mathrm{\acute et}}(Z_{t,\overline{\F}_p},\Z_\ell)$
and $F_t$ for geometric Frobenius on it. Suppose
that for every repeated label
\[
  \operatorname{End}_{\Z_\ell[F_t]}(L_t)\otimes\overline{\F}_\ell
       \text{ contains an operator with a cyclic vector.}
\]
Over every finite extension of $\F_p$, integral Tate at $\ell$ on
$\prod_t Z_t^{m_t}$ is then equivalent to integral Tate on the individual
squares of all repeated labels over that extension.
If $F_t=uI+\ell^a H$ with $u\in\Z_\ell^\times$, $a\ge1$ and $\bar H$
cyclic, on $2m$ middle slots of that label the products of
projected graphs of $1,F_t,F_t^2,F_t^3$ have elementary divisors
in the fixed lattice given by
\[
         \ell^{aj}\text{ with multiplicity }q_{m,j},
          \quad 0\le j\le3m,
\]
where $q_{m,j}$ is the rank of products over perfect matchings
of total degree $3m-j$, using $T_d=\sum_{i=0}^d(-1)^i e_i\otimes
e_{d-i}$ of degree $0\le d\le3$ on each pair in a basis
$e_0,e_1,e_2,e_3$ as in Theorem~\ref{red:nil}.
For any fixed list under Hypothesis~\ref{input} at one prime there
is a set of reduction primes of Dirichlet density $1/2$ on which
integral Tate at five holds over all finite extensions for all powers.
\end{introtheorem}
\noindent\hyperref[sec:smithF]{Proof in Section~\ref*{sec:smithF}}
and Corollary~\ref{cor:dense5}. The scalar depths $a$ can be
arbitrarily large on positive-density sets of reduction primes,
by Corollary~\ref{cor:deep}. The indices measure the specified
graphs and can differ from the indices of all algebraic classes.

\subsection{Relation with previous work}
Pineda Montoya \cite[Theorem~A]{PM} supplies the arithmetic input. Neither joint monodromy nor the rational theorem for products is claimed here. The passage to integral coefficients starts with the topology of a single compactification. Batyrev and Kreuzer give lattice tests for torsion \cite[Corollaries~1.9 and 3.9]{BK}. Even after those tests, a proposed set of curves can span a proper sublattice of the dual of the Picard group. We exhibit a minor of determinant one for actual boundary intersections on the chosen model.

For the odd degrees, the noncrossing basis and Pfaffian presentation belong to symplectic invariant theory \cite[Theorems~2.13 and 2.18]{RW}. The centralizer theorem of Dipper, Doty and Hu \cite[Theorem~1.4]{DDH} applies over infinite fields of arbitrary characteristic. Our use of explicit word coordinates supplies integral functionals on the entire tensor lattice. These functionals need not be equivariant.

For intersection numbers we use the rational matching spectrum of Collins and Matsumoto and of Zinn-Justin \cite{CM,ZJ}. A singular integral matrix can acquire a nontrivial index between its rational image intersected with the lattice and its integral image. We pass to the torsion of the full cokernel, exhibit primitive vectors in the radical modulo each candidate prime and split off one integral character projector at the first occurrence of a prime. This last step yields the elementary divisors even when the order of the symmetric group is divisible by that prime.
\subsection*{Related results}
The corresponding question for the original quintic is treated in \cite[Theorems~B--E]{Series03}, where the prime five requires a separate divided-class test. For the period and Hodge-group conditions relevant to Hodge surjectivity, compare \cite[Theorems~D and F]{Series06}. A more general finite reduction for rational class and support tests is given in \cite[Theorems~A--C]{Series09}. Lemma~\ref{int:minor} gives the integral matching argument also used in \cite[Lemma~5.1]{Series03}, where the next step treats mixed lattices. Proposition~\ref{int:twoBounds} applies the intersection calculation to a five-torsion defect and explains which multiplicities can be recovered by contraction.

\section{Proof strategy and dependencies}
The two paths leading to Theorems~\ref{intro:A} and~\ref{intro:B} separate at the primitive lattice. To identify which classes are fixed, we compare its rational span with Galois invariants. To understand the dual lattice, we stay in integral Betti cohomology and compute the pairing there. The diagram records where the arithmetic input enters.
\begin{figure}[H]\centering
\begin{tikzpicture}
\node[outside] (a) at (0,0) {Toric topology\\\cite{BK}};
\node[outside] (b) at (5,0) {Symplectic tensors\\\cite{RW,DDH}};
\node[assume] (c) at (10,0) {Joint monodromy\\\cite{PM}};
\node[inside] (d) at (0,-1.85) {Boundary minor\\Prop.~\ref{int:toric}};
\node[inside] (e) at (5,-1.85) {Word minor\\Lemma~\ref{int:minor}};
\node[inside] (k) at (2.5,-3.5) {Primitive lattice\\of explicit classes};
\node[outside] (g) at (0,-5.2) {Matching spectrum\\\cite{CM,ZJ}};
\node[result] (f) at (5,-5.2) {Integral basis\\Thm.~\ref{intro:A}};
\node[result] (h) at (0,-7) {Bad pairing primes\\Thm.~\ref{intro:B}};
\node[inside] (i) at (10,-5.2) {Separation\\Prop.~\ref{ext:aux}};
\node[result] (j) at (7.5,-7) {Integral transfer\\Thm.~\ref{intro:C}};
\foreach \x/\y in {a/d,b/e,c/i,d/k,e/k,k/f,g/h,f/j,i/j} \draw[arr] (\x)--(\y);
\draw[arr] (c.south west)--(7.5,-1.5)--(7.5,-4.15)--(f.north east);
\draw[arr] (k.south)--(2.5,-6.12)--(h.north east);
\end{tikzpicture}
\caption{Two lattice calculations and the arithmetic input.}
\figlegend
\end{figure}
To prove Theorem~\ref{intro:C}, the adjoint representation detects when the auxiliary factor can share a simple group with a mirror. The later applications have separate dependencies. Proposition~\ref{aux:chow} and Proposition~\ref{aux:std} use the geometry of the even cycles and allow both original threefolds and mirrors, including the Fermat parameter. Theorem~\ref{aux:finite} is a statement about mirror reductions under a condition on their Frobenius polynomials. Hypothesis~\ref{input} is used for the density assertion, independently of the proof for any fixed reduction. Proposition~\ref{aux:transfer} uses general geometric correspondences. In Corollary~\ref{aux:open} the arithmetic input supplies semisimplicity on projective powers as well as surjectivity.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=49mm,y=18mm]
\node[assume] (a) at (0,0) {Period orbit\\\cite{Orbit}};
\node[inside] (b) at (1,0) {Arithmetic kernel\\Prop.~\ref{ext:aux}};
\node[inside] (c) at (2,0) {Primitive weights\\Cor.~\ref{ext:pack}};
\node[inside] (d) at (0,-1) {Hodge action\\Prop.~\ref{prop:hodAux}};
\node[result] (e) at (1,-1) {Hodge transfer\\Thm.~\ref{intro:D}};
\node[inside] (f) at (2,-1) {Integral coordinates\\Cor.~\ref{int:hodge}};
\draw[arr] (a)--(d);\draw[arr] (b)--(d);\draw[arr] (d)--(e);
\draw[arr] (c)--(e);\draw[arr] (f)--(e);
\node[inside] (g) at (0,-2.2) {Regular nilpotent\\Thm.~\ref{red:nil}};
\node[inside] (h) at (1,-2.2) {Graph lattices\\Thm.~\ref{aux:finite}};
\node[inside] (i) at (2,-2.2) {Density and traces\\Cor.~\ref{aux:density}, \cite{PM}};
\node[inside] (j) at (0,-3.2) {Full pair test\\Prop.~\ref{prop:cycpair}};
\node[inside] (k) at (1,-3.2) {Smith factors\\Thm.~\ref{thm:scalarF}};
\node[inside] (l) at (2,-3.2) {Coefficient five\\Cor.~\ref{cor:dense5}};
\node[result] (m) at (1,-4.2) {Reduction results\\Thm.~\ref{intro:E}};
\foreach \u/\v in {g/h,g/j,h/j,i/l,h/l,j/k,j/m,k/m,l/m}
\draw[arr] (\u)--(\v);
\end{tikzpicture}
\caption{The Hodge and reduction arguments. Joint monodromy enters
the upper part through the arithmetic kernel and the lower part
through the density assertion.}
\figlegend
\end{figure}

\section{Integral classes on all powers of the split mirrors}\label{int:section}

Let $W_\psi$ be the split smooth projective compactification in
\cite[\S2]{PM}, of the torus hypersurface
\[
 x_1+x_2+x_3+x_4+(x_1x_2x_3x_4)^{-1}=5\psi .
\]
For a finite set $S\subset\Q\setminus\{0,1\}$ put
$X=\prod_{\psi\in S} W_\psi^{m_\psi}$. We order the copies of each
fibre and allow zero multiplicities by omitting the corresponding factors.
Let $P^*(X)$ be the unital subring of integral Betti cohomology generated
by the pullbacks of the boundary divisors and the diagonals between
copies of the same fibre. Its grading is by codimension. Write
$P^a_\ell(X)$ for $P^a(X)\otimes\Z_\ell$ in geometric
\'etale cohomology with twist $a$, via comparison. All generators are
cycles over $\Q$.
We use the convention $\Q_\ell(1)$ has cyclotomic character $\chi_\ell$ and write $G_K=\Gamma_K$ for the absolute Galois group. Twists on an exterior product are added. Throughout we use proper smooth base change, comparison with singular cohomology over $\C$, the trace and the K\"unneth isomorphism in their compatible normalizations \cite[\S\S16--17, 19--24]{LEC}. Integral statements follow by inverse limit of the finite coefficient maps. The systems of finite cohomology groups satisfy the Mittag--Leffler condition. Over $\Z$ we use Poincar\'e duality and the universal coefficient and K\"unneth sequences \cite[\S\S3.1--3.3 and 3.B]{Hatcher}. Compatibility of classes with products, refined pullback on smooth schemes and proper pushforward is used in the sense of \cite[Chs.~6, 16, 19]{Fulton}.

\newpage
\begin{thm}[Integral Tate classes]\label{int:main}
For each prime $\ell$ at which Hypothesis~\ref{input} holds for $S$,
each number field $K\subset\overline{\Q}$ and each codimension $a$,
\[
 \operatorname{im}\!\left(
 \mathrm{CH}^a(X)\otimes\Z_\ell\xrightarrow{\ \mathrm{cl}_\ell\ }
 H^{2a}_{\mathrm{\acute et}}(X_{\overline{\Q}},\Z_\ell(a))\right)
 = P^a_\ell(X)
 = H^{2a}_{\mathrm{\acute et}}(X_{\overline{\Q}},\Z_\ell(a))^{\Gamma_K},
\]
where $\Gamma_K=\operatorname{Gal}(\overline{\Q}/K)$.
Here $\CH^a(X)$ means cycles over $\Q$. Since their base changes are cycles over $K$ and every twisted cycle class over $K$ is fixed, the same equality holds with $\CH^a(X_K)$.
Invoking \cite[Theorem~A]{PM} at every prime gives simultaneous
bases from the same list of integral cycles. Independently of the
arithmetic input, the Betti group $P^a(X)$ is a direct summand of $H^{2a}(X(\C),\Z)$ as a
$\Z$-module.
\end{thm}

We construct two unitriangular matrices. The first selects actual
boundary divisors and curves, avoiding any index from multiplication
by a chosen ample class. The second handles symplectic pairings in
arbitrary tensor degree.

\subsection{A triangular basis of boundary cycles}
Poincar\'e duality identifies the free parts in degrees two and four as dual lattices. It does not specify which boundary intersections generate the second one. We retain the full list of rays until the last elimination step. This makes each pivot a geometric intersection number, and the columns discarded at the end correspond to the four torus characters.
Write $\mathbf{1}=(1,1,1,1,1)$, let $e_i$ denote the standard
coordinate vectors and put
\[
 N=\{u\in\Z^5:\textstyle\sum_i u_i=0\},\qquad
 B=\{b\in\Z_{\ge0}^5:\textstyle\sum_i b_i=5,\
                          |\operatorname{supp}(b)|\le3\}.
\]
In the cocharacter lattice $N$ the polar simplex has translated
coordinates $b=u+\mathbf{1}$, with $b_i\ge0$ and $\sum b_i=5$.
The fan uses the subdivision of its boundary by integral levels of
consecutive coordinate sums. For $b\in B$ let $D_b$ be the divisor on
$W=W_\psi$ cut out by the ray $u_b=b-\mathbf{1}$. Rays interior to
facets have just one minimizing monomial and miss $W$.

An \emph{original triangular face} is
$\Delta_I^*=\{b:b_j=0\ (j\notin I)\}$ in the polar simplex,
where $I\subset\{1,\ldots,5\}$ has size three. A \emph{small triangle}
in this face is a closed two-dimensional cell of its subdivision.
Its sides are called small edges, including those on the boundary.

\begin{prop}[Integral boundary bases]\label{int:toric}
For every complex parameter with $\psi^5\ne1$, including $\psi=0$, the integral
cohomology of $W(\C)$ is free with ranks
$(1,0,101,4,101,0,1)$. There are $105$ divisors $D_b$ and $350$
small edges $E=\{b,c\}$ on the union of the original triangular
faces. The matrix
\[
 I_{E,a}=\deg(C_E D_a),\qquad C_E=D_bD_c,
\]
contains a lower unitriangular $101$ by $101$ submatrix after ordering
the selected rows and columns. Its only nonzero Smith factors are
$101$ copies of $1$. The selected divisors and curves give bases in
degrees two and four. Three distinct boundary divisors have intersection
degree one precisely when their vertices form a small triangle in an
original triangular face. In all other cases with distinct indices their
intersection degree is zero. For $p_0=5e_5$, $p_i=4e_5+e_i$ $(1\le i\le4)$ the scheme-theoretic intersection is
\[
 D_{p_0}\cap D_{p_1}\cap D_{p_2}\simeq\operatorname{Spec}\Q(\psi)
\]
on the model over $\Q(\psi)$.
All the cycles are defined over this field.
These statements hold in geometric $\Z_\ell$-cohomology
for every $\ell$, with the appropriate twists on classes.
\end{prop}

\begin{proof}\label{proof:loc1}\phantomsection\label{idx:st1}
\emph{The two dual simplices.}
Write $M=N^\vee=\Z^5/\Z\mathbf 1$, with $m_i$ the five coordinate functions. Eliminating one $m_i$ gives a basis. Their convex hull $\Delta$ is the Newton simplex. Its only lattice points are the vertices and zero. Indeed a representative of any lattice point is $(a_i)$ with $\sum a_i=1$, $0\le a_i\le 1$ and all $a_i-a_j$ integral, so either the $a_i$ coincide or one is one and the rest zero. In the first case the common barycentric value represents zero in $M_{\mathbb R}$. On a proper face with vertices indexed by $J$, choose $j\in J$ and $k\notin J$. Start with the basis $(m_i)_{i\ne k}$ of $M$ and replace $m_i$ by $m_i-m_j$ for $i\in J\setminus\{j\}$. These elementary column operations show that the differences span a direct summand $L_J$. If the face minimizes on a cone $\sigma$, then
\[
 L_J\subset M\cap\sigma^\perp,\qquad
 (M\cap\sigma^\perp)/L_J\hookrightarrow M/L_J .
\]
The right side is torsion-free, so a basis of $L_J$ extends to one of the orbit character lattice as well.
Dividing the face polynomial by the first monomial therefore gives $1+z_1+\cdots+z_d$ in independent orbit coordinates. Its zero set is smooth, empty if $d=0$. On the open torus a simultaneous zero of the four logarithmic derivatives forces all five monomials to coincide. Their product is one, so the equation forces $\psi^5=1$. This proves nondegeneracy.

\emph{The fan and the dimension formulas.}
Here are details on the ambient model in \cite[\S2]{PM}. Set $s_0=0$ and $s_j=\sum_{i\le j} b_i$, so $s_5=5$. In a facet one adjacent pair of the $s_j$ coincides. After discarding that repeated coordinate, the three free coordinates are integral affine coordinates on the facet lattice. In each unit cube the cuts $s_i-s_j\in\Z$ order the fractional parts. Each full cell is the translate of a coordinate permutation of $0\le y_1\le y_2\le y_3\le1$, whose successive edge increments give a basis. The facet inequalities themselves are among the cuts. All subdivisions agree on common faces. Coning a unimodular simplex from the origin gives a smooth cone, since the facet has primitive height one in $N$. Projectivity can also be checked directly. Let $h$ be the linear interpolation of $k\mapsto k^2$ on consecutive integers, and sum $h(s_i-s_j)$ over $i<j$ on the boundary. Extend this function homogeneously on each cone. It bends strictly across each new wall inside an old cone, by convexity and a strict slope increase at each active integer cut. Add a sufficiently small positive rational multiple to the gauge $u\mapsto\max_i(-u_i)$ of the polar simplex. The gauge is strictly bent across each original wall, and there are finitely many wall inequalities to preserve. Clearing denominators gives a strictly convex integral support function. Equivalently, the linear pieces are vertices of a lattice polytope with this normal fan. In the smooth charts the face calculation gives transversality to every orbit, by the Jacobian criterion.

For the ranks, the polar simplex has $\binom94=126$ lattice points. In the relative interior of each of the five facets there are $\binom43=4$. The dual-face correction terms in \cite[Corollary~4.5.1]{Batyrev} vanish since all positive-dimensional proper faces of $\Delta$ have no interior lattice points. Thus
\[
 h^{1,1}=126-5-5\cdot4=101,\qquad h^{2,1}=6-5=1 .
\]
The anticanonical hypersurface has trivial canonical bundle by adjunction and $H^i(W,\mathcal O_W)=0$ for $i=1,2$ as in \cite[\S2]{PM}. Indeed apply the cohomology sequence to $0\to K_T\to\mathcal O_T\to\mathcal O_W\to0$ in the smooth projective rational toric fourfold $T$. Serre duality and the vanishing of higher coherent cohomology of $\mathcal O_T$ give these vanishings and connectedness. Hodge symmetry and duality give the asserted ranks.

\emph{Ramification and integral cohomology.}
We compute both lattices of Batyrev and Kreuzer. The ambient
dimension in \cite[Theorems~1.6 and 3.8]{BK} is $4$, and the
hypersurface dimension is $3$. All rays used in the subdivision have
height one on the old facets. Thus the refinement is crepant and
the lattice description in \cite[Corollary~3.9]{BK} applies as well.
For a boundary point $b$ put $k=|\operatorname{supp}(b)|$. Then
\[
 \langle m_i,u_b\rangle=b_i-1,\qquad
 \theta_b=\operatorname{conv}\{m_i:b_i=0\},\qquad
 \dim\theta_b=4-k.
\]
In particular the Newton minimum is $-1$. With $N_1$ generated by
rays with $\dim\theta_b\ge1$, and $N_2$ the lattice of
\cite[Theorem~3.8]{BK}, the formulas are
\[
 \pi_1(W(\C))\simeq N/N_1,\qquad
 \operatorname{Br}(W_\C)\simeq
 \operatorname{Hom}\!\left(\frac{\bigwedge^2N}{N\wedge N_2},\Q/\Z\right).
\]
Here $\operatorname{Br}$ denotes the cohomological Brauer group.
The rays for $N_1$ have $k\le3$. For $N_2$ it suffices to use
$k\le2$. Indeed the smallest polar face through $b$ has dimension
$k-1$, so codimension $>2$ in the four-dimensional polar simplex
means $k\le2$, exactly the test in Corollary~3.9. Already on the
four edges from the last vertex one obtains
\[
 u_{4e_5+e_i}-u_{5e_5}=e_i-e_5\quad(1\le i\le4).
\]
These are a basis of $N$. Consequently $N_1=N_2=N$ and both
quotients vanish, before any localization at a prime.

For this simplex one can see directly why the rays just used suffice
for the Brauer calculation. Write $T^\circ$ for the dense torus and
$W^\circ=W\cap T^\circ$. By \cite[Theorems~3.3--3.6]{BK} restriction gives
\[
 \operatorname{Br}(W_\C)\hookrightarrow\operatorname{Br}(W^\circ)
 \xleftarrow{\ \sim\ }\operatorname{Br}(T^\circ)
 \simeq\operatorname{Hom}(\textstyle\bigwedge^2N,\Q/\Z).
\]
For a form $b'$ on the right, its residue on the open ray orbit
$O_u$ is $\bar y\mapsto b'(y\wedge u)$ on $N/\Z u$.
The residue on $W\cap O_u$ is its restriction, since the ray equation
is a local parameter on $W$ along the intersection. This compatibility
also follows by taking the boundary map for a small normal punctured
disc, pulled back transversely with winding number one. For the
chosen rays put $d=\dim\theta_b\ge2$. In the coordinates above the
inclusion $W\cap O_u\subset O_u$ is the product of
\[
 \{1+z_1+\cdots+z_d=0\}\subset(\C^\times)^d
\]
with the identity of $(\C^\times)^{3-d}$. On $H^1(-,\Q/\Z)$ the
restriction is injective by \cite[Corollary~1.3]{BK} in dimension $d$
and the product formula for $H_1$. A class extending to $W$ has zero
residues. Thus $b'(y\wedge u)=0$ for every $y$ and each chosen $u$.
Their differences form a basis, forcing $b'=0$.

To pass from these groups to the cohomology lattice, let $H^i$ mean
integral singular cohomology. The exponential sequence and the two
coherent vanishings identify $\operatorname{Pic}(W_\C)$ with $H^2$.
For each integer $r>1$ compare the Kummer and coefficient sequences
as in \cite[Theorem~3.1 and Corollary~3.2]{BK}, using a primitive
$r$-th root of unity to identify the coefficients.
\[
\begin{aligned}
 0&\to\operatorname{Pic}(W_\C)/r\to H^2(W(\C),\Z/r)
                  \to\operatorname{Br}(W_\C)[r]\to0,\\
 0&\to H^2/r\to H^2(W(\C),\Z/r)\to H^3[r]\to0.
\end{aligned}
\]
Both left images are reductions of first Chern classes. Hence
$H^3[r]=0$ for every $r$. Also $H_1=0$ by abelianization, so
$H^2$ is free by universal coefficients. The inclusion
$\operatorname{Ext}^1(H_2,\Z)\hookrightarrow H^3$ forces the finitely
generated $H_2$ to be free. Poincar\'e duality gives $H^4\simeq H_2$
and $H^5\simeq H_1$. This establishes freeness. It does not determine
the index of a proposed set of algebraic generators.

\emph{Boundary strata and the intersection matrix.}
The vertices in $B$ number $5+10\cdot4+10\cdot6=105$.
On an original triangle every cutting sum is a coordinate, its
complement to five, or a constant. All three coordinate cuts occur.
The small edges are the unit transfers $b\mapsto b+e_i-e_j$ within
the triangle. Each triangle has $25$ small triangles and $15$
boundary edges, hence $30$ interior edges. Including the original
sides once gives $10\cdot30+10\cdot5=350$ edges.

Here is a test that also determines the opposite vertices used below.
For distinct $a,b,c\in B$, put
$I=\operatorname{supp}(a)\cup\operatorname{supp}(b)\cup
\operatorname{supp}(c)$ and $\|v\|_1=\sum_i|v_i|$. Then
\begin{equation}\label{toric:cell}
 \begin{aligned}
 & [a,b,c]\text{ is a small triangle in an original triangular face}\\
 &\qquad\Longleftrightarrow
 |I|=3,\quad \|a-b\|_1=\|b-c\|_1=\|c-a\|_1=2 .
 \end{aligned}
\end{equation}
Indeed, in the face indexed by $I=\{i,j,k\}$ use $b_i,b_j$
as coordinates. The cutting lines are the integral levels of
$b_i,b_j,b_i+b_j$. The unit squares are cut by their descending
diagonals, and the three sides of the original face are themselves
cutting lines. Each small triangle therefore passes the test.
Conversely, the three projected points of a triple passing the test
fit in one unit square since the range of each coordinate is at most
one. They are three distinct corners. The two ends of the ascending
diagonal cannot both occur, since the range of the sum is at most
one. The triple thus bounds one of the two cells. Convexity puts the
whole cell in the face.

For example $p_1,p_2,p_3$ are pairwise joined by small edges of
the original triangular faces, but their combined support has size
four. They give no triple intersection on $W$. In fact the edge
graph on $B$ has precisely $20$ such extra triples. To see this,
suppose that three vertices are pairwise joined in that graph and
their joint support has size greater than three. Each vertex must use
an index absent from the other two since the other two together use
at most three indices. Each such private index has coefficient one
by the unit-transfer condition. For a pair of vertices the two
private indices already account for the entire distance two, so
all three vertices agree outside the three chosen indices. Their
common part has weight four and support of size at most one, again
by the support bound for a pair. Thus the vertices have the form
\[
 4e_h+e_i,\qquad 4e_h+e_j,\qquad 4e_h+e_k
\]
with $h,i,j,k$ distinct. All $5\binom43=20$ choices occur, in
addition to the $10\cdot25=250$ small triangles. The orbit
calculation below explains the different intersection degrees.

\emph{The orbit and its intersection with the hypersurface.}
Work over $k_0=\Q(\psi)$. For distinct vertices $a,b,c$ of the subdivision we claim
\begin{equation}\label{toric:degrees}
 \deg(D_aD_bD_c)=
 \begin{cases}
  1 &\text{if }[a,b,c]\text{ passes test \eqref{toric:cell}},\\
  0 &\text{otherwise}.
 \end{cases}
\end{equation}
By the orbit--cone correspondence \cite[Theorem~3.2.6]{CLS}, a point lies on the three ambient divisors precisely when its orbit corresponds to a cone containing all three rays. Since the fan is simplicial, in that case $\sigma=\operatorname{Cone}(u_a,u_b,u_c)$ is itself a three-dimensional cone. Its orbit has dimension $4-3=1$. Use the set $I$ of
\eqref{toric:cell}. The smallest original face containing the triangle has dimension $|I|-1$, so $3\le |I|\le4$. For $|I|=4$ the minimizing Newton face consists of the unique $m_j$ with $j\notin I$. Trivializing the hypersurface section by this monomial gives the constant $1$ on the orbit. The same calculation excludes every four-dimensional cone containing $\sigma$, since its original face necessarily has dimension three. Thus the entire contribution, if any, comes from $O(\sigma)$ itself for $|I|=3$.

Write $I^c=\{j,k\}$ and $m=m_k-m_j$. Then
\[
 \langle m,u_d\rangle=d_k-d_j=0\quad(d=a,b,c),\qquad
 \langle m,e_k-e_i\rangle=1\quad(i\in I).
\]
The second equality proves primitivity in $M$. Since $\sigma$ has rank three, $M\cap\sigma^\perp=\Z m$. On the dense torus write
$x_i=\chi^{m_i}$, in particular $x_5=(x_1x_2x_3x_4)^{-1}$.
The character $w=\chi^m=x_k/x_j$ descends to the orbit and identifies
$O(\sigma)$ with $\mathbb G_{m,k_0}$. For the corner $[p_0,p_1,p_2]$ one can take $(j,k)=(3,4)$.

Extend $u_a,u_b,u_c$ to a lattice basis by a fourth vector $v$ with $\langle m,v\rangle=1$. Such an extension exists by smoothness, with a sign change in the last vector if necessary. The dual basis gives the chart
\[
 U_\sigma=\operatorname{Spec} k_0[y_a,y_b,y_c,w,w^{-1}],
 \qquad O(\sigma)=V(y_a,y_b,y_c).
\]
The ambient divisors have equations $y_d=0$ for $d=a,b,c$. On the dense torus divide $\sum_i\chi^{m_i}-5\psi$ by $\chi^{m_j}$. The resulting Laurent polynomial extends regularly across these divisors since
\[
 \langle m_i-m_j,u_d\rangle=d_i,\qquad
 \langle -m_j,u_d\rangle=1 \qquad(d=a,b,c).
\]
With $q_i=\langle m_i-m_j,v\rangle$ and $q_0=\langle-m_j,v\rangle$ its extension is
\[
 F_\sigma=1+w+\sum_{i\in I}w^{q_i}y_a^{a_i}y_b^{b_i}y_c^{c_i}
       -5\psi w^{q_0}y_ay_by_c .
\]
No $y_d$ divides $F_\sigma$, so saturating $(F_\sigma)$ by $y_ay_by_c$ leaves it unchanged in this factorial ring. This is the equation of the closure. For each $i\in I$, at least one of $a_i,b_i,c_i$ is positive. Consequently the restricted equation on the orbit is $1+w=0$ and
\[
 \frac{k_0[y_a,y_b,y_c,w^{\pm1}]}{(y_a,y_b,y_c,F_\sigma)}
       \simeq \frac{k_0[w^{\pm1}]}{(1+w)}\simeq k_0 .
\]
In particular $w=-1$ gives a rational point. At that point $\partial F_\sigma/\partial w=1$, so $y_a,y_b,y_c$ restrict to a regular system of parameters on $W$. The local intersection multiplicity is the length of the displayed quotient, namely one. This proves \eqref{toric:degrees}. The same orbit test for two rays gives $D_bD_c=0$ for distinct vertices not joined by an edge in the original two-faces. Either they share no cone, or every common orbit has only one minimizing monomial.

\emph{Repeated indices.}
For any $m'\in M$ the order of $\chi^{m'}$ on a ray divisor is $\langle m',u_a\rangle$, by the same dual basis calculation. Transversality on $W$ preserves these orders and the omitted facet rays miss $W$. Hence
\[
 \operatorname{div}_W(\chi^{m'})=\sum_{a\in B}\langle m',u_a\rangle D_a .
\]
Intersect with $C_E$ and take degrees. The resulting scalar identity holds for every $m'\in M=N^\vee$. Equivalently,
\begin{equation}\label{int:character}
 \sum_{a\in B} I_{E,a} u_a=0 .
\end{equation}
The two missing entries at $b,c$ are uniquely determined since
$u_b,u_c$ are independent. For an interior edge in the face $\{i,j,k\}$ write
$c=b-e_i+e_j$. Then $b_i,b_k\ge1$, and
\eqref{toric:cell} gives the two opposite vertices
$d=b-e_i+e_k$ and $f=b-e_k+e_j$. Indeed a unit transfer from $b$
that is also a unit transfer away from $c$ must either remove $e_i$
or add $e_j$. Thus $d+f=b+c$, and \eqref{int:character} gives
$+1$ at $d,f$ and $-1$ at $b,c$. On an original side write
$b=(5-r)e_i+re_j$, $c=(4-r)e_i+(r+1)e_j$, $0\le r\le4$.
The three opposite vertices are $(4-r)e_i+re_j+e_k$ for
$k\notin\{i,j\}$. Substitution in \eqref{int:character} gives
$I_{E,b}=r-3$ and $I_{E,c}=1-r$.
Explicitly, for $\lambda=I_{E,b}$ and $\mu=I_{E,c}$ a coordinate
$k\ne i,j$ and the coordinate $j$ give, respectively,
\[
 1=\lambda+\mu+3,\qquad
 r\lambda+(r+1)\mu+3r=\lambda+\mu+3 .
\]
The first equation includes the single opposite vertex with
$k$-coordinate one. Subtracting $r$ times the first sum from the
second gives $\mu=1-r$. Coordinate $i$ is then automatic since all
translated vectors have sum zero.

\emph{A minor of determinant one.}
Set $p_0=5e_5$ and $p_i=4e_5+e_i$ for $1\le i\le4$. Omit the four
columns $p_0,p_2,p_3,p_4$. The initial row $\{p_0,p_1\}$ has
coefficients $-3,1,1,1,1$ at $p_0,\ldots,p_4$, so the sole retained
entry is $1$ at $p_1$. Use this as the first column and mark all five
vertices. Whenever two adjacent small triangles in the same original
triangular face have just one unmarked vertex, opposite their shared edge, take the
row of that edge and the column of that vertex, then mark it. The new
row has pivot $1$ and every other entry is in a marked column.
No such row can be reused, since both of its opposite vertices are marked once it has been used.

To see that the procedure finishes, first consider each face containing
$p_0$. Its corner triangle at $p_0$ is marked. A traversal of the
connected adjacency graph of small triangles, passing through fully
marked triangles for free, marks the whole face. To see connectedness,
join two interior points by a polygonal path inside the face avoiding
all vertices and crossing the grid transversally. Every crossed edge
is interior to that face and has just the two opposite vertices
computed above. All original sides
are now marked. Each remaining face has a corner triangle on these
sides, so the same traversal completes it. Thus $100$ additional
rows suffice. The character relations give a kernel of rank at least
four, as the $u_b$ span $N$. The unitriangular minor proves equality
and the Smith assertion. In fact the character relations exhaust the
integral kernel since $\Z^B\to N$, $[b]\mapsto u_b$, is surjective
and its dual has primitive image. In particular there is an exact sequence
\[
 0\longrightarrow M\xrightarrow{m\mapsto(\langle m,u_b\rangle)_b}
 \Z^{105}\xrightarrow{I}\Z^{350}\longrightarrow\Z^{249}\longrightarrow0.
\]
Indeed the unit minor makes the rank-$101$ image a direct summand
by row and column elimination. The rank-four primitive submodule
of relations therefore equals the kernel, as the quotient of the
kernel by that submodule is both finite and torsion-free.

The selected classes pair with determinant one in two free groups
of rank $101$ in perfect duality, so both are integral bases.
In fact in any dual integral bases the selected pairing is $C^{\mathsf t}D$ for the two square coordinate matrices. Its determinant forces $\det C,\det D\in\{\pm1\}$.
For the corner $[p_0,p_1,p_2]$, the support is $\{1,2,5\}$
and all three distances in \eqref{toric:cell} are two. Hence
$z=D_{p_0}D_{p_1}D_{p_2}$ is the class of the single reduced point
$w=-1$ on that orbit. Its degree one makes it the integral generator
in top degree.
Comparison with finite coefficients followed by passage to the
inverse limit gives the assertions for $\Z_\ell$. This comparison
takes place in characteristic zero even for $\ell=2,5$.
\label{idx:en1}\end{proof}

For explicit coordinates, the verification script \texttt{toric.py}
records the ordered columns $D_j$, rows $C_i$, the pairing
$A_{ij}=\deg(C_iD_j)$ and its inverse in \texttt{toric.json}.
The dual of $D_j$ is $\sum_i(A^{-1})_{ji}C_i$. In fact
$A=1+L$ with $L^{101}=0$, so
\[
 \widehat C_j=\sum_{r=0}^{100}\sum_i(-L)^r_{ji}C_i,\qquad
 \deg(\widehat C_j D_k)=\left(\sum_{r=0}^{100}(-L)^r A\right)_{jk}
 =\delta_{jk}.
\] The argument also
determines the whole even multiplication table. To obtain the last
missing triple products $D_b^3$, multiply a character relation by
$D_b^2$, using a coordinate with $b_i=0$ so that the coefficient
of $D_b^3$ is $-1$. Triple degrees determine the coefficients
of products of divisors in the dual curve basis.

\subsection{A minor in every tensor degree}
The even bases now have integral duals. For the middle degree a different argument is necessary because intersections of the proposed generators already have a common divisor on the square. We use coordinates in the ambient tensor space. Choosing words that lead in distinct diagrams gives left inverses over the integers in every degree. We state this construction for arbitrary symplectic rank.
Let $R=\Z$ or $\Z_\ell$, $F=\operatorname{Frac}(R)$ and $L$ be free
of rank $2g>0$ with unimodular alternating form. In a symplectic
basis $(e_c,f_c)_{1\le c\le g}$ put
$\omega=\sum_c(e_c\otimes f_c-f_c\otimes e_c)$.
For a perfect matching $M$ of $\{1,\ldots,2n\}$, let $T_M$ place
$\omega$ along each edge oriented from left to right, using ordinary
tensor permutations. A nesting of length $h$ comprises $h$ intervals,
each strictly inside the preceding one.

\begin{lem}[A primitive lattice of matching tensors]\label{int:minor}
Let $\mathcal M_g(n)$ consist of the perfect matchings with no nesting of length $g+1$. Write $L_F=L\otimes_R F$. Inside $L_F^{\otimes d}$ one has
\[
 L^{\otimes d}\cap (L_F^{\otimes d})^{\Sp(L_F)}
   =\begin{cases}
      0 & d\ \text{odd},\\
      \displaystyle\bigoplus_{M\in\mathcal M_g(n)}R T_M&d=2n .
     \end{cases}
\]
The displayed tensors span a direct summand of $L^{\otimes 2n}$. They have a unitriangular
minor in the tensor word basis. All relations among the $T_M$ over
$R$ are generated by Pfaffian relations on $2g+2$ slots with an
arbitrary matching on the remaining slots.
\end{lem}

\begin{proof}\label{proof:loc2}\phantomsection\label{idx:st2}
\emph{A relation with a unit leading coefficient.}
For odd degree use $-I$ over $F$. In even degree all matchings span
over $F$ by the first fundamental theorem for symplectic invariants
(Weyl, \emph{The Classical Groups}, Theorem~6.1A, or
\cite[Theorem~2.2]{RW}). This characteristic-zero statement passes from $\Q$
to extension fields by base change of the kernel defining invariants.
More explicitly, the symplectic form identifies the standard space and its dual. Under that identification the multilinear contractions of the first fundamental theorem give precisely the $T_M$, up to sign. The kernel is that of the coaction minus $v\mapsto v\otimes1$, and extension of fields is flat.
For any $2g+2$ slots the Pfaffian of the skew matrix obtained by
evaluating $\omega$ on pairs of covectors vanishes, since its rank
is at most $2g$. Expansion gives a relation with signs $\pm1$ on
the corresponding tensor matchings. More precisely order each edge
from its smaller endpoint to its larger, and write $\sigma_M$ for
the list of consecutive endpoints, with edges in increasing order of
their left endpoints. For $J$ the set of $2g+2$ slots and covectors
$\eta_i$ in those slots, we have
\[
 0=\operatorname{Pf}\big((\eta_i\otimes\eta_j)(\omega)\big)_{i,j\in J}
  =\sum_{M\text{ on }J}\operatorname{sgn}(\sigma_M)
       \prod_{(i,j)\in M}(\eta_i\otimes\eta_j)(\omega).
\]
Here $\operatorname{sgn}(\sigma_M)=(-1)^{\#\mathrm{crossings}(M)}$,
because a nesting creates two inversions, and a crossing creates one.
Evaluating on every tuple of dual basis vectors detects equality of
tensors over $F$. The identity holds over $R$ by
injectivity into $F$.
In particular the coefficient of the fully nested matching on these slots is a unit even over $\Z_2$. Taking products with an arbitrary fixed matching on the complementary slots gives the relations used below.

Use the weight $w(M)=\sum_{(i,j)\in M}(j-i)^2$. On fixed ordered
slots the fully nested matching uniquely maximizes $w$. Indeed
on $a<b<c<d$, replacing the crossing by the nested pair gains
$2(b-a)(d-c)$, and replacing the disjoint pair gains $2(c-a)(d-b)$.
This forces the two extreme points to be partners in a maximum,
and induction applies. Solving the Pfaffian relation for any
forbidden nesting therefore decreases $w$ strictly, with coefficient
a unit. Iteration expresses all matchings in the proposed family.

\emph{A coordinate retraction over the ground ring.}
For each remaining $M$, color an edge by the greatest length $c$ of
a nesting with that edge outermost. Edges of equal color cannot
nest, and $c\le g$. Form a word by placing $e_c$ on the left and
$f_c$ on the right of each edge. Its coefficient $p_M(T_M)$ is one.
For $p_M(T_{M'})\ne0$, at every color $M'$ must pair the positions
of the two letters bijectively, in either orientation. The unique
minimum of the sum of squared distances between two increasing
lists is their order-preserving pairing. Correcting an inversion
saves twice the product of the two positive gaps. The edges of $M$
realize this minimum in each color since they do not nest there.
For example, if the letter positions are $a<b$ in the first list and $c<d$ in the second, then
\[
 (a-d)^2+(b-c)^2-(a-c)^2-(b-d)^2=2(b-a)(d-c)>0,
\]
independently of the interleaving of the lists. Reversing the orientation of any paired letters only changes a sign.
Hence $M'\ne M$ forces $w(M')>w(M)$. In particular the words are
distinct. Increasing weight, with ties ordered arbitrarily, makes
$(p_M(T_{M'}))$ upper unitriangular.

Let $C$ denote the column map of the $h$ retained matchings,
$P=(p_M)_M$ and $D=PC-I$. The explicit retraction and the ambient
projector are
\[
 B=\left(\sum_{j=0}^{h-1}(-D)^j\right)P,\qquad
 BC=I_h,\qquad (CB)^2=CB,
\]
since $D$ is strictly upper triangular. For an integral tensor $v$
in the $F$-span of these columns, $CBv=v$ over $F$ and hence over
$R$ by torsion-freeness. In particular $Bv$ gives its integral
coefficients. This argument divides by no factorial.
In fact, if $v=Cx$ for $x\in F^h$, applying $B$ first gives $x=Bv\in R^h$. Moreover every $v\in L^{\otimes 2n}$ has the unique decomposition
\[
 v=C(Bv)+(v-CBv)\in C(R^h)\oplus\ker B.
\]
The formula uses a chosen word basis, so it asserts no equivariance of $\ker B$.
Independence after straightening proves the assertion on relations.
Indeed an arbitrary element of the free module on matchings reduces modulo the stated relations to a combination of the retained ones. If its tensor vanishes, the left inverse makes every coefficient of that combination zero.
For $n=0$ take the empty matching and the empty word.
\label{idx:en2}\end{proof}

\subsection{The middle diagonal and the integral basis}
It remains to realize the tensors of Lemma~\ref{int:minor} by cycles without multiplying by a common denominator. Subtracting the even summands of the diagonal is an integral operation precisely because we have the dual curves from Proposition~\ref{int:toric}. We keep track of the order of the slots, since a sign from interchanging two odd classes will enter the intersection matrix.
Choose even bases $\alpha_{u,i}$ in degree $2u$ on $W$, with
dual classes $\beta_{u,i}$ in degree $6-2u$, as in
Proposition~\ref{int:toric}. Use the convention
$\Theta_*v=(p_2)_*(p_1^*v\cup\Theta)$ for correspondences on
$W\times W$, where $p_i$ are the projections. Put
\begin{equation}\label{int:pi}
 \Pi_\psi=[\Delta_W]-\sum_{u=0}^3\sum_i
                         \beta_{u,i}\boxtimes\alpha_{u,i}.
\end{equation}
This is the class of an integral cycle defined over $\Q$.
The sum acts by the identity in every even degree and by zero in
degree three. By perfect duality the remaining class has just the
$(3,3)$ K\"unneth component, acting by the identity. With the
convention $\int_W e_c f_d=\delta_{cd}$ and the Tate line temporarily
trivialized, it is
\[
 \Pi_\psi=\sum_{c=1}^2(f_c\boxtimes e_c-e_c\boxtimes f_c).
\]
Indeed pairing the first slot on the left by $e_c$ or $f_c$ returns
that vector in the second slot. Denote the pullback between distinct
copies $i,j$ of the same fibre by $U_{ij}=U_{ji}$.

\begin{proof}[Proof of Theorem~\ref{int:main}]\label{proof:loc3}\phantomsection\label{idx:st3}
Index the slots of type $\psi$ by $I_\psi$, with all these sets disjoint. Choose $J_\psi\subset I_\psi$ of size $2n_\psi$ and transport a matching $M_\psi\in\mathcal M_2(n_\psi)$ by the increasing bijection onto $J_\psi$. Put $J=\bigcup_\psi J_\psi$. For $i\notin J$ choose a basis element $\alpha_{u_i,s_i}$ of degree $2u_i$ on that copy. Our proposed basis consists exactly of the products
\[
 \left(\prod_{\psi}\prod_{\{i,j\}\in M_\psi}U_{ij}\right)
 \left(\prod_{i\notin J}\operatorname{pr}_i^*\alpha_{u_i,s_i}\right),
 \qquad 3\sum_\psi n_\psi+\sum_{i\notin J}u_i=a .
\]
The degree condition follows by counting each paired set of slots once. Empty products are units.

By Proposition~\ref{int:toric} and integral K\"unneth, all cohomology
of $X$ is torsion-free and the tensor decomposition has no
$\operatorname{Tor}$ terms. The products just listed occupy separate
summands according to their middle positions and their even basis
labels. Within such a summand they are tensor products of the
columns in Lemma~\ref{int:minor}, up to a sign from \eqref{int:pi}
and permutations of odd slots. In fact after
ordering the copies by label the signed column for a matching in
one block of $2n$ middle positions is
\[
 \prod_{\{i,j\}\in M}U_{ij}
 \quad\longleftrightarrow\quad
 (-1)^n\operatorname{sgn}(\sigma_M)T_M.
\]
Each factor of $\Pi_\psi$ contributes one minus sign relative to
$\omega$. Reordering the odd factors contributes one more for
each inversion, and moving even factors contributes none. Multiplying
each coordinate of the retraction in Lemma~\ref{int:minor} by the
corresponding sign therefore gives a retraction for these columns. Tensoring the left inverses and
taking their direct sum shows that their span is a direct summand
over $\Z$ and over $\Z_\ell$. This is a splitting of modules. It
does not require a Galois-equivariant integral complement.

We first identify this summand with $P^a(X)$ \emph{without} Hypothesis~\ref{input}. Act on Betti cohomology by the product of the rational symplectic groups of the middle spaces, acting alike on all copies of a given label and trivially on even degrees. These are ring automorphisms. A positive even degree multiplied by degree three gives zero, and two middle classes multiply by their alternating pairing times the point class. Every boundary class is fixed, and so is the diagonal by \eqref{int:pi} and invariance of the inverse pairing. Hence $P^a(X)$ lies in the intersection of the rational fixed space with the integral lattice. By taking invariants successively on the disjoint sets of slots, Lemma~\ref{int:minor} identifies this rational space with the span of the list. The module splitting identifies the intersection with its integral span. Conversely every entry of the list belongs to $P^a(X)$ by \eqref{int:pi} and Proposition~\ref{int:toric}. This establishes the integral Betti assertion, including the basis required for Theorem~\ref{intro:B}.

For example, if two distinct labels each contribute just one middle slot, the total degree of those slots is six. The central element $(-I,I)$ still acts by $-1$, excluding a mixed invariant even though the sum of the two degrees is even.
\emph{From the rational group to the integral fixed lattice.}
For the upper bound pass to $\Q_\ell$. Write
$V_{\psi,\ell}=H^3_{\mathrm{\acute et}}(W_{\psi,\overline{\Q}},\Q_\ell)$
and let $\chi_\ell$ be the cyclotomic character. If a K\"unneth
summand has even slots of total degree $2u$ and $d_\psi$ middle
slots of each type, put $d=\sum_\psi d_\psi$. Then $2a=2u+3d$.
The twisted summand is a copy of
\[
 \bigotimes_{\psi}V_{\psi,\ell}^{\otimes d_\psi}
                      \otimes\Q_\ell(a-u).
\]
Here $d$ is even and $\chi_\ell^{a-u}=\nu^{-d/2}$ for the common
multiplier $\nu=\chi_\ell^{-3}$. Thus the action factors through an
algebraic representation of the common-multiplier group. A vector
fixed by $\Gamma_K$ is fixed by its Zariski closure since a vector
stabilizer is closed. The identity component of this closure is
unchanged by the finite extension $K/\Q$. Thus by
Hypothesis~\ref{input} at the chosen prime, the $\Gamma_K$-invariants
are fixed by the product of the
independent symplectic groups. These groups act in disjoint sets of
slots, so taking invariants successively gives the tensor product
of their invariant spaces. Any odd $d_\psi$ kills the summand of
invariants. In fact $-1$ in that factor
alone acts by $(-1)^{d_\psi}$, even when the total number $d$ is even.
Here we apply this argument over the fraction field, including when
$\ell=2$. In all other cases Lemma~\ref{int:minor} gives precisely
the indicated rational span as an upper bound. Every listed product
is fixed with its twist, as it is a cycle over $\Q$.

Let $H_\ell=H^{2a}(X_{\overline\Q},\Z_\ell(a))$. For the inclusion
$C_\ell$ of the signed cycle columns and its retraction $B_\ell$,
we have proved
\[
 H_\ell^{\Gamma_K}
 = H_\ell\cap (H_\ell\otimes\Q_\ell)^{\Gamma_K}
 = H_\ell\cap\operatorname{im}(C_\ell\otimes\Q_\ell)
 = \operatorname{im} C_\ell.
\]
The first equality uses injectivity into the rationalization, and
the last follows by applying $C_\ell B_\ell$ to the intersection.
The twisted class of a cycle over $K$ is fixed by $\Gamma_K$, and the listed cycles already descend to $\Q$. This proves both equalities. The empty product has the single basis vector $1$.
\label{idx:en3}\end{proof}

\begin{rem}\label{remark:sign}
The proof imposes no condition on the reduction of $W_\psi$ at
$\ell$ or on the denominator of $\psi$. It computes invariants in
$\Z_\ell$-cohomology. For example, in the $(3,3)$ summand
on $W_\psi^2$ with twist three, the integral invariant lattice has
rank one over every number field. For any fixed $r\ge1$ one can
pass to a finite extension killing the finite Galois action modulo
$\ell^r$. Over that extension the entire rank-sixteen summand
modulo $\ell^r$ is fixed. In other words, for $T=H^3_{\mathrm{\acute et}}(W_{\psi,\overline\Q},\Z_\ell)^{\otimes2}(3)$ and a suitable finite extension $L$,
\[
   T^{\Gamma_L}/\ell^rT^{\Gamma_L}\simeq\Z/\ell^r
      \ \subsetneq\ (T/\ell^rT)^{\Gamma_L}
       \simeq(\Z/\ell^r)^{16}.
\]
Indeed the kernel of the action on a finite module is open by continuity. This explains why taking integral invariants and then reducing the answer does not compute invariants with finite coefficients.
\end{rem}

\subsection{Relations and ranks}
The preceding construction gives an additive basis. To multiply two basis elements one has to resolve positions used by both diagrams. At such a position a positive even class kills the middle degree, while two odd classes contract using the alternating form. The following presentation makes these local operations explicit and separates them from the linear Pfaffian relations among diagrams with disjoint edges.
For each copy $i$ let $E_i$ be its integral even cohomology ring,
graded by codimension, $E_i^+$ the positive degree ideal, and $z_i$
the point class. We view all these rings inside their tensor product
over $\Z$.

\begin{prop}[Presentation of the cycle image]\label{int:ring}
Adjoin commuting variables $U_{ij}=U_{ji}$ of codimension three to
$\bigotimes_i E_i$, one for each unordered pair of distinct copies
of the same fibre. A presentation of $P^*(X)$ is obtained by imposing
\begin{align}
 E_i^+U_{ij}&=0,& U_{ij}^2&=-4z_i z_j,&
 U_{ij}U_{ik}&=z_i U_{jk},\label{int:prod}\\
 \sum_{M\text{ on }J}\ \prod_{\{i,j\}\in M}U_{ij}&=0
 \quad\text{for }|J|=6.\label{int:pf}
\end{align}
Here $i,j,k$ in the last product of \eqref{int:prod} are distinct
copies of one fibre. The ideal in this presentation includes $E_j^+U_{ij}=0$ by symmetry of the indices. Equation~\eqref{int:pf} sums over all fifteen
perfect matchings of any six copies of one fibre. These relations
also present the integral Tate ring after scalar extension to
$\Z_\ell$ under the arithmetic input of Theorem~\ref{int:main}.
\end{prop}

\begin{proof}\label{proof:loc4}\phantomsection\label{idx:st4}
Even positive degrees times the middle class vanish in a single
copy. For the two other products in \eqref{int:prod} use
$e_cf_d=\delta_{cd}z$, $f_ce_d=-\delta_{cd}z$, and
$e_ce_d=f_cf_d=0$. In the square of the middle diagonal the two
mixed terms for each color each contribute $-z_i z_j$, with a
minus sign from interchanging the middle slots. With just one
common slot, say slot $1$ in $U_{12}U_{13}$, the two mixed terms
for color $c$ give
$z_1(f_{c,2}e_{c,3}-e_{c,2}f_{c,3})$, with the second subscript
specifying the copy. Summing gives the stated contraction.
For example the product of $f_{c,1}e_{c,2}$ with $-e_{c,1}f_{c,3}$ becomes $f_{c,1}e_{c,1}e_{c,2}f_{c,3}=-z_1 e_{c,2}f_{c,3}$. Symmetry under permutation of the copies handles the other choices of the shared slot. In a single colour omit its subscript and put
$Q_{ij}=f_i e_j-e_i f_j$. In expressions with each slot grouped,
\[
 \begin{aligned}
 Q_{12}^2
   &=(f_1e_1)(e_2 f_2)+(e_1 f_1)(f_2 e_2)=-2z_1z_2,\\
 Q_{12}Q_{13}
   &=(f_1 e_1)e_2f_3+(e_1 f_1)f_2 e_3=z_1Q_{23}.
 \end{aligned}
\]
Products of different colours sharing a slot vanish there by
orthogonality. Summing over the two colours gives $-4$ in the
square and coefficient one on each remaining colour in the second
formula.

For disjoint pairs, ordering the odd slots into increasing order
contributes the sign of the permutation that lists the matching
by consecutive endpoint pairs. This is the Pfaffian sign. Together
with the common sign $(-1)^3$ from the three middle diagonals, it
turns the unsigned sum \eqref{int:pf} into the signed tensor
identity. Conversely \eqref{int:prod} eliminates all repeated
endpoints, decreasing the number of variables, and leaves even
decorations only on unused slots. Straightening with
\eqref{int:pf} then gives the basis of Theorem~\ref{int:main}.
For clarity, view a monomial as a multigraph with decorations
in the even rings. A decorated vertex of positive degree incident
to an edge gives zero. A double edge is replaced by two points with
coefficient $-4$. Two different incident edges are replaced by
one edge between their other ends and a point at the common vertex.
This terminates by decreasing edge count. In the resulting matching,
straightening a forbidden nesting decreases $w$ with coefficient a
unit. Thus the quotient is spanned by the stated list over $\Z$.
To see that different choices of reductions cannot introduce a hidden relation, let $R_0=(\bigotimes_i E_i)[U_{ij}]$, let $I_0$ be the displayed ideal and let $\mathcal B$ be the list of surviving decorated matchings. In the composite
\[
 \Z^{(\mathcal B)}\xrightarrow{\ \rho\ }R_0/I_0
             \xrightarrow{\ \Phi\ }P^*(X)
\]
the map $\rho$ is onto by the two decreasing quantities just used. The composite sends a basis to a basis by the integral Betti calculation in Theorem~\ref{int:main}. Given $x\in\ker\Phi$, lift it to $y$ along $\rho$. Then $\Phi\rho(y)=0$ gives $y=0$, so $\Phi$ is injective. This proves completeness of the relations in cohomology.
Whether the same relations
hold modulo rational equivalence is a separate question.
\label{idx:en4}\end{proof}

\begin{rem}\label{int:dual}
There is already an obstruction to an equivariant integral splitting
on $W_\psi^2$ at $\ell=2$. The middle tensor summand with twist
three is self-dual by the integral cup product. Its fixed lattice
is $\Z_2 U_{12}$ by Theorem~\ref{int:main}. Any equivariant linear
functional to $\Z_2$ therefore pairs with a multiple of $U_{12}$.
In fact if $T$ is that summand and $\varphi$ is such a functional, then
\[
 \varphi(x)=\int_{W_\psi^2}x\cup cU_{12}
 \quad(c\in\Z_2),\qquad \varphi(U_{12})=-4c
\]
by \eqref{int:prod}. Consequently no such functional extracts the coefficient of this generator. This distinction
matters when applying the module splitting to products with other
varieties.
\end{rem}

To compare the integral presentation with the dimensions known over $\Q_\ell$, we count basis elements after fixing their middle positions. Only a single sequence of multiplicities for the standard representation of $\Sp_4$ is needed, even when many distinct labels occur.
\begin{cor}[Ranks in each codimension]\label{int:series}
For $n\ge0$ put $C_n=\binom{2n}{n}/(n+1)$, $b_{2n}=C_n C_{n+2}-C_{n+1}^2$,
and $E(t)=1+101t+101t^2+t^3$. Then
\[
 \sum_a \operatorname{rank}_{\Z}P^a(X)t^a
   =\prod_{\psi\in S}\left(
       \sum_{n=0}^{\lfloor m_\psi/2\rfloor}
       \binom{m_\psi}{2n} b_{2n}\, t^{3n}
                        E(t)^{m_\psi-2n}\right).
\]
\end{cor}

\begin{proof}\label{proof:loc5}\phantomsection\label{idx:st5}
This is the integral version of the rational dimension formula of Pineda Montoya \cite[Corollary~19.1]{PM},
with a closed expression for the matching count. Choose the $2n$
middle positions and the even classes on the other copies. It
remains to compute the dimension of the $\Sp_4$-fixed subspace of
the tensor power of order $2n$ of the standard representation.

Write $B_j=\binom{2n}{n+j}$ with zero outside the binomial range.
The multiplicity of weight $(a,b)$ in
$(x+x^{-1}+y+y^{-1})^{2n}$ for $a+b$ even is
$B_{(a+b)/2}B_{(a-b)/2}$, by substituting $x=uv$, $y=u/v$.
By the Weyl character formula \cite[Theorem~26.4]{Etingof} the trivial multiplicity is the
sum of the weight multiplicities at $\rho-w\rho$ with signs
$\det(w)$, where $\rho=(2,1)$ and $w$ runs through the eight signed
permutations. Indeed multiplication by the Weyl denominator and
extraction at $\rho$ selects just the trivial highest weight.
For a dominant weight $\lambda$ the alternating numerator has exponents $w(\lambda+\rho)$. Its orbit meets the open dominant chamber at $\lambda+\rho$ alone. In the substitution above the character becomes
$(u+u^{-1})^{2n}(v+v^{-1})^{2n}$. The signed contributions are as
follows, with $m$ the weight multiplicity.
\[
\begin{array}{c|r@{\qquad}c|r}
 w\rho&\det(w)m(\rho-w\rho)&w\rho&\det(w)m(\rho-w\rho)\\ \hline
 (2,1)&B_0^2&(1,2)&-B_0B_1\\
 (-2,1)&-B_2^2&(-1,2)&B_1B_2\\
 (2,-1)&-B_1^2&(1,-2)&B_1B_2\\
 (-2,-1)&B_3B_1&(-1,-2)&-B_3B_0
\end{array}
\] Their sum is
\[
 (B_0-B_1)(B_0-B_3)-(B_1-B_2)^2.
\]
Pascal's rule gives $C_n=B_0-B_1$, $C_{n+1}=B_0-B_2$ and
$C_{n+2}=2B_0+B_1-2B_2-B_3$, giving the stated determinant. Indeed $C_{n+2}$ is the difference
of the coefficients at the centre and one above it after convolution
by $(1,4,6,4,1)$. Consequently
\[
 C_n C_{n+2}-C_{n+1}^2
 = (B_0-B_1)(2B_0+B_1-2B_2-B_3)-(B_0-B_2)^2.
\]
Thus $b_0,b_2,b_4,b_6,b_8$ are $1,1,3,14,84$ respectively.
As a check sensitive to the labelling, four copies of a single fibre give $E(t)^4+6t^3E(t)^2+3t^6$. Two copies each of two distinct fibres give $(E(t)^2+t^3)^2$. In the first expression all three pairings of the four middle slots occur. In the second only the pairing within each label survives.
\label{idx:en5}\end{proof}

\subsection{Exactly which primes obstruct duality on the cycle image?}
The rank series counts independent cycles. For duality, their order and the integral change of basis from all diagrams matter as well. We first retain every matching so as to exploit the symmetric group action. The unused matchings contribute a free summand to the cokernel. Discarding that free summand recovers the finite group of interest.

Let $D=\dim X$ and $N_X=\max_\psi\lfloor m_\psi/2\rfloor$, with
maximum zero for the empty product. Consider the intersection map
\[
 \delta_X:\bigoplus_a P^{D-a}(X)\longrightarrow
                 \bigoplus_a\operatorname{Hom}_{\Z}(P^a(X),\Z),
 \qquad \beta\longmapsto\big(\alpha\mapsto\textstyle\int_X\alpha\beta\big)
\]
in complementary degrees.

\begin{prop}[Primes of nonperfect duality]\label{int:gram}
With $N_X$ the largest number of disjoint pairs one can choose within a single label, the cokernel of $\delta_X$ is finite. Write $e(X)$ for its exponent,
with $e(X)=1$ for the zero group. Its prime divisors are exactly
\[
 \begin{cases}
  \varnothing & N_X=0,\\
  \{2\} & N_X=1,\\
  \{2,5\} & N_X=2,\\
  \{p\text{ prime}:p\le N_X+3\} & N_X\ge3 .
 \end{cases}
\]
Suppose $p=N_X+3$ is a prime at least five and write $n=N_X$.
With the notation of Corollary~\ref{int:series}, put
\[
 B_k(u)=b_{2k}\quad(0\le k<n),\qquad
 B_n(u)=b_{2n}-C_n+C_n u .
\]
For $j>0$, the multiplicity of $\Z/p^j\Z$ in the $p$-primary
part of the cokernel with target $\operatorname{Hom}_{\Z}(P^a(X),\Z)$ is
\begin{equation}\label{int:smith-series}
 [z^a u^j]\prod_{\psi\in S}
 \left(\sum_{k=0}^{\lfloor m_\psi/2\rfloor}
 \binom{m_\psi}{2k}z^{3k}E(z)^{m_\psi-2k}B_k(u)\right).
\end{equation}
In particular $v_p(e(X))=\#\{\psi:\lfloor m_\psi/2\rfloor=n\}$.
\end{prop}

\begin{proof}\label{proof:loc6}\phantomsection\label{idx:st6}
Pairing the basis above with complementary classes requires the
same middle slots on both sides. Choose dual even bases on the
remaining slots. This gives a direct sum of tensor products of
pairings on the middle slots of individual fibres. Conversely
each such pairing on $2n$ slots for $n\le N_X$ occurs by putting
units and point classes on all other copies.

In a block of $2n$ slots the pairing is nondegenerate over $\Q$.
Indeed the total tensor pairing is perfect and symplectic-group
invariant. By complete reducibility in characteristic zero the
trivial isotypic component is orthogonal to every nontrivial one.
For the integral calculation first include \emph{all} matchings.
Their Gram matrix is
\[
 G_n(-4),\qquad
 G_n(t)_{M,M'}=t^{c(M,M')},
\]
where $c(M,M')$ counts connected components of the union, allowing
double edges. In each component repeated use of \eqref{int:prod}
reduces the cycle to a doubled edge, contributing $-4$.
As the list contains a basis and the other entries are integral
combinations, unimodular operations reduce this matrix to the basis
pairing with a zero block appended. In particular its nonzero
Smith factors are those of the basis pairing.
More explicitly, after reordering let $H$ denote the basis pairing and $[\,I\ \ A\,]$ the coordinates of all matchings in the basis. Then $G_n(-4)=[\,I\ \ A\,]^{\mathsf t}H[\,I\ \ A\,]$. Subtracting the indicated integral combinations from the extra columns and from the extra rows gives $H\oplus0$. This is an equivalence for Smith factors, with no assertion about eigenvalues.

For $n\ge1$ use the spectral decomposition of
\cite[Lemma~4.3 and formulas (3.6), (4.6)]{CM} and \cite[\S3]{ZJ}.
The matrix $G_n(t)$ is a sum of pairwise orthogonal idempotents
indexed by partitions $\lambda$ of $n$, with scalar coefficients
\[
 c_\lambda(t)=\prod_{(i,j)\in\lambda}(t+2j-i-1).
\]
The identity for all integers $t\ge n$ is polynomial, since the
projectors are independent of $t$. We may therefore put $t=-4$.
The nonzero coefficients correspond to diagrams with at most two
columns, since box $(1,3)$ gives zero. For $\lambda=(2^r,1^{n-2r})$
the absolute value is
\[
 d_{n,r}=\frac{(n-r+3)!}{3!}(r+1)!,
 \qquad 0\le r\le\lfloor n/2\rfloor .
\]
Indeed the factors down the first and second columns are $-(i+3)$ and $-(i+1)$ respectively. The total sign is $(-1)^n$.
Thus the basis pairing has cokernel killed by
$\prod_r d_{n,r}$. In fact $q(T)=\prod_r(T-(-1)^n d_{n,r})$
annihilates the rational image of $G=G_n(-4)$. For an integral
vector $v$ in this image, $q(G)v=0$ implies $q(0)v\in
G\Z^{(2n-1)!!}$. This kills the torsion in the full cokernel,
which is the cokernel of the basis pairing. The displayed
factorials, including $d_{1,0}=4$ and $d_{2,0}=20$, $d_{2,1}=8$,
give the claimed upper bounds on prime divisors.
Here $\operatorname{coker}(G)_{\mathrm{tors}}=(G\Q^{(2n-1)!!}\cap\Z^{(2n-1)!!})/G\Z^{(2n-1)!!}$, by clearing denominators. For tensor products, a determinant is a unit locally at a prime whenever every factor determinant is a unit there. The empty pairing has determinant one. For instance
$G_2(-4)=20I_3-4\mathbf{1}\mathbf{1}^{\mathsf t}$ has diagonal
entries $16$ and off-diagonal entries $-4$. Its first determinantal
divisor is $4$, its second is $\gcd(240,80)=80$ and its determinant
is $20^2\cdot8=3200$. Thus the Smith factors are $4,20,40$. In general, with $q(T)=q(0)+Tq_1(T)$,
the annihilation argument is the integral identity
\[
 q(0)v=-Gq_1(G)v,\qquad
 v\in\operatorname{im}(G_\Q)\cap\Z^{(2n-1)!!}.
\]
Neither of the changes of basis used here involves division by an
eigenvalue.

To prove sharpness, work with ordinary tensors as in
Lemma~\ref{int:minor}. Let $S_n$ be the symmetric group and set
\[
 v_n=\sum_{\sigma\in S_n}T_{M_\sigma},
 \qquad M_\sigma=\{\{i,n+\sigma(i)\}:1\le i\le n\}.
\]
Each tensor here differs from the associated cycle class only by
a sign. The tensor $v_n$ is symmetric separately in its first
and last $n$ positions. Hence a matching with an edge internal
to either half pairs with it to zero, by antisymmetry. Against any
$T_{M_\tau}$ the pairing has absolute value
\[
 \sum_{\sigma\in S_n}4^{\,\#\mathrm{cycles}(\tau^{-1}\sigma)}
                 =4\cdot5\cdots(n+3).
\]
Indeed in the ordinary tensor pairing one contracts $\omega$ with
the alternating form in each position. In a symplectic basis with
form matrix $J$, each step around a bipartite component contracts
$JJ^{\mathsf t}=I_4$, leaving trace four per component. The
K\"unneth sign for pairing two tensors of these degrees is common
to every term. The last equality follows by inserting the new
letter into a cycle or making it a singleton.
One can see the absence of relative signs by first contracting at each left vertex. For the two right-hand indices $b,d$ this gives $\sum_{a,c} J_{ab}J_{cd}J_{ac}=J_{bd}$. Contracting at a right vertex then gives $\sum_b J_{bd}J_{be}=\delta_{de}$. The last index on each loop has four choices.

For a prime $p\ge5$ with $p\le N_X+3$ take $n=p-3$. The pairing
vanishes modulo $p$ while the coefficient of
$e_1^{\otimes n}\otimes f_1^{\otimes n}$ is $n!$, a unit modulo
$p$. For $p=3$ and $N_X\ge3$ take $n=3$ and the word
$e_1e_1e_2f_1f_1f_2$, of coefficient two. Finally for $p=2$ and
$N_X\ge1$ the single edge has self-intersection $-4$. In each case
there is a nonzero radical modulo $p$, as required.
Indeed each indicated word detects a nonzero vector modulo $p$ in the ambient tensor module and hence also in the matching span modulo $p$. Its pairings with all columns are zero there. This proves divisibility of the determinant of an actual basis block. This completes the determination of the set of primes.

\emph{The first occurrence of a prime.}
Now let $p=n+3\ge5$ be prime. In degrees $2k<2n$ all nonzero Smith factors are $p$-units. At $2n$ only $d_{n,0}=p!/6$ is divisible by $p$, and its valuation is one. Concluding directly from this spectral calculation would require an integral splitting. We give the requisite splitting for just one summand.

Let $M$ be the free module on the matchings over the local ring $A=\Z_{(p)}$, with the permutation action of $S_{2n}$. In the rational matching representation the summand with parameter $\lambda$ is the irreducible representation indexed by $2\lambda$ (double each row), with multiplicity one. This is the spherical decomposition in \cite[Lemmas~4.3 and 4.4, formula~(4.6)]{CM}. For $\lambda=(1^n)$ the shape is $(2^n)$. Its hook lengths are $n+1,\ldots,2$ down the first column and $n,\ldots,1$ down the second. By the hook length formula \cite[Theorem~5.17.1]{IntroRep} its dimension is
\[
 \frac{(2n)!}{(n+1)!\,n!}=C_n .
\]
Let $\chi$ be this character. Its values are integers. Indeed each is a sum of roots of unity, and a cyclotomic conjugation replaces a permutation by a power prime to its order, preserving cycle type. Thus the value is both rational and an algebraic integer. The element
\[
 \epsilon=\frac{1}{n!(n+1)!}
             \sum_{\sigma\in S_{2n}}\chi(\sigma^{-1})\,\sigma
          \ \in A[S_{2n}]
\]
is defined over $A$ since $n+1=p-2$. Over characteristic zero it acts as the identity on the indicated summand and as zero elsewhere. Indeed it is central, and on an irreducible representation of character $\theta$ its trace is $C_n\langle\chi,\theta\rangle$ by character orthogonality. Dividing by $\theta(1)$ gives its scalar. Hence $\epsilon^2=\epsilon$ also on $M$, by torsion-freeness.

The decomposition $M=\epsilon M\oplus(1-\epsilon)M$ is preserved by $G_n(-4)$, which commutes with permutations. Both summands are free over the local principal ideal domain $A$. On the first the map is multiplication by $(-1)^n p!/6$ on $C_n$ coordinates, since the equality holds over $\Q$. On the second apply the previous polynomial argument to the nonzero eigenvalues with $r>0$. Their product is a unit in $A$, so the cokernel there is torsion-free, even if zero eigenvalues occur. Removing the free cokernel from redundant matchings, the basis map has precisely $C_n$ Smith entries of valuation one and $b_{2n}-C_n$ of valuation zero.

Explicitly, if $G=G_n(-4)$ and $M'=(1-\epsilon)M$, then
\[
 \operatorname{coker}_A(G)\simeq
       (\epsilon M)/p(\epsilon M)\oplus M'/GM'.
\]
For the last term the annihilating polynomial on $\operatorname{im}(G|_{M'\otimes\Q})$ has unit constant term. If $p^a v\in GM'$ with $v\in M'$, then $v$ lies in that rational image, so the polynomial identity expresses $v$ itself as $G$ applied to an element of $M'$. This verifies saturation of the second block independently of its rank.
For a direct sum, the counts of entries of a given valuation add. For a tensor product, one can tensor the two invertible changes of bases on each side of the Smith forms, so the valuations add pairwise. Recording each valuation $j$ by $u^j$ therefore turns these two operations into addition and multiplication. A choice of $2k$ middle positions contributes codimension $3k$ and polynomial $B_k(u)$. Each remaining slot contributes $E(z)$ because its pairing is perfect. This proves \eqref{int:smith-series}. Each label admitting $k=n$ contributes one to the maximal $u$-degree, with positive coefficient. This proves the exponent assertion.

\smallskip
\noindent\emph{The ambient lattice and the exact denominator.}
For $0\le a\le D$ write $H_a=H^{2a}(X(\C),\Z)$, $P_a=P^a(X)$
and let $C_{X,a}$ denote the cokernel of the $a$th block of
$\delta_X$. The annihilator $P_a^\perp$ is taken in $H_{D-a}$.
Restriction of the ambient pairing gives
\[
 \begin{gathered}
 0\longrightarrow P_a^\perp\longrightarrow H_{D-a}
      \xrightarrow{\ r_a\ }P_a^\vee\longrightarrow0,\qquad
 r_a(y)(x)=\int_X x\cup y,\\
 C_{X,a}\simeq H_{D-a}/(P_a^\perp+P_{D-a}).
 \end{gathered}
\]
Indeed $P_a$ is a direct summand by the word calculation, so every
integral functional on it extends to $H_a$. Integral Poincar\'e
duality represents the extension by a class in $H_{D-a}$. Restricting
$r_a$ to $P_{D-a}$ gives exactly the block of $\delta_X$. Thus
$H_a/P_a$ is free, whereas $C_{X,a}$ records the index after imposing
the additional condition that the representing class belong to the
cycle ring. On the square the middle block gives $\Z/4\Z$ by
\eqref{int:prod}, and the complementary even blocks are perfect.

Now assume Hypothesis~\ref{input} at $\ell$ and use
$H_{a,\ell}=H^{2a}_{\mathrm{\acute et}}(X_{\overline\Q},\Z_\ell(a))$.
The target $\Z_\ell$ of a functional carries the trivial action.
The twists on complementary degrees add to $D$, so trace duality
identifies $\operatorname{Hom}_{\Gamma_K}(H_{a,\ell},\Z_\ell)$
with $(H_{D-a,\ell})^{\Gamma_K}=P_\ell^{D-a}(X)$, the equality
following from Theorem~\ref{int:main}. Therefore
\begin{equation}\label{int:coordinate}
 \operatorname{coker}\!\left(
  \operatorname{Hom}_{\Gamma_K}(H_{a,\ell},\Z_\ell)
   \xrightarrow{\ \mathrm{res}\ }
  \operatorname{Hom}_{\Z_\ell}(P^a_\ell(X),\Z_\ell)\right)
  \simeq C_{X,a}\otimes\Z_\ell .
\end{equation}
Extending all scaled basis coordinates is equivalent to killing this
cokernel by the chosen scalar. Taking all degrees gives the least power
$\ell^{v_\ell(e(X))}$. In particular an equivariant retraction exists
in every degree exactly when $\ell\nmid e(X)$, since the fixed lattice
has trivial action and the extensions of its coordinates assemble to a
retraction. This proves Theorem~\ref{intro:B}. The least scalar for
this extension problem need not be sharp for the mixed cycle
cokernels below.
\label{idx:en6}\end{proof}

\begin{rem}[A matching calculation in higher rank]\label{int:higher}
The same local splitting computes the first occurrence of $p>2g$ prime for the full matrix $G_k(-2g)$ when $g\ge2$. Put $n=p-2g+1$. Nonzero eigenvalues correspond to diagrams of width at most $g$. Each box contributes an absolute factor $2g+i+1-2j$, between $2$ and $2g+k-1$. For $k<n$ these are units at $p$, and for $k=n$ the unique box that can contribute $p$ is $(n,1)$, forcing the single column. The projector above remains integral because $n+1=p-2g+2<p$. Thus the $p$-primary torsion of the full cokernel is zero for $k<n$ and $(\Z/p\Z)^{C_n}$ for $k=n$. This statement concerns a matching matrix alone.
\end{rem}

We return to the mirror products. Let a class on a mixed product have integral coordinates with respect to the constructed basis on its first factor. To prove that the coordinates themselves are algebraic we need correspondences implementing the dual basis. Multiplying by $e(X)$ produces such correspondences. The next argument also explains why this denominator drops out of the equivalence of surjectivity statements.

\begin{cor}[Mixed cycle cokernels]\label{int:coker}
For a smooth projective $Z/K$ write $T^j_\ell(Z)$ for the integral
Tate classes over $K$ and $C^j_\ell(Z)$ for their quotient by the
image of $\mathrm{CH}^j(Z)\otimes\Z_\ell$. Suppose $B/K$ is smooth
projective with torsion-free geometric $\Z_\ell$-cohomology, and in
codimension $j$ exterior product gives, after tensoring with
$\Q_\ell$, the isomorphism
\[
 \bigoplus_a P^a_\ell(X)\otimes T^{j-a}_\ell(B)
                    \longrightarrow T^j_\ell(X_K\times B).
\]
Then this is already an isomorphism over $\Z_\ell$. The induced map
\[
 \bigoplus_a P^a_\ell(X)\otimes C^{j-a}_\ell(B)
               \longrightarrow C^j_\ell(X_K\times B)
\]
is surjective with kernel killed by $e(X)$. In particular it is an
isomorphism for every $\ell$ outside the list of
Proposition~\ref{int:gram} for which the hypotheses hold.
\end{cor}

\begin{proof}\label{proof:loc7}\phantomsection\label{idx:st7}
By integral K\"unneth and the direct summand property, the basis of
$P^a_\ell(X)$ extends to an integral basis of the corresponding
cohomology group. In these coordinates the assumed rational equality
forces all complementary coordinates to vanish. The remaining
coefficients are integral and invariant because the basis classes
are fixed and the cohomology of $B$ injects into its rationalization.
This proves integral equality. Since the basis classes are algebraic over $K$,
their exterior product with any algebraic class of $B$ is algebraic.
More precisely, write $A^r(B)$ for the integral cycle image and $M$
for the direct sum on the left before taking cycle cokernels.
In these coordinates the map is
\[
 M/\bigoplus_a\big(P^a_\ell(X)\otimes A^{j-a}(B)\big)
     \longrightarrow M/A^j(X_K\times B),
\]
where the latter image is transported back by the isomorphism.
Freeness of each $P^a_\ell(X)$ identifies the first quotient with
the direct sum of the tensor products with the cokernels. Thus exterior product descends to the indicated surjection.

For a basis vector $\alpha$ of $P^a(X)$, the coordinate functional
multiplied by $e(X)$ is represented by some
$\beta\in P^{D-a}(X)$ by definition of the exponent. If a sum of
exterior products is a cycle class over $K$, multiply it by the
pullback of $\beta$ and push forward to $B$. This realizes
$e(X)$ times its $\alpha$-coordinate by a cycle over $K$.
If $\gamma=\sum_{\alpha'}\alpha'\boxtimes c_{\alpha'}$ is the class in question, the formula is
\[
 (p_B)_*(p_X^*\beta\cup\gamma)
  =\sum_{\deg\alpha'=2a}\left(\int_X\beta\alpha'\right)c_{\alpha'}
  =e(X)c_\alpha .
\]
The pushforward lowers codimension by $D$ and the twist by $D$, so the answer belongs to $T^{j-a}_\ell(B)$. Even degrees produce no Koszul sign. All operations are defined on Chow groups over $K$ before applying the cycle map.
Specifically, let $S$ denote the displayed surjection on cokernels and let $R$ send the class of $\gamma$ to the list of the above pushforwards modulo the cycle images on $B$. The projection formula for cycles makes $R$ well defined, and
\[
 R S=e(X)\operatorname{id},\qquad S R=e(X)\operatorname{id}.
\]
The second identity follows from the first by surjectivity of $S$.
Doing this for all coordinates gives the kernel bound. In particular surjectivity on $B$
implies surjectivity on the product even at a prime dividing $e(X)$.
Only injectivity on the indicated quotient uses the local unit
condition on $e(X)$ as a sufficient hypothesis.
\label{idx:en7}\end{proof}

\subsection{Integral and rational Hodge surjectivity}
The input from arithmetic bounds the classes of complex algebraic cycles by specialization. It gives no corresponding bound on a Hodge class whose algebraicity is unknown. We therefore identify the integral cycle image first, and then measure its quotient inside the integral Hodge classes.

\begin{cor}[The Betti lattice and the Hodge cokernel]\label{int:hodge}
Assume \cite[Theorem~A]{PM} at one
prime for the tuple under consideration. With $\operatorname{Hdg}^{2a}_R(X)$ denoting type $(a,a)$ classes for $R=\Z,\Q$, one has
\[
 \begin{aligned}
 \mathrm{cl}_B(\CH^a(X_\C))&=P^a(X),\\
 \operatorname{Hdg}^{2a}_\Z(X)/P^a(X)&\simeq
     \Z^{\,\dim_\Q\operatorname{Hdg}^{2a}_\Q(X)-\operatorname{rank}_\Z P^a(X)} .
 \end{aligned}
\]
In particular rational and integral Hodge surjectivity are equivalent in each codimension on this fixed product.
Under the additional period hypothesis of \cite[Theorem~E]{PM}, the integral Hodge classes equal $P^a(X)$ in every codimension.

More generally let $Y$ be a smooth projective complex variety with torsion-free integral cohomology. Write $\operatorname{Hdg}^{2b}_R(Y)$ for its classes of type $(b,b)$ with coefficients in $R=\Z$ or $\Q$. Suppose for every $j$ that
\begin{equation}\label{int:mixed-hodge}
 \operatorname{Hdg}^{2j}_\Q(X\times Y)=
 \bigoplus_{a+b=j} P^a(X)_\Q\otimes_\Q \operatorname{Hdg}^{2b}_\Q(Y)
\end{equation}
under exterior product, with $P^a(X)_\Q=P^a(X)\otimes\Q$. The same equality holds over $\Z$, and integral Hodge surjectivity in every degree for $X\times Y$ is equivalent to that for $Y$.
\end{cor}

\begin{proof}\label{proof:loc8}\phantomsection\label{idx:st8}
Spread the integral components of a complex cycle to a flat family
over a smooth connected variety $B$ of finite type over
$\overline{\Q}$, after shrinking. Concretely, choose a finitely
generated $\overline{\Q}$-subalgebra of $\C$ carrying their equations
and restrict to a smooth open set on which the closures are flat
of the required relative dimension. The embedding of its fraction
field into $\C$ gives the original complex fibre. The class on
$X(\C)\times B(\C)$ restricts to the fibre classes by compatibility
with flat families. These restrictions are equal since $B(\C)$
is path connected. Specializing at a closed $\overline{\Q}$-point
therefore preserves the Betti class. The resulting cycle is defined
over a finite extension of $\Q$.
More explicitly let $\mathcal Z\subset X_\C\times B_\C$ be one spread after complex base change. Write $\iota_b$ for the inclusion of the fibre at $b$. On the smooth irreducible open base, for the original point $b$ and an algebraic point $b_0$ the comparison is
\[
 \mathrm{cl}_B(\mathcal Z_b)=\iota_b^*\mathrm{cl}_B(\mathcal Z)
        =\iota_{b_0}^*\mathrm{cl}_B(\mathcal Z)
        =\mathrm{cl}_B(\mathcal Z_{b_0}) .
\]
The middle equality is topological. The two outer ones are statements about cycles with integral coefficients. Each point of $B(\C)$ is a regular immersion in $B_\C$. Flatness gives the fundamental cycle of its fibre under refined pullback \cite[Chs.~6, 19]{Fulton}. Path connectedness identifies the pullback maps on singular cohomology of the constant product by homotopy. A special fibre may have multiplicities, which are retained in its fundamental cycle.

By Theorem~\ref{int:main} at the chosen prime and comparison the
original class lies in the scalar extension of $P^a(X)$. The
integral direct summand property puts it in $P^a(X)$ itself. To see
why a single prime suffices, set $H=H^{2a}(X(\C),\Z)$ and
$D=H/P^a(X)$. Then
\[
 D\cong\Z^b\ \hookrightarrow\ D\otimes\Z_\ell\cong\Z_\ell^b.
\]
The image of the transported class in the target is zero by
Theorem~\ref{int:main} over a number field of definition of the
specialized cycle. Injectivity forces its
image in $D$ to vanish.
Conversely all the generators are algebraic. The quotient of
integral Hodge classes by $P^a(X)$ thus embeds in a free abelian
group of finite rank. Its rationalization is the rational Hodge
cokernel, since rational Hodge classes admit integral multiples.
More explicitly, writing $\operatorname{Hdg}^{2a}_\Z$ for the
integral classes of type $(a,a)$,
\[
 \frac{\operatorname{Hdg}^{2a}_\Z}{P^a(X)}
 \ \hookrightarrow\ D,\qquad
 \left(\frac{\operatorname{Hdg}^{2a}_\Z}{P^a(X)}\right)\otimes\Q
 \simeq
 \frac{\operatorname{Hdg}^{2a}_\Q}{P^a(X)\otimes\Q}.
\]
The first group vanishes if its rationalization vanishes because
it has no torsion.
This proves the equivalence. Determining the full Hodge space
requires a further argument. Proposition~\ref{prop:hodAux} supplies
it under the period theorem of \cite{Orbit}.
Together with Theorem~\ref{int:main} this proves Theorem~\ref{intro:A}.

For the conditional assertion, Pineda Montoya's period-orbit hypothesis \cite[Hypothesis~1.1]{PM} requires rational descent of the connected $2$-adic monodromy group in Betti coordinates and preservation of the stated polynomial relations on a comparison matrix under left translation by that group. Applied to the systems of \cite[Theorem~E]{PM}, the resulting rational Hodge theorem gives $\operatorname{Hdg}^{2a}_\Q(X)=P^a(X)_\Q$. The preceding injection then gives integral equality. This use of the period orbit is separate from the arithmetic input.

For the mixed assertion, split every $H^i(X,\Z)$ into a basis of the prescribed cycles, empty in odd degree, and a complementary integral basis. K\"unneth has no torsion term. By \eqref{int:mixed-hodge}, the coordinates of any integral Hodge class on the complementary vectors vanish rationally. They vanish integrally since $H^*(Y,\Z)$ has no torsion. The remaining coordinates belong to $H^{2b}(Y,\Z)\cap\operatorname{Hdg}^{2b}_\Q(Y)$, which is $\operatorname{Hdg}^{2b}_\Z(Y)$ by definition. Conversely all these products are Hodge classes. Algebraicity on $Y$ therefore gives algebraicity on $X\times Y$, and restriction to a complex point of $X$ gives the converse by refined pullback.

For example, \eqref{int:mixed-hodge} is the conclusion of \cite[Theorem~19.3]{PM} when $Y$ comes from the auxiliary systems allowed in \cite[Theorem~19.2]{PM} at $2$ and the period-orbit hypothesis is imposed on the joint sum with the mirror systems and the Tate line. No assertion about values of hypergeometric periods from \cite[Theorem~D]{PM} is needed in this argument.
\label{idx:en8}\end{proof}

\subsection{How much of a defect survives at five?}\label{int:survive}
Take the assumptions of Corollary~\ref{int:coker} at $\ell=5$
in every codimension, and assume $5C^c_5(B)=0$ for all $c$.
Write $F_B(x)=\sum_c\dim_{\F_5} C^c_5(B)x^c$, and likewise for
$X_K\times B$. Let $P_X(x)$ be the polynomial of
Corollary~\ref{int:series} and put
\[
 U_X(x)=\prod_{\psi\in S}
 \left(\sum_{k=0}^{\lfloor m_\psi/2\rfloor}
 \binom{m_\psi}{2k}x^{3k}E(x)^{m_\psi-2k}\right).
\]
\begin{prop}[Two polynomial bounds at five]\label{int:twoBounds}
The mixed cokernels are killed by five. Coefficientwise one has
\[
 U_X(x)F_B(x)\ \le\ F_{X_K\times B}(x)\ \le\ P_X(x)F_B(x).
\]
The lower bound counts a split summand. If $m_\psi\le3$
at every label, both bounds are equal. If $F_B\ne0$, write
$a,b$ for its least and greatest exponents. Then
\[
 C^j_5(X_K\times B)\ne0\quad\Longleftrightarrow\quad
 [j-D,j]\cap\operatorname{supp}(F_B)\ne\varnothing .
\]
The bounds coincide at least for $j<a+6$ and $j>b+D-6$.
\end{prop}
\begin{proof}\label{proof:int:twoBounds}
The surjection of Corollary~\ref{int:coker} gives the annihilator
and upper bound. Split the mirror slots by middle projectors and
rank-one even projectors as in Proposition~\ref{int:gram}. For
each choice of $2k$ middle slots at one label, take one matching
made with middle diagonals. Its pairing with itself is $(-4)^k$,
a unit at five. Pair each even element with its dual.
Taking exterior products over labels gives an element and an
algebraic dual for every block counted by $U_X$, after dividing
by a unit. Other blocks pair to zero by degree or by the even dual
basis. Multiplying and pushing forward as in
Corollary~\ref{int:coker} gives simultaneous left inverses on the
cycle cokernels. In fact the whole matrix $G_k(-4)$ is all ones
modulo five, so within a fixed matching block this procedure with
pair products detects only a single coordinate modulo five.

The term with no middle slots gives positive coefficients in all
degrees from zero to $D=\dim X$. Both bounding polynomials therefore
give exactly the asserted support. The first possible difference in
a single label occurs with four middle slots since $b_0=b_2=1$.
These consume at least six units of codimension and of complementary
codimension. This proves both equality ranges.
\end{proof}

For example, let $B=D_t^3\times W_t$ with $t\in\Q\setminus\{0,1,-1\}$
outside $S$. Assume joint monodromy on $S\cup\{t\}$ and the
single-parameter hypotheses of \cite[Proposition~7.22]{Series03}.
The rational factorization holds after every finite extension.
Indeed the independent symplectic factors on the new mirrors act
trivially on the old mirror and the complementary surface factors,
as in the proof of \cite[Corollary~7.5, Step~1]{Series03}.
Taking their invariants gives $P_X$ in the corresponding degrees,
with all basis elements fixed after twisting. Taking the remaining
invariants gives precisely the fixed spaces on $B$.
If $\sqrt5\in K$ and the divided class fails to be algebraic
over $K$ with $\Z_5$ coefficients, $F_B=x^6$. For $X=W_u^4$,
$u\ne t$, the bounds differ only by $2x^{12}$ since $b_4=3$.

The same calculation works with the geometric groups of
\cite[Corollary~7.23]{Series03}, now requiring failure over every
finite extension. Indeed the surjection and the indicated left
inverses commute with extension and pass to the filtered colimit.
Every term on the mixed side is killed by five, so integral
comparison \cite[Corollary~3.7]{Series06} identifies the limits
with Hodge torsion at five. For any other prime the same rational
factorization and Corollary~\ref{int:coker} give zero from the
vanishing for $B$. Thus this computation needs no period input.

\section{A fixed auxiliary variety}
A product with a fixed variety $Y$ creates a different problem from increasing a mirror multiplicity. The representation on $Y$ could contain the same simple Lie algebra as a mirror, allowing new mixed tensors. We test for such a coincidence with the ten-dimensional adjoint representation. This test has two benefits. The dimension of $Y$'s cohomology bounds the number of possible coincidences, and characteristic polynomials at good places remove the apparent dependence on $\ell$. The argument imposes no semisimplicity hypothesis on the auxiliary system.

\begin{prop}[A uniform finite exceptional set]\label{ext:aux}
Assume \cite[Theorem~A]{PM}. For any fixed smooth projective $Y/K$
over a number field there is a finite set $E(Y)$ of nonzero smooth
rational mirror parameters, independent of coefficient prime and
finite base extension. For $X$ a product of arbitrary powers of
mirrors outside this set and $B=Y^b$, $b\ge1$, every finite extension $L/K$ and every $\ell$ satisfy
\[
 T^j_\ell(X_L\times B_L)\otimes\Q_\ell
   =\bigoplus_{a=0}^D P^a_\ell(X)\otimes_{\Z_\ell}
                    (T_\ell^{j-a}(B_L)\otimes\Q_\ell)
\]
under exterior product, with out-of-range groups zero. Here the fixed groups are taken over $L$.
For each $\ell$ where $Y$ has torsion-free $\Z_\ell$-cohomology,
integral Tate surjectivity in all codimensions for $B$ is equivalent
to that for $X\times B$. One may take
\[
 |E(Y)|\le \left\lfloor \frac{1+\sum_i b_i(Y)}4\right\rfloor .
\]
\end{prop}
\begin{proof}\label{proof:loc9}\phantomsection\label{idx:st9}
\emph{The kernel for a finite list.}
Put $A=\Q_\ell(1)\oplus\bigoplus_i H^i(Y_{\bar K},\Q_\ell)$. For a finite list $S$, let $G$ be the Zariski closure on $A\oplus\bigoplus_{t\in S}V_t$ and $H$ that on $A$. Use $\mathfrak g,\mathfrak h$ for their Lie algebras. Projections onto the closures of any sublists are surjective on groups and Lie algebras. Indeed the algebraic image is closed, the original image is dense in the target closure and quotient maps of algebraic groups in characteristic zero are smooth \cite[Chs.~3, 5, especially Proposition~5.46]{Alg}. We may extend the scalars to an algebraic closure in the Lie algebra arguments.

For $S\ne\varnothing$ the projection on the mirrors alone is the full common-multiplier group. Its kernel under the multiplier is the product of the symplectic groups, contained in the projected group by Hypothesis~\ref{input}, and the multiplier $\chi_\ell^{-3}$ is dense in $\mathbb G_m$. The ambient common-multiplier group is connected, being covered over the algebraic closure by the product of a common scalar torus and the symplectic groups. Consequently the traceless projections
\[
 q_t:\mathfrak g\to\mathfrak{sp}(V_t),\qquad
 X\longmapsto X_t-\tfrac14\operatorname{tr}(X_t)I
\]
give a simultaneous surjection. Here $X_t$ is the $V_t$ component and subtracting its scalar part preserves brackets. On $\mathfrak k=\ker(\mathfrak g\to\mathfrak h)$ the scalar parts vanish, since the Tate line records the multiplier. Thus $\mathfrak k$ identifies with an ideal in $\bigoplus_t\mathfrak{sp}(V_t)$, and equals a sum of some of these simple factors. Call the omitted labels exceptional at $\ell$. For any sublist the map on these kernels is surjective, since a lift of an element with zero $A$-component still has zero $A$-component. Thus membership can be tested on one label at a time. It is unchanged by finite base extension.
Indeed on the common-multiplier Lie algebra
\[
 X_t^{\mathsf t}J+JX_t=d\nu(X)J,\qquad
 \operatorname{tr}(X_t)=2d\nu(X),\qquad d\nu=-3\,d\chi_\ell.
\]
The trace formula follows by multiplying the first equation by
$J^{-1}$ and taking traces. The projections $q_t$ together are onto,
so for $x\in\mathfrak k$ the brackets with arbitrary lifts of single
factor elements generate inside $\mathfrak k$ an ideal of that
factor. This ideal is the entire factor whenever $q_t(x)\ne0$,
since the centre of $\mathfrak{sp}_4$ is zero and the Lie algebra
is simple. Thus the test on one label detects an actual independent
ideal even when the other labels are present.

\emph{Finiteness.}
For the missing labels, the maps $q_t$ vanish on $\mathfrak k$ and induce one surjection from $\mathfrak h$ to their product. Its solvable radical maps to zero, so a Levi subalgebra maps onto that product \cite[Theorem~16.7]{Etingof}. A semisimple Lie algebra is a direct sum of simple ideals. The kernel is a sum of some ideals and the complementary sum is a copy of the product. This copy acts faithfully on $A$ because $\mathfrak h\subset\operatorname{End}(A)$. Restrict to it and decompose $A$ into irreducibles. Each is a tensor product of irreducibles for the individual ideals, by successive isotypic decomposition. A nontrivial representation of $\mathfrak{sp}_4$ has dimension at least four, since simplicity makes it faithful and $10>3^2$. A constituent involving $k>0$ ideals therefore has dimension $\ge4^k\ge4k$. Since each ideal occurs, the finite list contains at most $\lfloor\dim(A)/4\rfloor$ exceptions. The same bound holds on the union of all lists because any violation would already occur on a finite list.

More precisely, let $\mathcal R$ be the multiset of irreducible summands of $A$ restricted to that product of simple ideals and let $k_R$ count the ideals acting nontrivially on $R$. Then, writing $E_\ell$ for the exceptional labels,
\[
 4|S\cap E_\ell|\le 4\sum_{R\in\mathcal R} k_R
            \le \sum_{R\in\mathcal R}\dim R=\dim A .
\]
This bounds a set at a fixed prime. Uniformity requires the following comparison, since a bound independent of $\ell$ alone would allow the labels to vary with $\ell$.
\emph{Change of coefficient prime.}
For a missing label the map $\mathfrak h\to\mathfrak{sp}(V_t)$ is equivariant for the full $G_K$ acting by conjugation, since each projection and the trace subtraction commute with conjugation. The target is $\operatorname{Sym}^2 V_t(3)$ as a Galois module. Indeed contracting one leg with the alternating form $V_t\otimes V_t\to\Q_\ell(-3)$ identifies symmetric tensors, after the twist, with infinitesimal symplectic endomorphisms. The defining equation is $\langle Tu,v\rangle+\langle u,Tv\rangle=0$. Explicitly,
\[
 (uv)\otimes c\longmapsto
 \big[w\mapsto c(\langle w,u\rangle v+\langle w,v\rangle u)\big],
 \qquad c\in\Q_\ell(3).
\]
Substitution gives the displayed equation. Lowering an index by
the form identifies the target with symmetric bilinear forms, so
the map is bijective in characteristic zero. The factor $c$
contracts the value in $\Q_\ell(-3)$, giving equivariance. Hence $\operatorname{Sym}^2 V_t(3)$ is a subquotient of $\operatorname{End}(A)$. At every common good place $v\nmid\ell$ this gives the divisibility
\begin{equation}\label{eq:test}
 \det(T-F_v\mid\operatorname{Sym}^2 V_t(3))\
 \bigm|\ \det(T-F_v\mid\operatorname{End}(A)).
\end{equation}
These polynomials are rational and independent of the coefficient prime. For each smooth projective variety the zeta function is recovered from point counts by the trace formula. Purity separates its factors by degree \cite[\S\S25--27, 33]{LEC}. The roots for the indicated constructions are then products and ratios of the roots in each degree, with multiplicities even in the presence of Jordan blocks.

Conversely, divisibility at all but finitely many common good places forces exceptionality at any chosen prime $\ell'$. In the joint algebraic group at $\ell'$, vanishing of all coefficients of the remainder of monic polynomial division is a closed conjugation-invariant condition. Chebotarev density \cite[Ch.~VII, Theorem~13.4]{Neukirch} puts the full Galois image in this closed set, hence also its algebraic closure. If the label were separate, the kernel on $A$ in the one-label group would contain $\Sp(V_t)$ acting alone. Indeed it has the full symplectic Lie algebra and is contained in the symplectic group, which is connected. For a diagonal symplectic element with eigenvalues $u,u^{-1},1,1$, $u^2\ne1$, the left polynomial has a root $u^2$ whereas every root on the right is one. This contradicts divisibility. This proves both the test and independence of $\ell$. In terms
of roots, if $\lambda_1,\ldots,\lambda_4$ belong to $V_t$ and
$\beta_1,\ldots,\beta_d$ to $A$, with multiplicities, the divisibility
at a geometric Frobenius of residue norm $q$ reads
\[
 \prod_{1\le i\le j\le4}(T-q^{-3}\lambda_i\lambda_j)
 \ \bigm|\ \prod_{1\le r,s\le d}(T-\beta_r/\beta_s).
\]
One failure at a common good place away from the coefficient prime
therefore excludes that label. A finite number of successes alone
does not establish exceptionality.

\emph{Extraction of the auxiliary coefficients.}
Outside the resulting set $E(Y)$ the kernel contains the separate symplectic product by the same Lie algebra argument. It acts trivially on the Tate line and on all tensor powers of the cohomology of $Y$. In a K\"unneth summand a fixed class must therefore lie in the mirror invariant space tensored with the remaining space. The former vanishes in odd degree and in degree $2a$ is $P^a(X)\otimes\Q_\ell$ after twisting by $a$, by Lemma~\ref{int:minor}. Every vector in the latter mirror space is fixed over $K$. Expanding in its basis forces each remaining coefficient to be fixed with twist $j-a$. Conversely all such exterior products are fixed. This gives the required rational equality even over finite extensions. If the cohomology of $Y$ is free at $\ell$, so is that of $Y^b$ by K\"unneth. Apply Corollary~\ref{int:coker} for one implication. Conversely a class pulled back from $B$ is recovered by intersecting with the pullback of the degree-one cycle on $X$ from Proposition~\ref{int:toric} and pushing to $B$. This extraction is integral for every prime. Indeed, for
the degree-one class $z_X$ and any fixed class $u$ on $B$,
\[
 (p_B)_*(p_X^*z_X\cup p_B^*u)=\deg(z_X)u=u.
\]
For this equivalence no division by $e(X)$ occurs.
\label{idx:en9}\end{proof}

\section{A spectral criterion for auxiliary varieties}\label{aux:section}
Fix a prime $\ell$ and a number field $K$. Use the convention that
$\Q_\ell(-1)$ has Hodge--Tate weight $1$. Write $V_t$ for the third
cohomology of the mirror with rational coefficients in the realization
under consideration. Here the labels are distinct elements of
$\Q\setminus\{0,1\}$ and
\[
 X=\prod_{t\in\Lambda}W_t^{n_t}.
\]
The criterion below gives a case in which the exceptional set of
Proposition~\ref{ext:aux} can be omitted entirely. The rational conclusions
for curves, abelian varieties, surfaces and tensor constructions on
abelian cohomology already occur in
\cite[Theorem~C, Corollary~16.1 and Theorem~19.2]{PM}. We isolate
the weight obstruction because it works for generators of unrestricted
weight range and also gives information on the integral problem.

\begin{lem}[Four consecutive weights]\label{aux:spectrum}
Assume the monodromy assertion of \cite[Theorem~A]{PM}. Let
$N_1,\ldots,N_m$ be continuous finite dimensional $\Q_\ell$-representations
of $G_K$, Hodge--Tate at one common place above $\ell$. Suppose no
$N_i$ has all four weights $a,a+1,a+2,a+3$ for any integer $a$.
Writing $U$ for the joint representation
\[
 \bigoplus_t V_t\ \oplus\ \Q_\ell(-1)\ \oplus\ \bigoplus_i N_i
\]
we have
\[
 \left(\prod_t\Sp(V_t)\right)\times\{1\}\times\{1\}
           \subseteq \overline{\rho_U(G_K)}^{\,\mathrm{Zar},\circ}.
\]
The assertion holds over every finite extension.
\end{lem}
\begin{proof}\label{proof:loc10}\phantomsection\label{idx:st10}
\emph{The grading lives in the joint group.}
Replace each $N_i$ temporarily by the direct sum of its global simple constituents. Exactness on Hodge--Tate objects and invariance under finite local extension \cite[Proposition~2.4.4 and Theorem~2.4.6]{aux:BC} preserve its multiset of weights. The $V_t$ are irreducible by Hypothesis~\ref{input} and the Tate line is simple. The full algebraic group on the new faithful sum $U$ thus has reductive identity component. In fact its connected unipotent radical is normal even under the full group. It fixes a nonzero vector on each simple summand after scalar extension by triangularization. The fixed subspace is defined over the ground field and stable under the full group, hence is the whole summand. Faithfulness makes the radical trivial.

The Hodge--Tate decomposition of $U\otimes\C_\ell$ defines a cocharacter acting as $z^h$ on weight $h$. More precisely, for the
chosen local decomposition group $\Gamma_v$ put
\[
 D_h(U)=(U\otimes\C_\ell(h))^{\Gamma_v},\qquad
 U\otimes\C_\ell=\bigoplus_h D_h(U)\otimes_{K_v}\C_\ell(-h).
\]
On a tensor product the scalar on a summand with indices $h,k$
is $z^{h+k}$ and on the dual summand it is $z^{-h}$. This cocharacter lands in the joint group over $\C_\ell$. To see this, apply Chevalley's stabilizer theorem \cite[Theorem~4.27]{Alg} inside $\operatorname{GL}(U)$. The line defining the group lies in a rational representation of $\operatorname{GL}(U)$. Such a representation is a subquotient of sums of tensor products of $U$ and $U^\vee$. Indeed matrix coefficients embed it into finitely many copies of the regular representation, and polynomials of bounded degree divided by bounded powers of the determinant are obtained from such tensors. The grading is functorial on tensor products, duals and subquotients. Since the line is stable under the local Galois group, its scalar extension is graded and hence preserved. This also shows that the cocharacter lies in the identity component. Write $\mathfrak g$ for its Lie algebra over $\C_\ell$ and $\Theta$ for the derivative of the cocharacter at one.

The projection of $[\mathfrak g,\mathfrak g]$ onto the mirror factors
has image $\bigoplus_t\mathfrak{sp}(V_t)$. Each simple ideal of the
image is the isomorphic image of exactly one simple ideal
$\mathfrak s_t$ of the source. Indeed the images are commuting ideals
and together they span the target.
In detail, the target is semisimple, so it is the image of the derived algebra under the traceless projections. A nonzero image of a simple ideal is a simple ideal in the product, hence exactly one factor. Two such images on the same factor cannot commute. Split
$\mathfrak g=\mathfrak s_t\oplus\mathfrak c_t$ with commuting factors
and write $\Theta=\Theta_t+\Theta'$. The second term acts by a scalar
on $V_t$. The weights there are $0,1,2,3$ and the first term is
traceless, so its eigenvalues are
$3/2,1/2,-1/2,-3/2$.
Here the scalar assertion uses the irreducibility of the standard representation of $\mathfrak s_t$ on $V_t$ and Schur's lemma. The Hodge--Tate weights with multiplicity one follow from the computed Hodge numbers and Hodge--Tate comparison \cite[Corollary~1.8]{Scholze}. Thus the scalar is $(0+1+2+3)/4=3/2$.

There is a copy of $\mathfrak{sl}_2$ in $\mathfrak s_t$ whose standard
diagonal element is $2\Theta_t$. Indeed $\operatorname{Sym}^3$ of
the two dimensional representation is symplectic with precisely these
doubled weights, and opposite eigenspaces are dual. More explicitly, the tensor cube of the invariant alternating form on the standard two-space restricts to an invariant alternating form on its symmetric cube. For
$p_i=X^{3-i}Y^i$ with $0\le i\le3$ the matrices are given by
\[
 h p_i=(3-2i)p_i,\qquad e p_i=i p_{i-1},\qquad
 f p_i=(3-i)p_{i+1}
\]
with missing terms zero. Using averaged symmetrization and
$\langle X,Y\rangle=1$, the restricted form on $p_i,p_j$
is zero unless $i+j=3$, in which case it is
$(-1)^i/\binom3i$. This follows by counting pairs of tensor words
that have opposite letters in each of the three slots. It is nonzero on the opposite pure cubes, hence nondegenerate by irreducibility. Choose symplectic eigenbases for both spaces, matching weights $3,1,-1,-3$. The induced isometry transports the $\mathfrak{sl}_2$ action to the claimed one. For a nontrivial irreducible representation $R$ of $\mathfrak{sp}_4$ write its highest
weight in orthogonal coordinates as $(\lambda_1,\lambda_2)$ with
$\lambda_1\geq\lambda_2\geq0$, $\lambda_1>0$. The largest eigenvalue
of $2\Theta_t$ on $R$ is
\[
 b=3\lambda_1+\lambda_2\geq3,
\]
since the simple roots $(1,-1),(0,2)$ take positive values on $(3,1)$ and all weights are obtained from the highest one by subtracting sums of positive roots. A maximal vector $v$ for $2\Theta_t$ is killed by the raising element $e$ of this $\mathfrak{sl}_2$. With lowering element $f$ one has $ef^jv=j(b-j+1)f^{j-1}v$, so $v,fv,\ldots,f^bv$ are nonzero. In detail, repeated use of $[e,f]=h$ and $[h,f]=-2f$ gives
\[
 e^j f^j v=j!\,b(b-1)\cdots(b-j+1)v\ne0\qquad(0\le j\le b).
\]
The calculation takes place over $\C_\ell$, so the factorial need not be an $\ell$-adic unit.
This gives eigenvalues $b/2,b/2-1,\ldots,-b/2$ for $\Theta_t$. On a constituent $R\boxtimes R'$ of $N_i$ hold an eigenvector of $\Theta'$ on $R'$ fixed. The first four vectors in the string give four consecutive eigenvalues of $\Theta$. Their common shift makes them integers since they occur in $N_i$. Thus $N_i$ has four consecutive weights, which
is excluded. Each $\mathfrak s_t$ therefore acts trivially on every
$N_i$ and on the Tate line. The asserted subgroup follows in
characteristic zero, first over $\C_\ell$ and then by descent.
Indeed the Lie algebra of the intersection with the subgroup acting trivially on all the other summands contains the entire indicated symplectic Lie algebra. Equality of dimensions with the connected symplectic group proves containment there. Faithfully flat extension detects the defining equations of this inclusion.

\emph{Removing the semisimplification.}
The original Lie algebra need not be reductive. The chosen composition filtrations are stable under the algebraic closure of the original image. The action on associated graded gives a surjection onto the new group. In the inverse image of the symplectic product all auxiliary matrices are block unitriangular. Their derived series terminates because commutators add filtration degrees. Each successive closed derived subgroup still projects onto the perfect product. Once all auxiliary actions vanish the image lies in that product acting alone. Surjectivity now gives equality.
Explicitly let $I_i$ consist of endomorphisms decreasing the
chosen filtration on $N_i$ by one or more steps. If its length is
$r_i$, $I_i^{r_i}=0$. The commutator estimate
\[
 [1+I_i^a,1+I_i^b]\subset 1+I_i^{a+b}
\]
follows by multiplying modulo $I_i^{a+b}$. The matrices commute
there, and each right hand side is closed. After $j$ derived
subgroups with $2^j\ge\max_i r_i$ every auxiliary action is
trivial. If there are no auxiliary factors this step is empty. Passing to
a finite extension preserves the identity component as in
Hypothesis~\ref{input}.
\label{idx:en10}\end{proof}

The independence just proved is a statement about a connected algebraic group. To use it over the original number field we must still take account of the action of the component group. The explicit mirror basis handles this step because every basis cycle descends to $\Q$.
\begin{cor}[Separation over the ground field]\label{aux:relative}
Under the same monodromy assumption let $Y/K$ be smooth projective.
Suppose that after a finite extension its cohomology in each degree
is a subquotient of a finite sum of tensor constructions on generators as
in Lemma~\ref{aux:spectrum}, their duals and Tate lines. For any finite
$L/K$ put
\[
 T_L^a(Z)=H^{2a}(Z_{\overline K},\Q_\ell(a))^{G_L}.
\]
Then
\[
 T_L^j(X\times Y)=
 \bigoplus_{a+b=j} T_L^a(X)\otimes_{\Q_\ell}T_L^b(Y).
\]
Consequently rational Tate surjectivity in all degrees for $X\times Y$
over $L$ is equivalent to that for $Y$ over $L$. The same equivalence
holds integrally at $\ell$ if $H^*(Y_{\overline K},\Z_\ell)$ is
torsion free and the integral hypotheses of Theorem~\ref{int:main}
hold for $X$.
\end{cor}
\begin{proof}\label{proof:loc11}\phantomsection\label{idx:st11}
After enlarging the field the symplectic subgroup acts trivially on the auxiliary cohomology.
Indeed a subspace or quotient stable under the Galois group of the extension is stable under the Zariski closure of the image over that extension. The trivial action persists under all tensor constructions and subquotients. For a field $L$ which need not contain the auxiliary extension, apply this observation to their compositum and then use the invariance over $K$ of the mirror basis. Invariants of the symplectic product on the mirror side vanish
in odd total degree. In even degree they are generated by even
single-factor classes and pairings between identical labels by the
symplectic invariant theorem. With their codimension twists these
generators are fixed already over $K$, as they are represented by the
split cycles and projected diagonals. Expand a $G_L$-invariant class
in a basis selected from them. Uniqueness forces each coefficient
on $Y$ to be fixed over $L$ itself. Concretely, write the class
over the compositum as $\sum_{a,i} b_{a,i}\boxtimes v_{a,i}$ in
the fixed mirror basis of degree $2a$ with twist $a$. Then for every
$\gamma\in G_L$,
\[
 0=\sum_{a,i}b_{a,i}\boxtimes(\gamma v_{a,i}-v_{a,i})
 \quad\Longrightarrow\quad
 v_{a,i}\in H^{2(j-a)}(Y_{\overline K},\Q_\ell(j-a))^{G_L}.
\]
This uses linear independence in the original cohomology over
$\Q_\ell$ and requires no averaging over a finite extension. Integrally take a basis of the
saturated invariant lattice on the mirror side. It extends to a basis
of the ambient free module over $\Z_\ell$. The same expansion has
integral coefficients by the torsion free K\"unneth formula, and
Theorem~\ref{int:main} supplies integral cycles for the basis.
This gives one implication of integral surjectivity by exterior products.
Descent of these coefficients involves no division by the degree of a chosen auxiliary extension. For the reverse implication on cycle classes one may use a degree-one zero-cycle $z_X$ from Proposition~\ref{int:toric}. On Chow groups and in twisted cohomology the two maps
\[
 u\longmapsto p_Y^*u,\qquad
 w\longmapsto (p_Y)_*(p_X^*z_X\cdot w)
\]
compose to the identity in this order. Both are defined over $L$.
\label{idx:en11}\end{proof}

\begin{rem}\label{aux:examples}
For a curve or surface, take the cohomology groups in separate degrees as generators.
Hodge--Tate comparison bounds the indices in degree $i$ by
\[
 \max(0,i-\dim Y)\le h\le\min(i,\dim Y).
\]
There are at most three integers in this interval. On an abelian variety cup product identifies its cohomology with the exterior algebra on
$H^1$. Fermat hypersurfaces of a fixed degree also qualify. The
Shioda--Katsura construction \cite[Theorem~1.7]{aux:SK} dominates
the dimension $n$ Fermat hypersurface by the blow-up of the product
of a Fermat curve and the dimension $n-1$ hypersurface along the
product of the dimension zero and dimension $n-2$ hypersurfaces,
after a finite extension. Pullback splits rationally by trace and
the blow-up formula gives induction. These are reductions to the
Tate problem on $Y$. In particular the result makes no surjectivity
assumption automatic for arbitrary abelian varieties.
For the Fermat induction in degree $d$ and dimension $n\ge2$, use coordinates $(x_0,x_1,x_2)$ and $(y_0,\ldots,y_n)$ on the two hypersurfaces, and choose $\eta^d=-1$. The map has coordinates
\[
 [x_0y_n:x_1y_n:\eta x_2y_0:\cdots:\eta x_2y_{n-1}].
\]
The two Fermat equations give the vanishing of the sum of their $d$-th powers. Near the base locus the base ideal is $(x_2,y_n)$, since one remaining coordinate in each factor is invertible. Both zero sections are smooth hyperplane cuts, so blowing up the indicated product resolves the map. Where $x_2=y_n=1$ after separate rescaling, the common scale of a general target point is determined up to $d$ choices by the first two coordinates. The remaining Fermat equation then follows from the target equation. Thus the degree is $d$, invertible with rational coefficients even if $\ell\mid d$. The integral conclusion for the mixed product only uses the resulting rational separation and the separate integral freeness hypothesis.

The proof with the Hodge cocharacter gives the same separation of
rational Hodge classes whenever the joint Mumford--Tate group on the
mirror factors contains the indicated symplectic product and the
generators satisfy the analogous condition on Hodge indices. The
monodromy input over a number field alone does not assert this
Mumford--Tate hypothesis. The four-weight restriction has content
even for a single auxiliary factor. For $Y=W_t$ with $n_t>0$ a
middle diagonal between the two sides gives a missing mixed tensor.
For the Hodge assertion use the first Hodge index in place of the Hodge--Tate weight. Polarizability gives semisimplicity and the Hodge cocharacter belongs by definition to the complexified Mumford--Tate group. The joint Mumford--Tate group projects onto the mirror Mumford--Tate group by minimality of both groups and closedness of the image. The calculation with $2\Theta_t$ is unchanged. A rational tensor of total type $(0,0)$ is exactly a fixed vector for this group, so the same basis expansion gives the claimed rational separation.
\end{rem}

\subsection{Counting exceptional labels from the Hodge numbers}
When the spectrum does contain four consecutive weights, counting entire cohomological dimensions is wasteful. A shared simple ideal consumes at least one copy of every weight in such a string. Primitive cohomology suffices because the other Lefschetz summands repeat representations already counted, up to Tate twist. The following bound keeps the multiplicity of each weight.
For a finite multiset $H$ of integers, let $\nu(H)$ denote the maximum number of disjoint four-term intervals of consecutive integers that can be removed from $H$, with multiplicity. This is the maximum of $\sum_a u_a$ over nonnegative integers $u_a$ with $\sum_{j=0}^3u_{h-j}\le \operatorname{mult}_H(h)$ for every $h$. Put $d=\dim Y$. For $0\le i\le d$ take the weights of the primitive part of $H^i(Y)$ for a polarization over $K$, with the convention of Lemma~\ref{aux:spectrum}. The resulting multiset $H_i$ contains the integer $h$ with multiplicity
\[
 h^{h,i-h}(Y)-h^{h-1,i-h-1}(Y),
\]
where out-of-range Hodge numbers are zero. This follows by hard Lefschetz and Hodge--Tate comparison.
Here $Y$ has pure dimension $d$. If smooth projective schemes of several dimensions are allowed, one sums the bounds for their open and closed equidimensional parts. Cup product by the polarization injects $H^{i-2}(-1)$ into $H^i$ for $i\le d$. This shifts each Hodge index by one, giving the subtracted term. Every higher degree is obtained from these primitive spaces by Lefschetz powers.
\begin{cor}[Counting labels in the primitive spectrum]\label{ext:pack}
In Proposition~\ref{ext:aux} the exceptional set satisfies the stronger bound
\[
 |E(Y)|\le\sum_{i=3}^{d}\nu(H_i).
\]
For $A=\Q_\ell(1)\oplus\bigoplus_i H^i(Y_{\bar K},\Q_\ell)$ the criterion is
\[
 \begin{split}
 t\in E(Y)\quad\Longleftrightarrow\quad&
   \det(T-F_v\mid\operatorname{Sym}^2V_t(3))\\[-2pt]
 &\quad\mid\det(T-F_v\mid\operatorname{End}(A))
      \quad\text{for almost all common good }v.
 \end{split}
\] In particular any single failure of divisibility at a common good place of residue characteristic different from $\ell$ rules out that label.
\end{cor}
\begin{proof}\label{proof:loc12}\phantomsection\label{idx:st12}
Take a finite list and use just the primitive representations and the Tate line. They generate all cohomology by Lefschetz decomposition and occur as summands after twists, so the joint kernel on the mirror factors is unchanged. Passing to the semisimplification also leaves the kernel on those factors unchanged. Indeed the additional kernel in the auxiliary group is unipotent. Its inverse image of the independent simple factors maps onto them with solvable image in the original auxiliary group. Repeated derived subgroups remove this image.

Over $\C_\ell$ split the reductive Lie algebra into the distinguished simple ideals of Lemma~\ref{aux:spectrum} and their common centralizer. Every missing ideal acts on at least one primitive constituent. If a constituent involves $k\ge1$ distinguished ideals, it is a tensor product of $k$ nontrivial modules with a module for the centralizer. In each of the $k$ modules the diagonal element constructed in that lemma supplies a string of length at least four with spacing one. Fix an eigenvector in the last module, and independently four consecutive vectors in each of modules $2,\ldots,k$. Varying the first module gives $4^{k-1}$ disjoint strings in the weight multiset, even if they have coincident weights. Each string consists of integers since the total grading is Hodge--Tate. Now $4^{k-1}\ge k$. Sum over the constituents and the primitive degrees. Degrees below three contribute zero. The bound follows on every finite list. The polynomial test is the two implications proved in Proposition~\ref{ext:aux}, using the full $A$ of that proof.
To make the counting explicit, if $k_R$ counts the distinguished ideals acting nontrivially on a primitive irreducible constituent $R$, then the missing labels lie in the union of these supports, since an ideal acting trivially throughout would be separate. This gives $|S\cap E(Y)|\le\sum_R k_R$. For each $R$ the constructed strings use distinct basis vectors in a tensor product of eigenbases. Distinct constituents count with multiplicity. Therefore $\sum_{R\text{ in degree }i} k_R\le\nu(H_i)$ even when several weights coincide. The construction of the principal $\mathfrak{sl}_2$ in Lemma~\ref{aux:spectrum} precedes and is independent of its no-four-weights assumption. If no degree contains all four weights, every primitive multiset also satisfies that condition and the bound vanishes. The resulting inequalities are
\[
 |S\cap E(Y)|\le\sum_{i=0}^d\sum_{R\subset P^i} k_R
 \le\sum_{i=3}^d \nu(H_i),
\]
where $P^i$ denotes primitive cohomology and the middle sum counts
summands in a chosen decomposition.

Equivalently, for a weight multiset with multiplicities $m_h$ we must solve the finite integer problem
\[
 \nu=\max\left\{\sum_a u_a\ \middle|\
 u_a\in\Z_{\ge0},\quad
 u_{h-3}+u_{h-2}+u_{h-1}+u_h\le m_h\ \text{for each }h\right\}.
\]
A choice of $u_a$ strings starting at $a$ uses exactly the left side at weight $h$. Conversely the inequalities let us assign separate copies of weight $h$ to those strings independently for each $h$.
There is a direct algorithm for the last number. For a given $H_i$
write $m_h$ for its multiplicities, zero off the finite support.
Process $a$ in increasing order, starting at the smallest weight,
with all earlier $u_a$ initially zero. Use
\[
 u_a=\min_{0\le j\le3}
 \left(m_{a+j}-\sum_{\substack{b<a\\ b\le a+j\le b+3}}u_b\right).
\]
Stop at the largest weight, and use zero for the empty input.
Then $\nu(H_i)=\sum_a u_a$. Indeed, among optimal solutions agreeing
at earlier positions, choose one maximizing the number at $a$.
If this number is smaller than the displayed minimum, one further
interval $[a,a+3]$ fits before accounting for later intervals.
If no later interval meets it, insert it, contradicting optimality.
Otherwise replace the intersecting interval with smallest start $c>a$
by $[a,a+3]$. On $[c,a+3]$ the removed interval supplies the capacity,
and on $[a,c-1]$ no later interval uses any capacity. This preserves
optimality and increases the number at $a$, a contradiction.
Induction proves the algorithm. This completes Theorem~\ref{intro:C}.
\label{idx:en12}\end{proof}
\begin{example}\label{example:aux}
For a smooth projective threefold the bound is
$\min(h^{3,0},h^{2,1}-h^{1,0})$ by symmetry.
For $Y=W_s$ with $s\in\Q\setminus\{0,1\}$ it is one and is attained. At $s$ the auxiliary representation contains the same mirror representation, and the mixed middle diagonal is a Tate class which cannot factor through single-factor Tate classes in degree three. The exception concerns separation. Integral Tate itself holds on this product by Theorem~\ref{int:main}.
Indeed the only interval in degree three is $[0,3]$. Its two end multiplicities are $h^{3,0}$ and its two inner multiplicities are $h^{2,1}-h^{1,0}$. In the example both are one, and the projection to the copy of $H^3(W_s)\otimes H^3(W_s)$ detects the mixed class while annihilating the separated span.
\end{example}

\subsection{An auxiliary Hodge theorem without descent of the variety}\label{sec:hodAux}

The auxiliary variety may have transcendental moduli. The first step
therefore uses only periods on the mirror side. When the auxiliary
variety is also defined over a number field we will be able to use
the same set of exclusions as in the arithmetic theorem.

\begin{prop}[Two choices of exceptional set]\label{prop:hodAux}
Use Hypothesis~\ref{input} at two and the period orbit statement of
OpenAI \cite[Theorem 7.3 and \S8.1]{Orbit} for the indicated systems.
For a fixed smooth projective complex $Y$ of dimension $d$ there is
a set $E_B(Y)$ of arithmetic labels, with
\[
       |E_B(Y)|\le\sum_{i=3}^{d}\nu(H_i),
\]
such that for every $S$ disjoint from this set, every $b\ge 1$ and
all mirror multiplicities,
\[
 \operatorname{Hdg}^{2j}_\Q(X\times Y^b)=
  \bigoplus_{a+c=j}P^a(X)_\Q\otimes_\Q\operatorname{Hdg}^{2c}_\Q(Y^b).
\]
The only period systems needed for this assertion are direct
sums of the mirror $H^3$'s and a Tate line. If $Y$ is defined over
a number field, the same conclusion holds with $E(Y)$ in place
of $E_B(Y)$, using the joint period system with $H^*(Y)$.
The formula is integral if $Y$ has torsion-free cohomology.
\end{prop}
\begin{proof}\label{proof:loc13}\phantomsection\label{idx:st101}\phantomsection\label{proof:hodAux}
\emph{Moving a Hodge tensor.}
Use either of the two rational Betti spaces
\[
 U=\bigoplus_{t\in S}V_{t,B}\oplus \Q(-1),\qquad
 U^+=U\oplus\bigoplus_i H^i(Y,\Q)
\]
where $V_{t,B}=H^3(W_t(\C),\Q)$ and $U^+$ is used only for
arithmetic $Y$. These are direct sums of full cohomology groups
of smooth projective varieties over a common number field and a
Tate object. They are compatibly presented in the sense of
\cite[\S8.1]{Orbit}. No subspace defined just by a Hodge class
is being used in that presentation. Write $P$ for the comparison
from de Rham to Betti coordinates in algebraic de Rham and rational
Betti bases. We use the stated theorem of that preprint as an
external input. The connected dyadic algebraic image descends
to a rational group $G$ in these coordinates and every polynomial
over $\overline\Q$ vanishing at $P$ vanishes on $G(\C)P$.

Let $J=\prod_t\Sp(V_{t,B})$ act trivially on the remaining summands.
It is contained in $G$. Indeed at two the assertion follows from
Hypothesis~\ref{input} for $U$, since the derived image acts trivially
on the Tate line. For $U^+$ it follows from Proposition~\ref{ext:aux}
outside $E(Y)$. Passing between the line and its dual changes no
kernel. The cup pairings agree under comparison up to a choice of
Tate generator. The inclusion follows over $\Q$ by faithful scalar
extension to $\Q_2$.

Let $v$ be a rational Hodge tensor of weight zero in any pure
tensor construction on this sum, permitting direct sums of the same
weight, duals and twists. The condition on its de Rham coordinates
is
\[
                   \rho(P)^{-1}v\in F^0_{\rm dR},
\]
where $\rho$ denotes the induced comparison in this construction.
The filtration is algebraic in the chosen de Rham basis, so clearing
powers of the determinant gives polynomial equations over
$\overline\Q$. The orbit assertion puts $g^{-1}v$ in the complex
Betti filtration $F^0$ for every $g\in J(\C)$. For $g\in J(\Q)$
the vector is rational, hence also in $\overline{F^0}$. At weight
zero the intersection is the $(0,0)$ space. The rational span $M$
of these translates is consequently of type $(0,0)$ and stable
under $J$, since $J(\Q)$ is Zariski dense. For instance a split
symplectic group has a dense open cell given by the two opposite
unipotent subgroups and the split maximal torus.

Write $h$ for the Hodge cocharacter acting by $z^p$ in bidegree
$(p,q)$. It acts trivially on $M_\C$ and normalizes $J_\C$ because
its mirror blocks are symplectic similitudes. Thus on $M_\C$
\[
   d\rho\big((\operatorname{Ad}h(z)-1)A\big)=0
                \quad(A\in\operatorname{Lie}J_\C).
\]
For each label, conjugation by $h(2)$ is nontrivial on its simple
ideal. Indeed the four first Hodge indices on that four-dimensional
space are $0,1,2,3$, and the centralizer of the symplectic
group consists of scalars. The Lie kernel on $M_\C$ is an ideal
meeting each simple ideal nontrivially. It contains all of them,
and connectedness of $J$ proves $Jv=v$.

\emph{Arbitrary complex auxiliaries.}
For $U$ this argument gives $J\subset\operatorname{MT}(U)$.
To justify the stabilizer step, Chevalley's theorem
\cite[Theorem 4.27]{Alg} realizes $\operatorname{MT}(U)$ as the
stabilizer of a rational line in a rational representation of
$\operatorname{GL}(U)$. In characteristic zero this representation
is a summand of a sum of tensor constructions, by complete
reducibility and the matrix coefficient construction used in
Lemma~\ref{aux:spectrum}. The line is a rational Hodge substructure
because it is preserved by the defining Hodge morphism. A rational
line has type $(k,k)$ for some $k$, and its components in the
tensor sum have weight $2k$. Twisting by $\Q(k)$ makes its
generator a tensor of the preceding kind. The group $J$ fixes the
Tate line, so it preserves the original line as asserted.

Now use the joint Mumford--Tate group of $U$ and the primitive
cohomology groups of the complex $Y$. It projects onto the respective
Mumford--Tate groups by minimality and closedness of algebraic
images. Its Lie kernel on the auxiliary groups and Tate line is an
ideal in the symplectic product, exactly as in the first step of
Proposition~\ref{ext:aux}. The omitted ideals define $E_B(Y)$
one label at a time since the projections to sublists are
surjective on these kernels. To count them apply the proof of
Corollary~\ref{ext:pack} with the derivative of $h$ replacing
$\Theta$. The mirror indices and the traceless parts of the
derivative are identical, the primitive multiplicities are $H_i$,
and polarizability ensures complete reducibility. Thus a constituent
involving $k$ such ideals uses at least $4^{k-1}\ge k$ disjoint
strings. This gives the asserted finite bound.

Outside $E_B(Y)$ every rational Hodge class on the product is
therefore fixed under $J$ acting alone. Outside $E(Y)$ for
arithmetic $Y$ the same fact follows directly from the argument
for $U^+$ applied to its K\"unneth components. The even mirror
factors here are sums of Tate objects by
Proposition~\ref{int:toric}. In either case
Lemma~\ref{int:minor} identifies the invariants on the mirror
positions. Expanding in these rational classes of pure type leaves
Hodge coefficients on $Y^b$, proving the formula. The integral
assertion follows by Corollary~\ref{int:hodge} and K\"unneth.
Taking $Y$ to be a point also proves the pure mirror assertion.
This proves Theorem~\ref{intro:D}.
\label{idx:en101}\end{proof}

\begin{cor}[Mixed degrees in the Fermat factors]\label{cor:cm}
Let $Y$ be any product of CM abelian varieties and smooth Fermat
hypersurfaces, allowing different dimensions and different degrees
in the same product. Use the CM Hodge result of OpenAI
\cite[\S1, theorem on CM abelian varieties]{CMH} as input.
With the inputs on $U$ of Proposition~\ref{prop:hodAux}, rational
Hodge surjectivity holds on $X\times Y$. Over a number field, with
Hypothesis~\ref{input} at $\ell$, rational Tate surjectivity holds
on $X\times Y$ over every finite extension at $\ell$. This latter
assertion needs no period orbit statement.
\end{cor}
\begin{proof}\label{proof:loc14}\phantomsection\label{idx:st102}
A Fermat curve of degree $d\ge3$ has CM Jacobian. On the chart
$x^d+y^d+1=0$ the adjunction basis
$x^{a-1}y^{b-1}dx/y^{d-1}$ with $a,b\ge1$ and $a+b<d$
has distinct characters $(a,b)$ of the two diagonal root groups.
The conjugate characters are distinct and disjoint from this list,
as their representatives have sum greater than $d$. Consequently
the image of the rational group algebra in endomorphisms of the
Jacobian is commutative semisimple of dimension $2g$, by extending
scalars to split the group and using faithfulness on $H^1$.
Degrees one and two give trivial Jacobians.

Over a finite extension in the arithmetic case, the Shioda--Katsura
induction of Remark~\ref{aux:examples} expresses the cohomology of
each Fermat factor as a summand by rational algebraic correspondences
of sums of Tate twists of products of Fermat curves. In fact
the transpose graph of each resolved map gives pullback and
pushforward divided by its degree gives a left inverse by the
projection formula. The blow-up summands are given by the
exceptional inclusion, projective bundle projection and powers of
the relative hyperplane class, with inverse by the blow-up
formula \cite[Ch.~6]{Fulton}. Zero-dimensional hypersurfaces in the
induction split into points
over the enlarged field. A curve of genus $g>0$ is a direct
summand of its Jacobian in cohomology by algebraic maps. On
degree one use restriction along the Abel map and the inverse
on $H^1$, which is a rational divisor correspondence by the
Lefschetz $(1,1)$ theorem after identifying the dual by the curve
pairing. Even degrees use a point and the fundamental class.
Such a divisor correspondence can be specialized to
$\overline\Q$ for arithmetic curves by the spread in
Corollary~\ref{int:hodge}. These constructions therefore pass to
all the products and their twists.

The product of the abelian factors is CM, so \cite{CMH} gives
rational Hodge surjectivity on it. Over number fields the CM
Mumford--Tate theorem of Pohlmann in the formulation of
\cite[\S1]{CMmt} identifies all potential Tate classes on that
product with the scalar extension of rational Hodge classes.
Algebraic representatives descend to some finite extension by
the same spread. After transporting back along the correspondences,
trace divided by the degree of a common extension realizes every
fixed rational class over the requested field. The auxiliary
objects are generated by $H^1$ and Tate lines. Thus their
symplectic separation follows from Corollary~\ref{aux:relative}
for Tate and its Hodge argument in Remark~\ref{aux:examples}
using $J\subset\operatorname{MT}(U)$ above. In particular no
parameters have to be removed for either conclusion.
\label{idx:en102}\end{proof}

\section{Chow projectors and Lefschetz operators}\label{aux:CK}
Thus far the integral identities have held in cohomology. To lift a degree projector to the Chow ring of correspondences, the computation of its square must use rational equivalence. The even bases have a special advantage here. Composing two decomposable correspondences only requires degrees of zero-cycles. Separating the invariant part of middle cohomology on the original Dwork hypersurface has a different cost, which we determine by a lattice calculation.

Let $D_t$ denote the smooth original
$\sum_{i=0}^4 x_i^5=5t\prod_{i=0}^4x_i$ and let $W_t$ be the split
toric mirror. In this section $t=0$ is allowed. We take the action of
a correspondence to be pullback from the first factor, intersection,
and pushforward to the second.
For arbitrary characteristic-zero fields the split mirror and original are understood as base changes from finitely generated fields admitting a complex embedding. The geometric arguments of Proposition~\ref{int:toric} are unchanged for smooth parameters in these fields. All assertions about cycles below take place over the given field, with K\"unneth components interpreted geometrically.

\begin{prop}[Integral projectors and the invariant denominator]\label{aux:chow}
For either threefold over a field of characteristic zero with the
stated split cycles, the cohomological degree projectors have
integral Chow lifts. For $Z$ equal to any such factor or product, $d=\dim Z$, these satisfy in $\CH^d(Z\times Z)$
\[
 \pi_i\circ\pi_j=\delta_{ij}\pi_i,\qquad
 \sum_{i=0}^{2d}\pi_i=\Delta_Z,\qquad {}^t\pi_i=\pi_{2d-i}.
\] On $D_t$ a choice over $\Z[1/5]$ admits a further splitting
of the middle projector into the diagonal-symmetry invariant part
and its complement. Each of these two rational cohomological
projectors has a Chow lift with denominator $25$, and $25$ divides
every positive integer clearing its cohomological denominator.
More generally the corresponding two middle projectors on a smooth
Dwork hypersurface of prime degree $p\ge5$ in $\PP^{p-1}$ admit
Chow lifts of sharp denominator $p^{p-3}$. In other words, for either rational middle projector $P$ and the corresponding hypersurface $D$ of dimension $p-2$,
\[
 \{n\in\Z:nP\in \mathrm{cl}_B(\CH^{p-2}(D\times D))\}
       =p^{p-3}\Z
\]
after passage to a complex fibre. Here $\mathrm{cl}_B$ is viewed in rational cohomology. The lower bound already holds for integrality of the cohomology class.
\end{prop}
\begin{proof}\label{proof:loc15}\phantomsection\label{idx:st13}
Write $Z$ for the threefold. Choose a degree one zero-cycle $o$ and
dual divisors $B_i$ and curves $C_i$, with
$\deg(B_i C_j)=\delta_{ij}$. For $W_t$ use the toric pairing of
Proposition~\ref{int:toric}. On $D_t$ take $(1:-1:0:0:0)$, the hyperplane $h$
and the line $(u:-u:v:-v:0)$. The two equations $\sum x_i^5=0$
and $\prod x_i=0$ hold on the line. The integral weak Lefschetz theorem identifies $H_i(D_t,\Z)$ with $H_i(\PP^4,\Z)$ for $i<3$ and $H^2$ is generated by $h$ \cite[vol.~II, Ch.~1]{GH}. Hence $H^4\simeq H_2$ is free of rank one by duality. The line is dual to $h$ because its degree is one. The universal coefficient sequence and freeness of $H_2$ also exclude torsion in $H^3$. Set
\[
 \pi_0=o\times Z,\quad
 \pi_2=\sum_i C_i\times B_i,\quad
 \pi_{6-i}={}^t\pi_i\ (i=0,2),\qquad
 \pi_3=\Delta_Z-\sum_{i=0,2,4,6}\pi_i .
\]
The degrees $1,5$ have zero projectors. In the composition of
$a\times b$ followed by $c\times d$, the middle factor contributes
$\deg(bc)$ when the codimensions add to three and zero otherwise.
This proves the identities in Chow. On products sum external
projectors in each total degree.
In fact the composition is the pushforward from $Z^3$ of $a\times(bc)\times d$. Pushforward to a point kills every dimension other than zero. Thus the even projectors compose by the stated duality matrix and are pairwise orthogonal idempotents in $\CH^3(Z\times Z)$. Subtracting their sum from the identity gives their orthogonal self-transpose complement. Their action on cohomology in the specified degrees is the identity by the dual basis formula, proving the K\"unneth assertion for a single factor. Composition distributes over exterior products and the transpose exchanges complementary total degrees, giving the assertions for products. In formulas, for $Z_1,\ldots,Z_m$ put
\[
 \pi_d^{\mathrm{prod}}=
 \sum_{i_1+\cdots+i_m=d}
     \pi_{i_1}^{(1)}\boxtimes\cdots\boxtimes\pi_{i_m}^{(m)},\qquad
 \pi_d^{\mathrm{prod}}\circ\pi_e^{\mathrm{prod}}
      =\delta_{de}\pi_d^{\mathrm{prod}}.
\]
The symbol $\boxtimes$ here includes the shuffle identifying the
product of the squares with the square of the product. The transpose
of the first expression is $\pi_{6m-d}^{\mathrm{prod}}$.

\emph{A smaller averaging subgroup.}
Write $D=D_t$ and number its coordinates by $0,\ldots,4$.
For this refinement choose the invariant even representatives
$o=h^3/5$ and $C_1=h^2/5$. Set
\[
 Q=\frac15\sum_{i=0}^3 h^{3-i}\times h^i,\qquad
 \widetilde\pi_3=\Delta_D-Q .
\]
On the group scheme $A=\ker(\prod:\mu_5^5\to\mu_5)/\mu_5$
consider
\[
 \theta([g_0,\ldots,g_4])=\prod_{i=0}^4 g_i^i,\qquad
 B=\ker(\theta:A\to\mu_5).
\]
This character descends since $0+1+2+3+4=10$ is divisible by
five. Its image contains every $\zeta\in\mu_5$ by evaluating at
$(\zeta^{-1},\zeta,1,1,1)$. Thus $B$ is finite \'etale of degree
$25$. Write $R_B$ for the pushforward to $D^2$ of the universal
graph on $B\times D$.

We claim that $H^3(D,\Q)^B=H^3(D,\Q)^A$ in Betti cohomology.
The smooth projective family over $\{t\in\C:t^5\ne1\}$ has the
action of $A$ on its integral cohomology local system. Parallel
transport on this connected base commutes with $A$, so it suffices
to compute at $0$. Put $G=\mu_5^5/\mu_5$ at that fibre and denote
by $u_i$ the scaling of coordinate $i$ by a chosen primitive fifth
root. At $t=0$ all of $G$ acts. By the integral Fermat description
\cite[Corollary~2.2]{Loo} in middle homology and Poincar\'e duality,
the complex characters that occur have exponent vectors
\[
 a\in(\F_5^\times)^5,\qquad \sum_i a_i=0 .
\]
Indeed the cyclic presentation imposes $1+u_i+\cdots+u_i^4=0$
for every $i$, excluding $a_i=0$, and $\prod u_i=1$ imposes the
sum condition. Inverting characters under duality preserves these
tests. Restriction to $A$ identifies vectors differing by a constant
vector. The characters trivial on $B$ therefore have representatives
\[
 (a_0,\ldots,a_4)=c(1,1,1,1,1)+k(0,1,2,3,4).
\]
If $k\ne0$, the coordinates run through all residues and one is
zero. Hence only $k=0$ occurs, which proves the claim. The four
nonzero constant vectors give the rank-four invariant part.

\emph{Chow identities over the ground field.}
On $B\times B\times D$ the graph intersection for composition
eliminates the intermediate point and gives the graph of the
product action. The multiplication $B\times B\to B$ is finite
flat of degree $25$. Inversion preserves the sum of graphs, and
the automorphism over $B$ preserves the hyperplane class by
pullback and pushforward. Consequently
\[
 R_B^2=25 R_B,\quad {}^tR_B=R_B,\quad
 R_B Q=Q R_B=25Q,\quad Q^2=Q.
\]
Here the first two identities hold integrally and the last two
hold with coefficients in $\Z[1/5]$. The third follows termwise
from invariance of the powers of $h$ and the projection formula
for the finite parameter scheme. Thus
\[
 P=\tfrac1{25}R_B-Q,\qquad P'=\Delta_D-\tfrac1{25}R_B
\]
are self-transpose orthogonal idempotents with sum
$\widetilde\pi_3$. They annihilate each of the chosen even
projectors. By the character computation they realize the desired
splitting. Both $25P$ and $25P'$ are represented by integral
cycles over the ground field, without adjoining fifth roots of
unity. We have proved equality of the two invariant spaces in
cohomology. This argument does not identify the $A$-average and
the $B$-average modulo rational equivalence.

\emph{Sharpness.}
It is enough to exhibit two integral middle classes whose pairing
after applying the invariant projector to one of them has denominator
$25$. At the Fermat point let $a$ be the integral cyclic generator
in \cite[Corollary~2.2]{Loo}. Under the same duality, up to the
global sign convention, the pairing of $x a$ and $y a$ is
\[
 [1]\left(x\bar y\prod_{i=0}^4(1-u_i)\right),
 \qquad x,y\in\Z[G],
\]
where the bar inverts the group elements and $[1]$ takes the
coefficient at the identity. Write $e_A=125^{-1}\sum_{g\in A}g$.
For any $b\in\Q[G]$ the coefficient $[1](e_A b)$ is $1/125$
times the coefficient at the identity in its image in $\Q[G/A]$.
All $u_i$ map to a generator $u$ of $G/A$. It follows that
\[
 \big|\langle e_A a,u_0 a\rangle\big|
 =\frac{1}{125}\left|[u]\big((1-u)^5\bmod(u^5-1)\big)\right|
 =\frac{5}{125}=\frac1{25}.
\]
Indeed the reduced polynomial is $-5u+10u^2-10u^3+5u^4$.
The complementary pairing differs from its negative by an integer.
Transport gives the same lower bound on every smooth fibre, since
the two projectors act on middle cohomology as $e_A$ and $1-e_A$.
Any integral Chow correspondence acts integrally on the lattice.
This proves the claimed minimal denominator for lifts of the
specified cohomological projectors.
\emph{Extension to prime degrees.}
The same construction works for the smooth Dwork hypersurface
\[
 D_{p,t}:\quad\sum_{i=0}^{p-1}x_i^p=pt\prod_{i=0}^{p-1}x_i
   \ \subset\ \PP^{p-1},\qquad t^p\ne1,
\]
in characteristic zero, for every prime $p\ge5$. In fact its
dimension $n=p-2$ is odd. By weak Lefschetz and duality the rational
cohomology outside the middle consists of the $h^i$, and
$\int h^n=p$. Thus $Q_p=p^{-1}\sum_{i=0}^n h^{n-i}\times h^i$
is the even projector. Its terms are orthogonal idempotents by
the composition formula above. Now $|A_p|=p^{p-2}$ and
$|B_p|=p^{p-3}$ for the same product and character kernels with
indices $0,\ldots,p-1$. The character descends because
$p\mid p(p-1)/2$, and the two-coordinate test proves surjectivity.
At the Fermat fibre the cyclic description in
\cite[Corollary~2.2]{Loo} excludes exactly the characters having
a zero coordinate among those of the full diagonal group.
If $k\ne0$ the list $(c+ki)_{i=0}^{p-1}$ contains zero, so the
same two fixed spaces agree. Transport applies on the connected
smooth parameter locus. Thus the Chow lifts
\[
 p^{3-p}R_{B_p}-Q_p,\qquad \Delta_{D_{p,t}}-p^{3-p}R_{B_p}
\]
have denominator dividing $p^{p-3}$ since $p\mid p^{p-3}$.
Conversely, the test pairing on the Fermat fibre has absolute value
\[
 \frac{\left|[u]\big((1-u)^p\bmod(u^p-1)\big)\right|}{p^{p-2}}
   =\frac{p}{p^{p-2}}=p^{3-p}.
\]
Only the linear term contributes to this coefficient. The complementary projector pairs with the same test cycles by an integer minus this fraction, since the unsplit middle identity is integral in cohomology. Indeed its even complement is the K\"unneth identity on the free even lattices, using integral dual bases from weak Lefschetz and duality. The reduced denominator is therefore the same for the two projectors. This proves
sharpness by the same integral obstruction. The argument concerns
the invariant projector. It makes no arithmetic monodromy assertion
in these degrees.
\label{idx:en13}\end{proof}

\begin{rem}\label{remark:lefschetz}
More generally the same integral construction works on a smooth
complex projective threefold with $K_Z$ trivial, $H^1(\mathcal O_Z)=
H^2(\mathcal O_Z)=0$ and torsion free integral cohomology.
The exponential sequence supplies divisors, and the integral Hodge
theorem for curves \cite[Theorem~2]{aux:Vo} supplies their duals.
Indeed $H^2$ has only type $(1,1)$ by the assumed vanishings, and $H^4$ has only type $(2,2)$ by duality. The free lattices pair perfectly. Choosing dual bases and any closed complex point therefore gives exactly the input to the construction above.
Vanishing of $H^1(Z,\Z)$ alone does not exclude torsion in $H^2$.
Without freeness the degree pairing only treats the free quotients. Indeed any torsion class has zero integral intersection with every complementary integral class, since $\Z$ is torsion-free.
\end{rem}

We next apply the even bases to Lefschetz operators. The coefficients of an inverse Lefschetz map depend on the chosen ample class, so the following statements use rational coefficients. This distinction keeps the denominators of such inverses separate from the index of the integral cycle image.
\begin{prop}[Lefschetz inverses on products]\label{aux:std}
The Lefschetz and K\"unneth standard conjectures hold for products of
the two types over $\C$ and in good reductions where the indicated
even bases specialize. More explicitly, for such a product $Z$ of dimension $D$ with ample class $h$, and for $0\le d\le D$, the inverse to
\[
   L_h^{D-d}:H^d(Z)\longrightarrow H^{2D-d}(Z)(D-d)
\]
is induced by a correspondence in $\CH^d(Z\times Z)_\Q$. Here cohomology is geometric with rational coefficients and the twist denotes the corresponding change of weight. In characteristic zero homological and
numerical equivalence agree with rational coefficients.
\end{prop}
\begin{proof}\label{proof:loc16}\phantomsection\label{idx:st14}
\emph{One factor.}
Write $e=L_h$ for cup product with an ample divisor class. We use rational coefficients, in positive characteristic with $\ell$ different from the characteristic. For either threefold $e:H^2\to H^4$ has matrix $M_{ij}=\deg(h B_i B_j)$ in the dual bases above. Hard Lefschetz gives invertibility. Over $\C$ we use \cite[vol.~I, Ch.~6]{GH}. In the good reductions under consideration one can also see invertibility by lifting the ample class as follows.

The matrix of pairings of the specialized $B_i,C_j$ is the identity. Consequently the class of any ample divisor $h$ on a geometric special fibre equals that of $\widetilde h=\sum_i\deg(h C_i) B_i$. In particular these divisors are numerically equivalent, since intersections with every curve can be computed with their classes. The Nakai--Moishezon criterion \cite[Ch.~III]{Kleiman} implies that $\widetilde h$ is ample. The divisor combination extends over the smooth projective model after any necessary finite base extension, by taking closures of the original divisors on the regular total space over a discrete valuation ring. Ampleness is open \cite[Tag 0D2S]{Stacks}. Thus its generic fibre is ample, and comparison and smooth proper base change identify the required maps with the characteristic-zero ones. Positive rational multiples give the same conclusion for rational polarizations.

The inverse of $e$ from degree four to degree two is represented by $\sum_{ij}(M^{-1})_{ij} B_i\times B_j$ since $M$ is symmetric. The inverse of $e^3$ uses $(Z\times Z)/\deg(h^3)$. For a primitive vector $v$ in degree $d$ put $m=3-d$ and define
\[
 f(e^r v)=r(m-r+1)e^{r-1}v,\qquad
 H(e^r v)=(2r-m)e^r v ,
\]
with $f(v)=0$. Primitive means $e^{m+1}v=0$. The even primitive subspaces are kernels of rational matrices in algebraic bases. Their Lefschetz strings span the even part, so $f$ is a rational matrix there and is induced by an algebraic correspondence via the dual bases. The only odd degree is three and $H^5=0$, so every odd class is primitive and $f$ is zero there. Direct substitution gives $[e,f]=H$ and $[H,e]=2e$, $[H,f]=-2f$. For example on $e^rv$
the diagonal coefficient of $ef-fe$ is
\[
 r(m-r+1)-(r+1)(m-r)=2r-m
\]
including at $r=0,m$. An even matrix sending a basis vector
$\alpha_i$ of degree $2a$ to $\sum_j b_{ji}\alpha'_j$ of degree
$2a-2$, and annihilating other degrees, is represented by
$\sum_{ij} b_{ji}\beta_i\times\alpha'_j$ with $\beta_i$ dual
to $\alpha_i$. This is a cycle of codimension two, as required
for the lowering operator.

\emph{Products.}
On a product of dimension $D$, every ample class is cohomologically the sum of the pullbacks of its ample restrictions. This follows by K\"unneth and $H^1=0$ on each factor. Sum the three operators over the slots. Operators on distinct slots commute, so the same brackets hold and $H$ acts on degree $d$ by $d-D$. Each operator is algebraic by exterior product with diagonals and addition. For example, the class representing the sum of the lowering operators on $Z=\prod_i Z_i$ is
\[
 \sum_i \operatorname{pr}_{i,i'}^*F_i
             \prod_{j\ne i}\operatorname{pr}_{j,j'}^*\Delta_{Z_j}
        \in\CH^{D-1}(Z\times Z)_\Q,
\]
where $F_i$ is the codimension-two class above and $\operatorname{pr}_{i,i'}$ selects the two copies of $Z_i$. The diagonal has degree zero as an operator. Its action introduces no signs when permuting the even operators.
The representation is a sum of finite-dimensional $\mathfrak{sl}_2$ strings. On a string of highest weight $m$ the Casimir $H^2+2H+4fe$ acts by $m(m+2)$, as seen on a highest vector and by commutation. Interpolation at these distinct integers therefore projects algebraically onto each isotypic summand. On a fixed degree in that summand there is just one position $r$ in each string. For $r+k\le m$,
\[
 f^ke^k(e^rv)=\frac{(r+k)!}{r!}\frac{(m-r)!}{(m-r-k)!}e^rv .
\]
When $d\le D$ and $k=D-d$, one has $r+k=m-r$. Dividing by this nonzero integer gives the Lefschetz inverse on that summand. Taking $r=0$ in the selection of summands yields the primitive projectors. The degree projectors were constructed in Proposition~\ref{aux:chow}. Explicitly let
$\mathcal C=H^2+2H+4fe$,
$P_m=\prod_{0\le b\le D,\,b\ne m}
  (\mathcal C-b(b+2))/(m(m+2)-b(b+2))$. For $k=D-d\ge0$ an inverse
from degree $2D-d$ to degree $d$ is
\[
 \sum_{\substack{k\le m\le D\\m-k\ \mathrm{even}}}
 \left(\frac{((m-k)/2)!}{((m+k)/2)!}\right)^2
 f^k P_m\pi_{2D-d}.
\]
On this string $2r=m-k$ and the displayed factor inverts exactly
the eigenvalue of $f^ke^k$. All denominators here occur in a
rational standard conjecture.

\emph{Numerical detection in characteristic zero.}
If a rational algebraic class $x$ of codimension $j$ is nonzero, take a nonzero string component $e^r v$ with $v$ primitive of degree $2(j-r)$. The projector and a nonzero rational multiple of $f^r$ give $v$ algebraically. Write $m=D-2(j-r)$. Pair $x$ with the algebraic class $e^{m-r}v$ of codimension $D-j$. All components other than $e^rv$ pair to zero, because the sum of powers of $e$ exceeds the length of the shorter primitive string if the lengths differ. Explicitly, a term
$e^{r'}v'$ of length $m'=D-2(j-r')$ has total exponent
$r'+m-r=(m'+m)/2$ against the test class. If $m'\ne m$ this
is greater than $\min(m',m)$ and annihilates the shorter primitive
vector. If $m'=m$ then $r'=r$, and we take $v$ to be the full
primitive component at that position. The remaining intersection is $\int v^2 h^m\ne0$ by the Hodge--Riemann relations on primitive real classes of type $(j-r,j-r)$ \cite[\S1]{VoHR}. Homologically trivial classes are numerically trivial by compatibility of intersection and cup product. This proves equality and comparison transfers the conclusion to $\ell$-adic homological equivalence in characteristic zero.
\label{idx:en14}\end{proof}

\section{Tate cycles and positivity on mirror reductions}\label{aux:red}
After reduction, the middle cohomology has more invariant pairs. Already on a square the identity tensor must be supplemented by powers of Frobenius. Over a splitting field the resulting calculation is diagonal. Integrally, distinct eigenlines can merge after reduction modulo the coefficient prime. We first give a uniform denominator and then analyze the case of two merging eigenlines without inverting their difference.
Fix a nonempty finite list $\Lambda$ of split mirrors with simultaneous smooth projective models over the local base at $p$ and the specialized divisor, curve and point bases of Proposition~\ref{int:toric}. In particular the basis classes are defined over $\F_p$ and retain their intersection numbers. In this section $Z_t$ is the reduction over $\F_p$ and $Z=\prod_{t\in\Lambda} Z_t^{n_t}$. Omit zero multiplicities. Unless an integral lattice is specified, coefficients are rational ($\Q_\ell$ in geometric cohomology, $\Q$ in cycle groups), with $\ell\ne p$.
For geometric Frobenius $F_t$ on $H^3$ write
\[
 f_t(T)=\det(T-F_t),\qquad
 \{\text{roots of }f_t\}=
 \{\alpha_{ti},p^3/\alpha_{ti}\mid i=1,2\}.
\]
The $f_t$ are monic integral polynomials independent of $\ell\ne p$.
This follows from the trace formula and purity \cite[\S\S25--26, 33]{LEC}. The reciprocal pairing follows from the perfect middle form with multiplier $p^3$. Any self-opposite generalized eigenspace has even dimension, since all other generalized eigenspaces are orthogonal to it and its own restricted form is nondegenerate alternating. Thus a simple root cannot be self-opposite.
Consider the condition
\begin{equation}\label{aux:max}
 p,\ (\alpha_{t1},\alpha_{t2})_{t\in\Lambda}
 \quad\text{are multiplicatively independent modulo roots of unity}.
\end{equation}
It is unchanged on interchanging the members of any opposite pair.
It says that the connected Frobenius torus has dimension
$1+2|\Lambda|$, the rank of the common-similitude group.
Indeed its dimension is the rank of the group generated by the roots
modulo torsion, and adjoining $p$ to this group changes no rank.
Precisely, take the connected component of the closure of the cyclic group generated by the semisimple part in a diagonal torus. A character restricts to the trivial character on that component exactly when its value on the generator is torsion. The rank assertion follows by passing to the character lattice. Opposite pairs contribute $p^3$ to the group generated by the roots.

Fix $\ell\ne p$. For a separable $f_t$ put
\[
 L_t=H^3_{\mathrm{\acute et}}(Z_{t,\overline{\F}_p},\Z_\ell),
 \quad R_t=\Z_\ell[F_t],\quad
 C_t=\operatorname{End}_{R_t}(L_t),\qquad
 c_t=\min\{c\ge0:\ell^c C_t\subset R_t\}.
\]
Below we prove that $c_t$ is finite. We use the term \emph{graph lattice} for the graded span over $\Z_\ell$ of the following specific products. Partition the positions into singletons and disjoint pairs of equal label. On a singleton use an even basis cycle. On a pair of label $t$ use one of the four correspondences for $1,F_t,F_t^2,F_t^3$, projected on both sides to middle degree. Permute the positions back to their original order. Allow every partition and every choice of even basis element. These cycles are defined over $\F_p$.

The following theorem separates two computations. The first concerns all rational algebraic classes and their positivity. The second asks how far the indicated integral graph lattice can be from the full fixed lattice. Its index gives an upper bound for the cokernel of the cycle map.
\begin{thm}[Graph classes and integral fixed lattices]\label{aux:finite}
Under \eqref{aux:max}, for all multiplicities and all $\ell\ne p$,
Frobenius acts semisimply on $H^*(Z_{\overline{\F}_p},\Q_\ell)$.
Rational Tate surjectivity holds over every finite extension. Numerical and
homological equivalence coincide rationally, and the Hodge standard
conjecture holds over $\overline{\F}_p$ for every ample divisor class.
Write $\Delta_t=|\operatorname{disc}(f_t)|$. For $a\ge1$ let $T^j(a)$ denote the $\operatorname{Frob}_p^a$-fixed module in $H^{2j}(Z_{\overline{\F}_p},\Z_\ell(j))$, and let $\mathcal G^j$ be the graph lattice in that module. For all $\ell\ne p$, $a\ge1$ and $0\le j\le\dim Z$ one has
\[
 D_Z\,T^j(a)\ \subseteq\ \mathcal G^j\
       \subseteq\ \mathrm{cl}_\ell(\CH^j(Z_{\F_{p^a}})\otimes\Z_\ell)\
       \subseteq\ T^j(a),
\]
where the uniform annihilator is
\[
 D_Z=\prod_t \Delta_t^{\lfloor n_t/2\rfloor}.
\]
In particular integral Tate surjectivity holds if $\ell\nmid D_Z$.
For the rational assertions on a single square $Z_t^2$ it suffices
that the roots be distinct and that no quotient of distinct roots
be a root of unity. In this case the integral cokernel on the
square is killed by $\ell^{\lfloor v_\ell(\Delta_t)/2\rfloor}$.
It vanishes if $F_t$ is cyclic modulo $\ell$, even when
$\ell\mid\Delta_t$. Here cyclic means that the orbit of one
vector spans the four-dimensional middle space modulo $\ell$.
Under \eqref{aux:max} the following stronger conclusions hold.
\begin{enumerate}
\item If every $n_t\le3$, the quotient by the graph lattice, summed over codimensions, has exponent exactly $\ell^{\sum_{t:n_t\ge2}c_t}$.
\item With arbitrary multiplicities, define
\[
 a_t=\left\lceil 2\max_{f_t(\lambda)=0}v_\ell(f'_t(\lambda))\right\rceil,
\quad
 b_t=\begin{cases}
 c_t & n_t\le3\ \text{or all roots of }\bar f_t\text{ have multiplicity }\le2,\\
 0 & c_t=0,\ \bar f_t\text{ has one root},\\
 a_t & \text{otherwise}.
 \end{cases}
\]
Here $v_\ell(\ell)=1$, and the bar denotes reduction over $\overline{\F}_\ell$. In every degree the quotient by the graph lattice is killed by
\begin{equation}\label{red:local}
 \ell^{\sum_t b_t\lfloor n_t/2\rfloor}.
\end{equation}
In particular suppose every repeated label has cyclic Frobenius modulo $\ell$. For every $\ell\ne p$ satisfying this cyclicity condition, integral Tate surjectivity holds over every finite extension in all powers, including when $\ell=2$.
\end{enumerate}
\end{thm}

The rational generation by pairs is the regular Frobenius argument
of \cite[Theorem~5.1]{aux:Mil}. For the related positivity problem
on powers of K3 surfaces see \cite[Theorem~5.6]{aux:IK}.
Here we give the integral interpolation and the sign computation
for the alternating middle forms, including products containing
several distinct labels.

\begin{proof}\label{proof:loc17}\phantomsection\label{idx:st15}
\emph{Pair generation.}
All roots for a given label are simple under \eqref{aux:max}.
The even cohomology consists of Tate lines, so semisimplicity follows.
Indeed any coincidence or self-opposite root gives a nonzero integral relation involving $p$ and the chosen $\alpha_{ti}$. Distinct roots imply diagonalizability over a splitting field. Tensor products of eigenbases give eigenbases on every product by K\"unneth. On any summand with $2s$ odd positions and even slots of total degree $2u$, the twist in codimension $j$ is $j=u+3s$. Thus the twisted scalar is $p^{-3s}$ times the product of the middle eigenvalues.
Over a splitting field a tensor of eigenvectors in a Tate class must
have, for each $(t,i)$, the same number of occurrences of $\alpha_{ti}$
and $p^3/\alpha_{ti}$. Indeed the twisted eigenvalue must be a root
of unity, and the exponent of $\alpha_{ti}$ after substitution is
the difference of the two counts. Conversely these equalities make
the twisted eigenvalue one. Call the resulting words balanced. On
the square the weaker hypothesis gives exactly the same conclusion
for the two possible middle slots.
In fact for middle eigenvalues $\lambda,\mu$ the scalar is $\lambda\mu/p^3=\lambda/(p^3/\mu)$. The weaker quotient condition makes this torsion exactly when the two eigenvalues are opposite. A finite extension replaces Frobenius by a positive power, hence these tests apply uniformly in the extension degree.

Group the occurrences into opposite pairs of the same label.
Under Poincar\'e duality the four balanced lines in
$H^3(Z_t)^{\otimes 2}(3)$ are the individual eigenline projectors.
The maps $1,F_t,F_t^2,F_t^3$ span these by interpolation. They are
induced by powers of the Frobenius morphism with the correspondence
orientation giving pullback, projected to middle degree. External
products, permutations and even cycles therefore supply the whole
Tate space. Spanning descends by scalar extension, and all these
cycles are defined over $\F_p$.
Here use the transpose of the graph of the $p$-power endomorphism of $Z_t$ for pullback, and compose on both sides with $\pi_3$ from the specialized even bases. In the convention of \eqref{int:pi} the tensor $a\otimes b$ acts by $v\mapsto\langle v,a\rangle b$, so opposite tensor lines give the diagonal endomorphisms of the eigenlines. The four powers of Frobenius have diagonal coefficient matrix a Vandermonde matrix on the four distinct roots. External products of these correspondences in disjoint slots realize any pairing of a balanced word up to the permutation sign.

\emph{An integral bound, including primes of nonunit discriminant.}
The middle lattice $L_t=H^3(Z_{t,\overline{\F}_p},\Z_\ell)$ is
free by smooth proper base change in the indicated models and
Proposition~\ref{int:toric}. The same holds in other degrees and on
products. Let $\mathcal O$ be the valuation ring of a finite common
splitting extension $E/\Q_\ell$. With $t$ temporarily omitted, put
$\lambda^*=p^3/\lambda$ and
\[
 d_\lambda=f'(\lambda),\qquad
 P_\lambda=\prod_{\mu\ne\lambda}\frac{F-\mu}{\lambda-\mu}
                \quad\text{on }L\otimes E .
\]
The roots are integral units at $\ell$ by reciprocity. The operator
$d_\lambda P_\lambda$ acts integrally and is an $\mathcal O$-linear
combination of the four algebraic operators above. The adjoint of
$F$ is $p^3 F^{-1}$ by the multiplier equation, so
$P_\lambda^\dagger=P_{\lambda^*}$. Denote by $\gamma(T)$ the
two-slot tensor corresponding to an endomorphism $T$ under
$v\mapsto\langle v,a\rangle b$ for the tensor $a\otimes b$.
Use compatible Tate generators. For $v,w\in L\otimes\mathcal O$,
\[
 P_\lambda v\otimes P_{\lambda^*}w
 = \langle P_{\lambda^*}w,v\rangle\,\gamma(P_{\lambda^*}).
\]
To check this identity, both sides act by zero off the
$\lambda^*$-line. On that line the rank-one operator on the left
acts by its trace $\langle P_{\lambda^*}w,P_\lambda v\rangle$,
equal to the displayed coefficient by adjunction.

The coefficient belongs to $d_{\lambda^*}^{-1}\mathcal O$ and
$d_{\lambda^*}\gamma(P_{\lambda^*})$ is an integral linear
combination of the projected graph classes over $\mathcal O$.
Moreover
\[
 \frac{\Delta_t}{d_{\lambda^*}^2}
 =\pm\prod_{\substack{\{\mu,\nu\}\ \mathrm{unordered}\\
                 \mu,\nu\ne\lambda^*,\ \mu\ne\nu}}(\mu-\nu)^2
 \in\mathcal O.
\]
It follows that multiplying the projected two-slot tensor by
$\Delta_t$ puts it in the span of these classes. The same calculation works with $\ell^{a_t}$, since it is enough to clear $d_{\lambda^*}^2$ for every root. In particular $a_t\le v_\ell(\Delta_t)$.

Now expand a fixed integral tensor in simple integral tensors, using
an even basis where applicable. Over $E$ insert $1=\sum P_\lambda$
in each odd slot. The nonbalanced projections of the full fixed
tensor are zero, since the corresponding twisted eigenvalue has no
positive power equal to one. This implication uses only the field
$E$, so no congruence condition on these eigenvalues is needed.
In each remaining word choose one partition into opposite pairs
of each label. Apply the two-slot identity to the projected simple
tensors and restore the order, including the permutation sign.
There are at most $\lfloor n_t/2\rfloor$ pairs of label $t$.
Thus $D_Z$, or $\ell^{\sum_t a_t\lfloor n_t/2\rfloor}$, suffices, without dividing by the number of possible
matchings. Equality verified over $E$ after multiplication is
equality in the free lattice over $\mathcal O$. The fixed lattice
commutes with flat extension since it is the kernel of a power of
twisted Frobenius minus one. Faithful flatness of
$\mathcal O/\Z_\ell$ then descends the annihilator to $\Z_\ell$.

\emph{The sharper statement on one square.}
For $a\ge1$ the spaces commuting with $F^a$ and $F$ over $E$
coincide since the four eigenvalues stay distinct under the
quotient hypothesis. Intersection with $\operatorname{End}_{\Z_\ell}L$
gives the same equality integrally. Hence the only new integral
fixed summand on the square, in bidegree $(3,3)$ with twist $3$,
is the order
\[
 C=\operatorname{End}_{\Z_\ell[F]}(L),\qquad
 R=\Z_\ell[F]\subset C\subset\Q_\ell[F].
\]
Indeed the rational centralizer consists of the diagonal operators
in the eigenbasis over $E$, a space of dimension four. The first
four powers of $F$ are independent, so they span this centralizer
over $\Q_\ell$. They are all induced by integral cycles over $\F_p$.
Every even summand is already covered by the specialized bases.
Consequently the full cokernel is a quotient of $C/R$ in
codimension three and zero elsewhere. The trace pairing
$(A,B)\mapsto\operatorname{tr}_L(AB)$ is integral on $C$ and its
determinant on $R$ in the power basis is the squared Vandermonde
determinant. Changing bases gives
\[
 v_\ell(\Delta_t)
  = 2\,\operatorname{length}_{\Z_\ell}(C/R)
       +v_\ell\!\left(\det(\operatorname{tr}_L(c_i c_j))_{i,j}\right)
\]
for any $\Z_\ell$-basis $(c_i)$ of $C$. The last valuation is
nonnegative, proving the exponent bound. If $\bar v$ is cyclic
modulo $\ell$, any lift $v$ gives an integral basis
$v,Fv,F^2v,F^3v$ by its unit determinant. For $T\in C$ write
$Tv=b(F)v$ with $b\in\Z_\ell[x]$ of degree at most three. Then
$T$ and $b(F)$ agree on the whole basis by commutation, hence $C=R$.
To make the distinction precise, let $A_{\rm cyc}$ be the image of all integral codimension-three cycle classes on the square over $\F_{p^a}$ after projection to the middle bidegree. Then
\[
 0\longrightarrow A_{\rm cyc}/R\longrightarrow C/R
              \longrightarrow C/A_{\rm cyc}\longrightarrow0.
\]
Indeed the bidegree projection is induced by the two specialized integral projectors, and the complementary even summands have integral algebraic bases. The last term is therefore exactly the cokernel of the integral cycle map on the square in that degree.
A nonzero index of $R$ in $C$ alone would give no lower bound on
the cycle cokernel since further correspondences may exist.

In fact $C$ is the saturation of $R$ in the sixteen-dimensional lattice of endomorphisms. Commuting with $F$ is an integral linear equation and rationally the solution space is $R\otimes\Q_\ell$. Flatten each of $1,F,F^2,F^3$ to one column of length sixteen. If the four Smith valuations of this matrix are
\[
 0\le s_{t,1}\le s_{t,2}\le s_{t,3}\le s_{t,4},
\]
the columns span $R$ and their saturated span is $C$. Thus $c_t=s_{t,4}\le\lfloor v_\ell(\Delta_t)/2\rfloor$. In particular $c_t=0$ exactly when the four reductions are independent. This is equivalent to degree four for the minimal polynomial modulo $\ell$, hence to cyclicity by the invariant factor decomposition. Indeed the largest invariant factor is the minimal polynomial, and the sum of their degrees is four.

\emph{Products with at most one pair per label.}

Suppose now that every $n_t\le3$ under \eqref{aux:max}. In a
nonzero rational fixed summand each label then supplies either zero
or two middle slots, since balance forces an even number. Put the
twist $3$ on each such pair and the appropriate half-degree twist
on each even slot. The rational fixed space is the tensor product
of the separate fixed spaces, by the balance criterion. Each of
their integral fixed modules is saturated, being the kernel of an
endomorphism of a free module over a discrete valuation ring.
Extending bases of these kernels to integral bases on each block
shows that
\[
 \left(\bigotimes_i L_i\right)\cap
       \left(\bigotimes_i W_i\right)
     =\bigotimes_i (L_i\cap W_i),
\]
where $L_i$ are the twisted block lattices and $W_i$ the respective
rational fixed spaces. The intersection is taken in the rational
tensor product. In this formula the graph lattice replaces $C_t$ by $R_t$ on every pair. Reversing a pair gives no enlargement, since adjunction sends $F_t$ to $p^3 F_t^{-1}$, in $R_t$ by Cayley--Hamilton and the unit constant term. In Smith bases the valuations for a tensor product are all sums of the individual valuations. The largest possible sum is $\sum_{t:n_t\ge2} c_t$, attained by using a pair for every repeated label and the unit class on the other slots. This proves the exponent assertion, even if some pairs have nonzero index.

One can also read off the entire index in this case. If $j>0$ the multiplicity of $\Z/\ell^j\Z$ in codimension $a$ is
\[
 [z^a u^j]\prod_t
 \left(
 E(z)^{n_t}+
 \binom{n_t}{2}z^3 E(z)^{n_t-2}
 \sum_{i=1}^4 u^{s_{t,i}}
 \right),
\]
omitting the second term when $n_t=1$. This follows by choosing the two middle slots and using the four Smith valuations there. For arbitrary $n_t$ the same intersection argument applies to blocks indexed by whole labels instead of pairs, since balance is tested separately for each label. We may therefore use different local bounds at different labels.

\emph{Two eigenlines with the same residue.}
Fix a label for which all residual multiplicities are at most two, and suppress $t$. For this calculation temporarily allow on any pair the full integral centralizer $C$ in place of $R$. We show that products of these pair tensors generate the whole integral fixed module. This is a statement in linear algebra. The operators in $C$ have not been assumed to be cycles. Once it is proved, multiplying each pair by $\ell^{c_t}$ replaces it by a genuine integral linear combination of our graphs.

Extend the coefficient ring to the integers $\mathcal O$ of a finite extension of $\Q_\ell$ splitting $f$, with residue field $k$. This faithfully flat extension commutes with the kernels defining centralizers and fixed lattices. For each residue $\beta$ of a root of $f$, let
\[
 f_\beta(T)=\prod_{\lambda\bmod\mathfrak m=\beta}(T-\lambda),
 \qquad U_\beta=\ker f_\beta(F)\subset L\otimes\mathcal O .
\]
Here $\mathfrak m$ is the maximal ideal. Different factors are comaximal over $\mathcal O$, since their resultants are units. The Chinese remainder idempotents in $\mathcal O[F]$ give a direct sum of the $U_\beta$, of ranks one or two as seen over the fraction field. The map $\beta\mapsto\beta^*=\overline{p^3}/\beta$ permutes these summands. The alternating form pairs $U_\beta$ perfectly with $U_{\beta^*}$ and annihilates every other summand against it. Orthogonality follows over the fraction field and perfection follows from the unimodularity of the full pairing and the direct sum. A self-opposite summand has even rank.

For a fixed assignment of residues to tensor slots we can work separately on each orbit of $\beta\mapsto\beta^*$. This follows from the tensor intersection formula above, since the balance equations for distinct orbits involve disjoint sets of eigenvalues. A rank-one orbit of two distinct residues has a balanced word precisely when both multiplicities agree. In that case any opposite matching gives a primitive generator, by the perfect pairing. It remains to consider orbits of summands of rank two.

First compute the rank required in characteristic zero. For a self-opposite summand there are two opposite eigenvalues. In $2m$ slots we must choose $m$ places for each, giving $\binom{2m}{m}$ words. For two opposite summands the number of slots on the two sides must be the same, say $m$ on each. For a word with $i$ copies of the first eigenvalue on the first side there must be $i$ copies of its opposite on the other side. The rank is again
\[
 \sum_{i=0}^m\binom mi^2=\binom{2m}{m}.
\]
If these parity or equality conditions fail, the rational space is zero. No conclusion about the dimension of the fixed space of residual Frobenius is needed.

Now reduce the \emph{integral pair operators} modulo $\mathfrak m$. On $U=U_\beta$ of rank two its integral centralizer $C_U$ is a saturated submodule of $\operatorname{End}_{\mathcal O}(U)$ of rank two. It is the corresponding direct factor of $C\otimes\mathcal O$ by the Chinese remainder projections. Thus its reduction is a two-dimensional subalgebra of $\operatorname{End}_k(U\otimes k)$ containing the identity. If some element has distinct eigenvalues modulo $\mathfrak m$, extend $k$ if necessary. The algebra then contains the two line projectors. Under duality they supply the two opposite pure tensors on each pair. For a self-opposite summand the alternating form pairs the two lines, while for two summands use the dual basis on the opposite one. Products of pure tensors realize the full word count above and are independent.

Otherwise choose a nonscalar element and subtract its single eigenvalue. This gives a nonzero square-zero endomorphism $N$ over $k$ (or a finite residue extension). In a basis $x,y$ with $Ny=x$, $Nx=0$, the pair tensors from $1,N$ span
\[
 x\otimes y-y\otimes x,\qquad x\otimes x .
\]
Indeed the identity gives a nonzero alternating tensor up to scale in the self-opposite case. In the other case choose the basis on the opposite summand so that the same formula holds for the identity, using the perfect duality. Applying $N$ in the output slot gives the second tensor up to a unit. These choices apply to all slots at once.

We verify the required dimension over $k$ directly, including in characteristic two. Write $[ij]$ for $x_i y_j-y_i x_j$, where the subscripts denote distinct tensor positions. A product of $q$ disjoint brackets and $2m-2q$ single letters $x$ is available for $0\le q\le m$ in the self-opposite case, by grouping the single letters into pairs. For two distinct summands only brackets between the two sides are initially available. To obtain an arbitrary product, replace two internal brackets on opposite sides by
\[
 [ij][ab]=[ia][jb]-[ib][ja].
\]
If an internal bracket $[ij]$ remains on one side, no internal bracket remains on the other, where at least one unpaired letter $x_a$ is available because the sides have equal size. Use
\[
 [ij]x_a=[ia]x_j-[ja]x_i.
\]
Each replacement reduces the number of internal brackets, and after the last one the remaining single letters can be paired across the sides. This expresses every such product in the allowed span.

For fixed $q$, choose a word of length $2m$ in $x,y$ with $q$ letters $y$ and at least as many $x$ as $y$ in every prefix. Match each $y$ with the most recent unused earlier $x$. Replace those pairs by brackets in increasing order of their two endpoints, leaving the other letters $x$. The original word is the largest term for lexicographic order $x>y$ and has coefficient one. The products are therefore independent. There are
\[
 \binom{2m}{q}-\binom{2m}{q-1}
\]
such words, with a zero second term for $q=0$. Reflecting the prefix through the first excess of $y$ bijects the excluded words with all words having $q-1$ letters $y$. Summing over $q$ gives exactly $\binom{2m}{m}$ independent reductions. Different $q$ use disjoint word supports.

For each assignment the products therefore give enough independent reductions to reach the rank of the fixed module in characteristic zero. The integral fixed module is saturated in the ambient lattice and free of that rank. Consequently its reduction injects into the ambient reduction and the displayed products span it. Nakayama's lemma and faithful flatness give the asserted generation over $\Z_\ell$. Restoring the factor $\ell^{c_t}$ per pair proves the required bound for these labels.

\emph{A single residual root.}
By reciprocity, a residual root of multiplicity greater than two must be self-opposite. The alternating form is perfect on its generalized eigenspace by the orthogonality argument above, so its multiplicity is even and must be four. Suppose $c_t=0$. Cyclicity implies that, over the residue field containing this root $\beta$, the operator
\[
 N=\beta^{-1}\bar F-1
\]
has a single Jordan block of size four. Choose a basis $e_0,e_1,e_2,e_3$ with $Ne_i=e_{i-1}$ and $Ne_0=0$. We use Theorem~\ref{red:nil}, proved independently below in all characteristics. The small rank calculations retained here and in Section~\ref{sec:code} give separate checks of the specialization argument.

Give $e_i$ degree $i$. The identity tensor $w=\gamma(1)$ is fixed by $(1+N)\otimes(1+N)$ because $\beta^2=\overline{p^3}$. Therefore its highest homogeneous component lies in the kernel of $N\otimes1+1\otimes N$. On degree $d$ this kernel is zero for $d>3$ and is spanned for $0\le d\le3$ by
\[
 T_d=\sum_{i=0}^d(-1)^i e_i\otimes e_{d-i}.
\]
Indeed each consecutive pair of coefficients on an antidiagonal sums to zero. For $d>3$ the first index is $d-3>0$ and lowering that index forces the first coefficient to vanish. The identity tensor is nondegenerate, so it cannot lie in degrees less than three, which omit $e_3$. It follows that $(1\otimes N^{3-d})w$ has highest term a nonzero scalar multiple of $T_d$. These four tensors belong to the residual span of the four graph classes. This reasoning does not divide by two.

For each matching of $2m$ positions take the products of $T_d$ on its edges with independent choices of $d$. Theorem~\ref{red:nil} with $r=2$ gives $\binom{2m}{m}^2$ independent products. They can be selected degree by degree because all the products are homogeneous. For the cases $m\le4$ including characteristic two work over $\Z$ with the coefficients displayed above. The numbers of distinct unit pivots exhibited by the elimination in Section~\ref{sec:code}, in order of degrees $0,\ldots,3m$, are
\[
\begin{array}{c|l|r}
m&\text{unit pivots by degree}&\text{sum}\\ \hline
1&1,1,1,1&4\\
2&1,3,6,9,8,6,3&36\\
3&1,5,15,34,59,81,85,66,40,14&400\\
4&1,7,28,83,195,378,616,842,945,840,581,300,84&4900
\end{array}
\]
The accepted rows of the table are independent over every residue field, by triangularity. In both arguments the selected products remain independent for the actual tensors with lower terms restored, by taking the highest degree of a putative dependence and descending. The sum in each row is precisely the characteristic-zero balanced rank. Indeed if the two opposite pairs occur $2i$ and $2m-2i$ times respectively, with equal counts inside each pair, the word count is
\[
 \sum_{i=0}^m\frac{(2m)!}{i!^2(m-i)!^2}
 =\binom{2m}{m}\sum_{i=0}^m\binom mi^2=\binom{2m}{m}^{\!2}.
\]

\emph{Ten slots in characteristic two.}
Here is a separate reproducible check for $m=5$ over $\F_2$. In the first nine positions choose one singleton for $e_0$ and use four pairs $T_d$ on the others. The ranks of this list in total degrees $0$ through $12$ are
\[
 \begin{array}{c|rrrrrrr}
  \text{degree}&0&1&2&3&4&5&6\\ \hline
  \text{rank}&1&8&36&119&313&684&1272\\[2pt]
  \text{degree}&7&8&9&10&11&12&\\ \hline
  \text{rank}&2031&2781&3208&2948&1881&594&
 \end{array}
\]
Here is the full recursion for checking the numbers. A support is a list of words with coefficient one. Start with the empty word. On $2a$ positions pair the last position with $u$ for each $0\le u<2a-1$, numbering from zero. Into each retained word of length $2a-2$ insert $i$ at $u$ and append $d-i$ for $0\le i\le d$. For a fixed $u,d$ take the union over $i$ for each support. The words are distinct since deletion recovers the old word and the inserted letter determines $i$. Use all $d=0,1,2,3$ up to eight positions. At ten positions use only $d=0$ and disregard the final zero. At each stage retain just the original rows increasing the rank, computed by symmetric difference of supports in each degree. This is valid by induction since each insertion of a fixed pair is a linear map, and every matching has exactly one partner for the last slot. The executable version is \texttt{two.py}.

The displayed numbers sum to $15876$. Pair the singleton of each independent row with the last slot by $T_d$ for each of the four $d$. Its component with final letter $e_d$ is the original row and all other final indices are smaller. Taking the largest such $d$ in a relation proves that all $4\cdot15876=63504$ products are independent. This is $\binom{10}{5}^2$. The rows are still homogeneous, so the same highest-degree argument applies to the actual graphs.

For arbitrary $m$, let $L$ be the integral lattice of the $2m$ slots, after scalar extension to the splitting valuation ring with uniformizer $\varpi$, let $T$ be its twisted fixed submodule and let $B\subseteq T$ be the graph span. The map $T/\varpi T\to L/\varpi L$ is injective. Indeed if $\varpi v\in T$ then $\varpi(F^a-1)v=0$ for the twisted Frobenius $F$, so $v\in T$. The highest terms just constructed give
\[
 \dim\operatorname{im}(B\to L/\varpi L)\ge\binom{2m}{m}^2
          =\operatorname{rank}T=\dim(T/\varpi T).
\]
Here the inequality follows from Theorem~\ref{red:nil} by taking a homogeneous independent sublist and comparing the largest degree in a putative dependence. The equality of ranks is the balanced word count. Thus $T=B+\varpi T$ and Nakayama gives $B=T$. This step covers characteristic two without a bound on $m$. Together with the preceding cases and interpolation this proves \eqref{red:local}.

The remaining assertions concern rational forms. The finite calculation above has no role in them.
\emph{The rational space and its form.}
In complementary degrees Poincar\'e duality restricts to a perfect
pairing of twisted fixed spaces by semisimplicity. Every cycle over
$\overline{\F}_p$ is defined over a finite extension. Its class
therefore belongs to the computed space. Algebraic spanning in both
degrees detects every nonzero class by intersection, proving the
equivalence assertion. Moreover choose bases of the two spaces from
our lists of cycles. Their intersection matrix is rational and
invertible. Pairing an arbitrary rational cycle with the complementary
basis shows that its coordinates in the first basis are rational.
To justify the restriction of duality, in twisted complementary degrees the trace pairing is Frobenius invariant. Its eigenspaces of eigenvalues $\lambda,\mu$ pair to zero unless $\lambda\mu=1$. A fixed vector orthogonal to the opposite fixed space is therefore orthogonal to the entire complementary cohomology and is zero. This argument also shows why rational spanning in both degrees is needed. The coordinates just obtained solve a linear system with rational right hand side, given by degrees of intersections of rational cycles. No embedding of $\Q_\ell$ into $\mathbb R$ is used.

For each label consider the rational algebra and alternating form
\[
 A_t=\Q[x]/(f_t(x)),\qquad
 \bar x=p^3/x,\qquad
 \omega_t(u,v)=\operatorname{Tr}_{A_t/\Q}((x-\bar x)u\bar v).
\]
The roots have absolute value $p^{3/2}$ and none is real, since a
real root would be its own opposite. Thus conjugation is the stated
involution and the form is nondegenerate. Multiplication by $x$
scales it by $p^3$. Over $\overline\Q_\ell$ this is isometric to the
middle Frobenius module, after choosing a Tate generator. Match the
eigenlines and rescale one vector in each pair to match their pairing.
The same choice is used in every slot of this label.
Indeed $A_t$ is finite \'etale, the involution permutes the four factors over a splitting field in fixed-point-free pairs, and $x-\bar x$ is a unit. Its negative under the involution gives skew-symmetry by trace invariance. The trace pairing of a finite \'etale algebra is perfect, proving nondegeneracy. For the comparison choose one generator of $\Z_\ell(1)$ and use all of its tensor powers compatibly with the normalized point classes.

Use the actual rational even intersection spaces from characteristic
zero and these models in odd degree. The pair cycles just used have
rational tensors in this model, because they correspond under
$\omega_t$ to powers of multiplication by $x$. All contractions,
permutations with their cohomological signs and even intersections
agree after scalar extension. By the basis argument the rational
algebraic space and its pairing are consequently realized in this
model over $\Q$. 
The ring structure in this model is specified by the even multiplication table, the unit action on $A_t$, the zero action of positive even degrees on $A_t$ and the rule $uv=\omega_t(u,v)z_t$ for two middle entries. On products use the graded tensor product. The identifications above preserve these rules, the top traces and the actions of Frobenius. In each degree the rational span of the listed tensors, after any splitting extension, is exactly the balanced space by interpolation. In particular its real scalar extension is the real form of the balanced space determined by the rational model. The equations for terms with a given set of odd slots and the operation of cup product by a rational divisor are defined over $\Q$ in this model. In particular on a square the middle contribution
has form
\[
 (\gamma_a,\gamma_b)=-\operatorname{Tr}_{A_t/\Q}(a\bar b).
\]
Indeed transposition is symplectic adjunction, and contraction of the
two degree three slots contributes the negative sign.
For example, write $T_{a,b}(v)=\omega_t(v,a)b$. Its symplectic adjoint is $-T_{b,a}$. Direct multiplication of rank-one maps gives $\operatorname{tr}(T_{a,b}T_{c,d}^{\dagger})=\omega_t(a,c)\omega_t(b,d)$. Cup product of the corresponding tensors has the negative of this value from the middle transposition. By bilinearity this gives the trace formula, since the adjoint of multiplication by $b\in A_t$ is multiplication by $\bar b$.

\emph{Primitive positivity.}
Let $N=\dim Z$, $0\leq 2j\leq N$ and $h$ be ample. Separate the K\"unneth summands by
the set of odd positions. Distinct sets are orthogonal for
$\int u v h^{N-2j}$ in codimension $j$ by parity on each factor.
The Lefschetz operator preserves these sets and kills every odd
slot individually. For a set of $2s$ odd positions the remaining
even product has dimension $N'=N-6s$ and codimension $j'=j-3s$,
so $N-2j=N'-2j'$. The primitive condition is exactly primitivity on
the even part tensored with the balanced subspace on the odd slots.
Indeed $H^1=0$ forces $h$ to be the sum of restrictions as in Proposition~\ref{aux:std}. Fixing the odd slots gives a tensor product of the balanced odd subspace and the entire corresponding even space by pair generation. The map $h^{N-2j+1}$ there is the identity on the odd subspace tensored with the corresponding even Lefschetz power. Its kernel is the stated tensor product. Distinct slot sets remain distinct under this map, so the kernels split as well.

The even intersections with the restricted ample classes may be
computed on complex fibres. Indeed each such class is a rational
linear combination of the specialized divisors, by the invertible
intersection pairing with the dual curves. After clearing denominators
the corresponding divisor on a smooth projective model is ample on
the geometric special fibre by numerical equivalence, hence ample on
the generic fibre by openness. Thus the even primitive form has sign
$(-1)^{j'}$ by the classical Hodge--Riemann relations.
This uses exactly the lifting argument in Proposition~\ref{aux:std}, separately on each remaining copy. The lifted sum is ample on the product, and all even-slot tensors are of Hodge type $(j',j')$. The same kernel calculation puts their primitive part in the primitive space for that product. If there are no even slots, its form in degree zero is multiplication on $\mathbb R$.

On $A_t\otimes\mathbb R\simeq\C^2$ choose $J_t$ equal to multiplication
by $i$ or $-i$ on each component so that
$\omega_t(u,J_t v)$ is positive definite symmetric. Such a choice
exists since the two components are orthogonal real symplectic planes.
More explicitly, on a component with $x=a+ib$, $b\ne0$, the trace of $(x-\bar x)u\overline{iv}$ is $4b\operatorname{Re}(u\bar v)$. Choose $J_t$ to multiply by $\operatorname{sign}(b)i$ on this component.
On conjugate eigenlines the two scalars of $J_t$ are opposite.
Their product is one, hence the tensor of the $J_t$ acts as identity
on the entire balanced subspace, independently of the matching.
There the tensor of the alternating forms is therefore the restriction
of a positive definite real tensor product form. Reordering the odd
slots in the cup product contributes
$(-1)^{\binom{2s}{2}}=(-1)^s$. The resulting sign
$(-1)^{j'+s}=(-1)^j$ is precisely the Hodge standard sign. This
argument includes intersections between products formed from
different matchings.
In detail, for $\Omega$ the ordinary tensor product of the alternating forms and $J$ the tensor product of the chosen complex structures, the positive tensor product metric is $(u,v)\mapsto\Omega(u,Jv)$. Its restriction equals $\Omega$ because $Jv=v$ on balanced tensors. Together with the even sign and the cup-product sign, this proves positive definiteness of $(-1)^j\int_Z uvh^{N-2j}$ on the real scalar extension of the rational primitive algebraic classes. This is the asserted standard conjecture for every choice of multiplicities under \eqref{aux:max}, and for the single square under its stated weaker condition.
\label{idx:en15}\end{proof}

The condition on the Frobenius roots is local and uses no information about other reductions. To see how often it occurs for a fixed tuple, we return to the joint arithmetic group. This argument controls all powers at once because the Frobenius torus is already determined by one copy of each label.
\begin{cor}[Maximal Frobenius tori for a fixed tuple]\label{aux:density}
For a fixed finite set of distinct rational labels outside $\{0,1\}$,
under Hypothesis~\ref{input} at one prime, condition \eqref{aux:max} holds on a set
$\mathcal P_\Lambda$ of good primes of Dirichlet density one, simultaneously for all powers. Explicitly,
\[
 \lim_{s\downarrow 1}
  \frac{\sum_{p\in\mathcal P_\Lambda}p^{-s}}{\log(1/(s-1))}=1 .
\]
\end{cor}
\begin{proof}\label{proof:loc18}\phantomsection\label{idx:st16}
Apply the Frobenius torus theorem of Serre in the formulation of
\cite[Theorem~O and Remark~3.1(6)]{aux:Hui} to the direct sum of the
middle compatible systems. The assumed algebraic monodromy group is
connected reductive and the representation is semisimple. Indeed
the independent symplectic factors are contained in the identity
component and the common multiplier is a nonzero power of the
cyclotomic character with Zariski dense image. The roots
are pure of weight three, integral and units outside $p$ by reciprocity.
Their normalized $p$-adic valuations lie in $[0,3]$ with denominators
at most four by the quartic polynomials. These give the required
finite set of slopes. More explicitly, one can use
\[
 Q_0=\{a/b:1\le b\le4,\ 0\le a\le3b,\ a,b\in\Z\}.
\]
Integrality at a finite place of both $\alpha$ and $p^3/\alpha$
implies $0\le w(\alpha)\le3w(p)$. This is condition (b) at
$w\nmid p$ and supplies the interval in (c) at $w\mid p$.
Condition (a) is purity. Theorem~O puts failure of maximality
in a proper closed subvariety of the connected monodromy group.
Remark~3.1(6) gives the Dirichlet density assertion in characteristic
zero for the coefficient system under consideration. The maximal torus criterion now gives
\eqref{aux:max}. In
particular the rank of the common-multiplier group is
$1+2|\Lambda|$. Over an algebraic closure one maximal torus is
parametrized by the independent coordinates $c,x_t,y_t$ through
\[
 \left(\operatorname{diag}(x_t,y_t,c/x_t,c/y_t)\right)_{t\in\Lambda}.
\]
The two coordinates per label form a maximal torus in each
symplectic kernel, and $c$ is the one common multiplier. The
group generated by all Frobenius roots has this rank precisely
when the list in \eqref{aux:max} has no relation modulo torsion,
because adjoining $p$ when $p^3$ already occurs changes no rank.
The discriminants in the integral bound depend on $p$. No density
statement about their $\ell$-adic valuations follows here.
In particular for each root the ramification degree of its local field over $\Q_p$ is at most its degree, hence at most four. This proves the denominator bound even when $f_t$ factors. The absolute values required in the torus theorem are the same at every archimedean embedding by purity and the finitely many primes of bad models may be discarded. Apply the torus theorem at one fixed coefficient prime. The resulting independence condition is expressed in algebraic numbers alone and the same set of reduction primes therefore works for the rational assertions at all $\ell\ne p$.
For multiplicities $n_t\ge1$, replacing $\bigoplus_t V_t$ by $\bigoplus_t V_t^{\oplus n_t}$ repeats roots without changing their multiplicative subgroup. Deleting factors selects a subset of a multiplicatively independent family modulo torsion. Thus the same set of primes suffices simultaneously, without intersecting countably many density-one sets.
\label{idx:en16}\end{proof}

\subsection{Matching ranks at a regular nilpotent element}\label{red:block}

We now remove the degree bound from the calculation with integral minors. At a single residual root one needs a lower bound on the rank after collision of the eigenvalues. Specialization by itself gives the inequality in the other direction. We prove the missing inequality by lifting relations through the equations of the nilpotent cone. All groups in this argument are algebraic groups. In particular, over a finite field we do not take invariants of the finite group of rational points.

For comparison, Luo and Xiao \cite[Theorem~2.10]{LX} describe the complex centralizer algebra via decorated Brauer diagrams under a normality condition. We only need the dimension of the span of specific tensors. The modular input for our calculation is the matrix invariant theorem of Zubkov in the form of \cite[Theorem~7.1]{MQ}, and the theory of good filtrations. Two difficulties occur in characteristic two. Skew symmetrization cannot be divided by two, and the spectrum of a symplectic Lie algebra element cannot consist of distinct opposite pairs. We address the first by lifting highest weight vectors and the second by comparing the graded dimensions of covariants before introducing a semisimple element.

\begin{thm}[Rank of single-block matchings]\label{red:nil}
Let $k$ be an arbitrary field, $r\ge1$ and $m\ge0$ integers, and put $h=2r$. In a space $V$ with basis $e_0,\ldots,e_{h-1}$ let
\[
 T_d=\sum_{i=0}^d(-1)^i e_i\otimes e_{d-i}
 \qquad (0\le d<h).
\]
In $V^{\otimes 2m}$ let $W_m$ be spanned by products over perfect matchings, placing an independently chosen $T_d$ at each edge in increasing slot order. Then
\begin{equation}\label{red:rank}
 \dim_k W_m=\sum_{a_1+\cdots+a_r=m}
             \frac{(2m)!}{\prod_{j=1}^r (a_j!)^2}.
\end{equation}
The sum counts words over the integers. In particular for $h=4$ the dimension is $\binom{2m}{m}^2$ for every $m$, including in characteristic two.
\end{thm}
\begin{proof}\label{proof:loc19}\phantomsection\label{idx:st21}
Rank is unchanged by extension of scalars. Work over an algebraic closure. Put
\[
 \omega(e_i,e_j)=(-1)^i\delta_{i+j,h-1},\quad
 G=\Sp(V,\omega),\quad \mathfrak g=\{A\mid A^*=-A\},
 \qquad Ne_i=e_{i-1},\quad e_{-1}=0,
\]
where the star denotes the adjoint. The two summands in
$\omega(Ne_i,e_j)+\omega(e_i,Ne_j)$ cancel, so $N\in\mathfrak g$.
Write $X=V^{\otimes 2m}$, $S=k[\mathfrak g]$ and
$\mathcal A=(S\otimes X)^G$, the graded space of polynomial equivariant maps $\mathfrak g\to X$. Define $f_{2j}$ by
\[
 \det(zI-A)=z^h+\sum_{j=1}^r f_{2j}(A)z^{h-2j}.
\]
This identity also holds in characteristic two. If $J$ is the integral Gram matrix of $\omega$, then $A\in\mathfrak g$ precisely when $JA$ is symmetric. Take $A=J^{-1}B$ with $B$ the universal symmetric matrix over $\mathbb Z$. Its characteristic polynomial is even over $\mathbb Q$ since $A^*=-A$ and $h$ is even. As $J$ is unimodular, the odd coefficients vanish identically over $\mathbb Z$ and hence after any base change.

\smallskip
\emph{The fibre at zero.}
The vanishing ideal of the closure of $G\cdot N$ is
$I=(f_2,f_4,\ldots,f_h)$ and the indicated generators form a regular sequence.
Indeed their common zero set is the nilpotent cone. Every nilpotent $A$ strictly lowers a complete self-dual flag. Choose a line $L$ in its kernel. Then $A(V)\subseteq L^\perp$ and the induced skew-adjoint endomorphism on $L^\perp/L$ is nilpotent. Induction constructs the desired flag. The flag variety is irreducible of dimension
$(2r-1)+(2r-3)+\cdots+1=r^2$, by the same successive choices of lines. The space of strictly lowering endomorphisms in $\mathfrak g$ has dimension $r^2$ for each flag. In a symplectic basis adapted to the isotropic half, the blocks are a strictly upper triangular $r$ by $r$ matrix, its negative transpose, a symmetric upper-right block and a zero lower-left block. Thus the incidence variety is a vector bundle of dimension $2r^2$. Its image is irreducible of dimension at most $2r^2$. The opposite inequality follows from the $r$ equations in dimension $2r^2+r$.

The commutant of $N$ in $\operatorname{End}(V)$ consists of polynomials $P(N)$ of degree below $h$ by cyclicity. Membership in $G$ means $P(-z)P(z)=1$ modulo $z^h$. In odd or zero characteristic the constant term is $\pm1$, the odd coefficients are free and each successive even coefficient is uniquely determined since its multiplier is twice the constant term. In characteristic two, writing $P(z)=\sum_i p_i z^i$, the equation becomes $\sum_{i<r}p_i^2 z^{2i}=1$ modulo $z^{2r}$. On geometric points this imposes $p_0=1$ and $p_i=0$ for $1\le i<r$, leaving $p_r,\ldots,p_{2r-1}$ free. The dimension of the stabilizer is therefore $r$ in either case. The orbit has dimension $\dim G-r=2r^2$ by the fibre dimension theorem and is dense. This argument requires no smoothness of the stabilizer. The equations of height $r$ form a regular sequence in the polynomial ring, by the complete intersection criterion (equivalently localize at the homogeneous maximal ideal and extend to a system of parameters). At $N$ the derivative of the determinant in direction $B$ is
\[
 -\operatorname{tr}\big(\operatorname{adj}(zI-N)B\big)
  =-\sum_{a=0}^{h-1} z^{h-1-a}\operatorname{tr}(N^aB).
\]
For $1\le l\le r$ put $u_l=e_{r+l-1}$ and $B_l=u_l\otimes\omega(u_l,-)$. We have $B_l^*=-B_l$, so these are admissible tangent directions. Direct calculation gives
\[
 (df_{2j})_N(B_l)=-\operatorname{tr}(N^{2j-1}B_l)
 =-\omega(u_l,N^{2j-1}u_l)
 =-(-1)^{r+l-1}\delta_{jl}.
\]
Indeed the indices of the two basis vectors sum to $h-1$ exactly for $j=l$. Thus the Jacobian has rank $r$ even in characteristic two. The intersection is smooth at $N$ and therefore generically reduced. A complete intersection has no embedded associated primes, so it is reduced. This proves the assertion about $I$.

\smallskip
\emph{Restriction from matrices to the Lie algebra.}
We need exactness on two particular sequences of rational representations. A good filtration for a reductive group $L$ has successive factors the induced modules $\nabla_L(\lambda)$ of dominant highest weight $\lambda$. Write $\Delta_L(\lambda)$ for the Weyl module. We use the criterion in \cite[II.4.16]{Jan} that a finite-dimensional $L$-module $M$ has a good filtration if and only if
$\operatorname{Ext}^1_L(\Delta_L(\lambda),M)=0$ for all dominant $\lambda$. In that case all the higher groups vanish as well. We also use the tensor product theorem for good filtrations \cite[II.4.21]{Jan}. In characteristic zero the corresponding statements follow from complete reducibility.

For this step take $L=\operatorname{GL}(V)$. Write $R_b$ for degree $b$ functions on all bilinear forms and $S_b$ for degree $b$ functions on symmetric bilinear forms, both zero for $b<0$. The action is $(gF)(B)=F(g^{\mathsf t}Bg)$. The map $A\mapsto JA$ identifies these spaces upon restriction to $G$ with degree $b$ functions on all endomorphisms and on $\mathfrak g$, respectively. Indeed $g^{\mathsf t}JAg=Jg^{-1}Ag$ for $g\in G$. We have an exact sequence of $L$-modules
\[
 0\longrightarrow D_b\longrightarrow
 R_b=\operatorname{Sym}^b(V\otimes V)
 \xrightarrow{\rho_b}
 S_b=\operatorname{Sym}^b(\operatorname{Sym}^2 V)\longrightarrow 0 .
\]
Here $\rho_b$ restricts functions, and $\operatorname{Sym}^2 V$ is the quotient of $V\otimes V$ by the elements $v\otimes w-w\otimes v$. This distinction matters in characteristic two. By the characteristic-free Cauchy filtration \cite[Theorem~III.1.4]{ABW}, the factors of $R_b$ for the two general linear groups acting separately are the external products of the Schur modules $\nabla_L(\lambda)$ with themselves, for partitions $\lambda$ of $b$ with at most $h$ parts. Restricting to the diagonal copy of $L$ and applying the tensor product theorem gives a good filtration of $R_b$.

We next show that both $D_b$ and $S_b$ have good filtrations. Let $U$ be the upper unitriangular subgroup of $L$ and let the diagonal torus act with the standard ordering of weights. For any dominant $\lambda$ the universal property of the Weyl module \cite[II.2.13]{Jan} identifies
\[
 \operatorname{Hom}_L(\Delta_L(\lambda),M)=(M^U)_\lambda .
\]
Restriction from symmetric matrices to diagonal matrices is injective on $S_b^U$. Indeed, on the dense open set where every leading principal minor is nonzero, successive additions of earlier columns to later columns and the matching row operations diagonalize a symmetric matrix by upper unitriangular congruence. At the first step one subtracts $B_{1j}/B_{11}$ times the first column from column $j>1$ and performs the transpose operation on rows. The leading minors of the remaining block are the corresponding original leading minors divided by $B_{11}$. This proves the assertion by induction without dividing by two.

The restriction of any nonzero $F\in(S_b^U)_\lambda$ to a diagonal matrix with entries $d_i$ must therefore be $c\prod_i d_i^{a_i}$ for some $c\ne0$, with $\lambda_i=2a_i$ and $\sum_i a_i=b$. The weights $2a$ are distinct as characters of the algebraic torus in all characteristics. Dominance gives $a_1\ge\cdots\ge a_h\ge a_{h+1}=0$. Writing $P_j$ for the leading principal minor of order $j$ on all matrices, the polynomial
\[
 \widetilde F=c\prod_{j=1}^h P_j^{a_j-a_{j+1}}\in R_b
\]
has weight $\lambda$ and is $U$-invariant since upper triangular congruence acts on each leading block by its corresponding leading block. It agrees with $F$ on all diagonal matrices. Injectivity now gives $\rho_b(\widetilde F)=F$.

Consequently $\operatorname{Hom}_L(\Delta_L(\lambda),\rho_b)$ is onto for every dominant $\lambda$. The long exact sequence gives
$\operatorname{Ext}^1_L(\Delta_L(\lambda),D_b)=0$ by the good filtration of $R_b$. Thus $D_b$ has a good filtration. The vanishing of $\operatorname{Ext}^2_L(\Delta_L(\lambda),D_b)$ in the same sequence then gives a good filtration of $S_b$.

Restriction of a good filtration from $\operatorname{GL}(V)$ to $\Sp(V,\omega)$ yields a module with a good filtration, including in characteristic two \cite[proof of Proposition~7.2]{MQ}. Applying this to the preceding modules and to $V$, and using the tensor product theorem for $G$, shows that $D_b\otimes X$ and $S_b\otimes X$ have good filtrations. Taking $\Delta_G(0)=k$ in the cohomological criterion yields
\[
 H^i(G,D_b\otimes X)= H^i(G,S_b\otimes X)=0 \qquad(i>0).
\]
In particular the map
\begin{equation}\label{red:covlift}
 (R_b\otimes X)^G\longrightarrow (S_b\otimes X)^G
\end{equation}
is surjective. This supplies the required lifts of covariants.

\smallskip
\emph{Lifting invariant relations.}
We claim
\begin{equation}\label{red:lift}
 \ker(\mathcal A\xrightarrow{\mathrm{ev}_N} X)
       = (I\otimes X)^G=\sum_{j=1}^r f_{2j}\mathcal A .
\end{equation}
The first equality follows by equivariance, density and reducedness, applied to each coordinate. For the second we use the preceding cohomology vanishing. In degree $b$ tensor the truncated Koszul resolution of $I$ with $X$. Its term in exterior degree $u\ge1$ is
\[
 K_u=\bigoplus_{\substack{J\subseteq\{1,\ldots,r\}\\ |J|=u}}
           S_{b-\sum_{j\in J}2j}\otimes X.
\]
The sequence $0\to K_r\to\cdots\to K_1\to I_b\otimes X\to0$ is exact. Starting at the left, the long cohomology sequences for successive images show that each image has vanishing higher cohomology and that each differential surjects on invariants of its image. In particular the last map is onto on invariants, as required. This explains precisely why taking invariants is legitimate in positive characteristic.

\smallskip
\emph{Independence of the characteristic.}
Let $q_b$ denote the dimension in degree $b$ of $\mathcal A/\sum_{j=1}^r f_{2j}\mathcal A$. Taking the alternating sum of dimensions in the exact sequence of invariants just obtained gives
\[
 q_b=\sum_{J\subseteq\{1,\ldots,r\}}(-1)^{|J|}
 \dim\mathcal A_{b-\sum_{j\in J}2j}.
\]
For each $d\ge0$ the number $\dim\mathcal A_d$ is the multiplicity of $\nabla_G(0)$ in a good filtration of $S_d\otimes X$. Indeed taking invariants is exact along that filtration by the same vanishing, and $\nabla_G(\lambda)$ has invariant space of dimension $\delta_{\lambda,0}$ by Frobenius reciprocity. The formal character of $S_d\otimes X$ is independent of the characteristic, as seen by taking the monomial basis in the symmetric powers and the tensor basis in $X$. The induced characters are independent of the characteristic by the Weyl character formula and linearly independent by their highest weights. Their multiplicities are therefore independent of the characteristic. This proves the same assertion for every $q_b$. By \eqref{red:lift} the graded quotient embeds as a vector space in $X$ by evaluation, so only finitely many $q_b$ are nonzero. In particular the dimension of the image of evaluation at $N$ is independent of the characteristic.

\smallskip
\emph{Evaluation and pairings.}
Identify tensors with multilinear forms by $\omega$. We show that at each $A\in\mathfrak g$ the image of evaluation on $\mathcal A$ is the span of matching products of
\[
 (u,v)\longmapsto \omega(u,A^a v)\qquad(0\le a<h).
\]
Every such product comes from an equivariant polynomial map. Conversely, lift each homogeneous piece of a covariant by \eqref{red:covlift}. Since $\operatorname{End}(V)^*\simeq V\otimes V$ as $G$-modules by $\omega$, we can regard the lift as an invariant polynomial in $m+1$ full matrices, linear in each of the last $m$. By \cite[Theorem~7.1]{MQ} this is a polynomial in characteristic coefficients of words in matrices and their adjoints. Keep only the component of degree one in each of the last $m$ matrices. A coefficient of order $j$ has degree $j$ times the number of appearances of each variable in the word. Consequently each word involving a last variable occurs through a trace, and each such variable occurs just once across the traces. Words in the first matrix alone contribute scalars at evaluation.

Substitute $Y_i=u_i\otimes\omega(v_i,-)$ for the last variables. This substitution identifies the space of linear forms in $Y_i$ with all bilinear forms in $(u_i,v_i)$. Its adjoint is $-v_i\otimes\omega(u_i,-)$. After these possible interchanges and signs, each trace is of the form
\[
 \operatorname{tr}(Y_{i_1} A^{b_1}\cdots Y_{i_l} A^{b_l})
    =\prod_{j=1}^l\omega(v_{i_j},A^{b_j}u_{i_{j+1}}),
    \qquad i_{l+1}=i_1 .
\]
Here $A^*=-A$ absorbs all stars on $A$. These are exactly products on disjoint pairs of vector slots. Cayley--Hamilton reduces the exponents to the claimed range. At $N$ the inverse alternating tensor is $T_{h-1}$ up to sign and
$(1\otimes N^a)T_{h-1}=T_{h-1-a}$. This identifies the image with $W_m$.

\smallskip
\emph{Comparison with a split regular element.}
The preceding two steps show that $\dim W_m$ is independent of the characteristic. We now work over $\mathbb C$ for the rest of the proof. Choose a diagonal $H$ in the given basis with entries
$x_1,\ldots,x_r,-x_r,\ldots,-x_1$ all distinct. At $H$ the image lies in the weight-zero space for the diagonal symplectic torus. Conversely the spectral projector onto any one coordinate is a polynomial of degree below $h$ in $H$, by interpolation. Applying one such projector to the second leg of the inverse alternating tensor gives a single pair of opposite weights. A weight-zero word has equally many occurrences of the two letters in every opposite pair. It can therefore be assembled from these tensors by a matching. The image at $H$ has dimension equal to the word count on the right of \eqref{red:rank}.

For clarity let $P_\lambda(A)=\prod_{\mu\ne\lambda}(A-\mu I)/(\lambda-\mu)$, with the product over eigenvalues of the chosen $H$. This is an equivariant polynomial in the variable $A$ with fixed scalar coefficients. If $\Omega$ denotes the invariant inverse tensor, then
\[
 (1\otimes P_\lambda(H))\Omega
       \in V_{-\lambda}\otimes V_\lambda\setminus\{0\}.
\]
Indeed $H^*=-H$ gives $(\mu+\lambda)\omega(V_\mu,V_\lambda)=0$, and nondegeneracy pairs the two lines perfectly. Applying the polynomials separately on disjoint pairs realizes each balanced basis word up to a nonzero scalar. This interpolation is made only over $\C$.
By \eqref{red:lift}, homogeneous lifts of a basis of $\mathcal A/\sum f_{2j}\mathcal A$ generate $\mathcal A$ over $k[f_2,f_4,\ldots,f_{2r}]$. Indeed subtract the lifted residue of a homogeneous element and use induction on degree on the coefficients of each positive-degree $f_{2j}$. The number of lifts is $\dim W_m$, so evaluation at $H$ gives the lower bound on $\dim W_m$. For the upper bound, $N+tH$ is triangular with distinct diagonal entries whenever $t\ne0$. It is symplectically conjugate to a regular diagonal element since its eigenspaces pair only at opposite eigenvalues. The finite matrix of matching products depends polynomially on $t$. All minors larger than the word count vanish for $t\ne0$ and hence at zero. This proves equality. For $r=2$ the final simplification is
\[
 \sum_{i=0}^m\frac{(2m)!}{(i!)^2((m-i)!)^2}
  =\binom{2m}{m}\sum_{i=0}^m\binom mi\binom m{m-i}
  =\binom{2m}{m}^2
\]
by extracting the coefficient of $x^m$ in $(1+x)^m(1+x)^m$. These are integer counts before passage to any field.
\label{idx:en21}\end{proof}

The result concerns one cyclic block. It gives no rank formula for a list of distinct integral lattices connected by maps of nonunit determinant. In particular the prime five in a mixed product of originals and mirrors requires its own lattice analysis.

\subsection{A finite test for the required powers}\label{sec:bounded}
For one prescribed product the maximal torus requirement can be
replaced by a finite computation. Suppose the $f_t$ have simple
roots. For a vector of multiplicities $\mathbf n=(n_t)$ let
$\mathcal B(\mathbf n)$ be the following condition. For every
nonzero integral array $(d_{ti})$ such that
\[
 \sum_{i=1}^2|d_{ti}|\le n_t\quad\text{for every }t,
 \qquad \sum_{t,i}d_{ti}\equiv0\pmod2 ,
\]
one has
\[
     \prod_{t,i}(\alpha_{ti}^2/p^3)^{d_{ti}}\notin\mu_\infty ,
\]
where $\mu_\infty$ denotes all roots of unity. This is independent
of which member of an opposite pair is selected. It can be checked
in a common splitting field of degree $D$ by testing cyclotomic
polynomials of degree at most $D$. Indeed $\varphi(m)\ge\sqrt{m/2}$
by the prime power formula, so $m\le2D^2$ suffices.

\begin{prop}[Exact criterion for rational graph generation]\label{prop:bounded}
For the indicated product with simple roots, $\mathcal B(\mathbf n)$
is necessary and sufficient for rational graph generation in every
codimension over every finite extension. Under this condition all
conclusions of Theorem~\ref{aux:finite} for the prescribed product
hold. If just one label occurs and its quartic is irreducible over
$\Q$, absence of a root of unity among the quotients of distinct
roots implies \eqref{aux:max} and hence works for all powers.
\end{prop}
\begin{proof}\label{proof:loc20}\phantomsection\label{idx:st103}
In a word with an even total number of odd slots take $d_{ti}$ to
be the excess of the first eigenvalue over its opposite. The square
of the twisted eigenvalue is exactly the product displayed above.
Conversely a given array is realized by using $|d_{ti}|$ copies of
the eigenvalue specified by its sign and units on all remaining
positions. The total number of middle slots is even. If the product
is torsion, the word becomes fixed over a finite extension. It is
outside the balanced span if the array is nonzero. Descent of the
dimension comparison follows by flat scalar extension on kernels.
Under $\mathcal B(\mathbf n)$ precisely the balanced words are fixed
over any finite extension. All arguments of
Theorem~\ref{aux:finite} then apply, since they use only simplicity
of the roots and this description of the fixed summands. Whenever
a square of a label is needed, the test on its two slots excludes
all quotients of distinct roots that are roots of unity.

For an irreducible quartic, the relation space over $\Q$ for the
two normalized squares modulo torsion is stable under the signed
permutation action of the splitting group. It contains no coordinate
vector, since a normalized square is the quotient by the opposite
root. If the space were a line, transitivity on the four roots
would supply a signed interchange preserving that line. A rational
eigenline for a signed interchange has coordinates equal up to
sign, since the square of the interchange is $I$ or $-I$.
This would make the quotient of one root by a member of the
other pair torsion. Hence the space is zero. In a multiplicative
relation involving $p$ and the two eigenvalues, absolute values
determine the exponent of $p$ from the others. Squaring the
relation thus gives a relation between normalized squares, which
proves \eqref{aux:max}.
\label{idx:en103}\end{proof}

\subsection{Recovering higher powers from the square}\label{sec:smithF}
Cyclicity of Frobenius itself is sufficient but quite restrictive.
If $F$ is scalar modulo $\ell$, it may still give a cyclic matrix
after subtracting a scalar and dividing by a power of $\ell$.
This changes the order generated by the matrix, even though it
does not change its rational centralizer. We first give a criterion
which refers only to that centralizer.

\begin{prop}[A test on the saturated pair lattice]\label{prop:cycpair}
Assume \eqref{aux:max}, or the hypotheses of
Proposition~\ref{prop:bounded} for the product considered.
Suppose at each repeated label the image of
$C_t\otimes\overline{\F}_\ell$ in the endomorphisms of the
residual space contains a cyclic operator. Then products of
the full pair lattices $C_t$ and even classes generate every
integral twisted fixed lattice. One can take $b_t=c_t$ in
\eqref{red:local}. Over any specified finite extension, integral
Tate surjectivity on the product is equivalent to integral Tate
surjectivity for the square of each repeated label.
\end{prop}
\begin{proof}\label{proof:loc21}\phantomsection\label{idx:st104}
The integral centralizer is saturated in the endomorphism lattice,
so its reduction embeds and has dimension four. It is commutative
by the characteristic-zero calculation. A cyclic matrix $B$ in
the reduction generates that algebra, since its first four powers
are independent. The adjoint preserves the centralizer, so on
$k[B]$ for $k=\overline{\F}_\ell$ it is an involution. The
primitive idempotents give the primary spaces of $B$, paired
perfectly under this involution. A self-paired space has even
dimension and two distinct paired spaces have the same dimension.

If all these spaces have dimension at most two, the proof for
two merging eigenlines in Theorem~\ref{aux:finite} applies to
their pair tensors directly over $k$. Specifically in dimension
two each local algebra is generated by a single Jordan block,
so its two tensors give the bracket and the pure tensor used
there. For a pair of distinct spaces use the transpose-dual
operators on the other side. Distinct assignments of primary
spaces to positions have disjoint supports. To count the resulting
independent vectors give each self-paired plane one formal pair of
opposite letters, and each pair of spaces of dimension $b$ exactly
$b$ formal pairs with one letter on either side. There are two
formal pairs in all. A self-paired plane with $2i$ slots and a
pair of planes with $i$ slots on each side both give
$\binom{2i}i$ independent tensors, exactly their balanced word
counts by the bracket argument. Opposite lines contribute one
when their multiplicities agree. Summing gives
$\binom{2m}m^2$ for $2m$ middle slots. This counts vectors in the
residual tensor space without having to lift its individual
idempotents.

In the remaining case the algebra is $k[N]/(N^4)$ acting in
one Jordan block. Here $N$ is the generator after subtracting
the single eigenvalue. Write $N^*=\epsilon N+uN^2+vN^3$.
The involution gives $\epsilon^2=1$. In odd characteristic
$\epsilon=1$ would make the involution the identity, by
comparing the quadratic and then cubic coefficients of its
square. This is impossible since $(1-*)/2$ on the integral
centralizer is an idempotent of rank two by the four distinct
characteristic-zero roots in opposite pairs. In characteristic
two $1=-1$ already. Thus $\epsilon=-1$ in every case.
For the identity tensor $w$ the equality
$(N\otimes1)w=(1\otimes N^*)w$ puts its highest component in
the kernel of $N\otimes1+1\otimes N$ in the grading used in
Theorem~\ref{aux:finite}. Nondegeneracy forces that component
to be a nonzero multiple of $T_3$. The four operators $1,N,N^2,N^3$
give the required leading tensors, so Theorem~\ref{red:nil} again
supplies the full rank. After scalar extension to a splitting
valuation ring, saturation and Nakayama now prove the generation
claim as in Theorem~\ref{aux:finite}. Multiplication by $\ell^{c_t}$
per pair suffices for the graph bound.

If each square has integral surjectivity, every operator just
required on a pair is represented by a cycle with integral
coefficients at $\ell$ over the prescribed field. Exterior products
realize the full lattice. Conversely pull a class back from one
square and restrict at the rational points on the remaining
positions supplied by Proposition~\ref{int:toric}. These operations
are compatible with cycle classes and their composite is the
identity. This proves the equivalence.
\label{idx:en104}\end{proof}

There is also a finite test for any particular multiplicity,
including when the cyclic operator test fails. For each $t$ form a
matrix $M_{t,i}$ over $\F_\ell$ with $4^{2i}$ rows indexed by
basis words. Its columns consist of all products over matchings of
$2i$ positions, putting on each edge the tensor $\gamma$ of any
one of four basis elements of $C_t/\ell C_t$. In the definition of
$C_t$ the centralizer is taken before reduction. Under the same
root hypotheses, generation of the integral fixed lattices by the
full pair lattices and even classes is equivalent to
\[
        \operatorname{rank} M_{t,i}=\binom{2i}i^2
        \qquad (1\le i\le\lfloor n_t/2\rfloor,\ t\in\Lambda).
\]
Indeed each twisted fixed lattice is saturated in the ambient
tensor lattice, being the kernel of an integral endomorphism.
Its reduction therefore embeds, and its rank is the balanced
word count. Nakayama proves the equivalence on the single-label
summands. Tensoring over labels proves sufficiency, and using the
unit on all remaining slots proves necessity. The criterion
concerns generation by these tensors. A deficient rank would
leave open the possibility of additional integral algebraic cycles.

We next determine the entire graph quotient when a scalar can be
removed in this way. For $2m$ middle positions let $q_{m,j}$ be the
rank of the products of $T_{3-i}$ in Theorem~\ref{red:nil} with
$\sum i=j$. Equivalently these products have total basis degree
$3m-j$. These ranks are independent of the field by the graded
proof of that theorem. We include $q_{0,0}=1$.

\begin{thm}[Smith factors at a scalar congruence]\label{thm:scalarF}
At one repeated label suppose
\[
 F=uI+\ell^a H,\qquad a\ge1,\quad
 u\in\Z_\ell^\times,\quad H\in\operatorname{End}_{\Z_\ell}(L),
       \qquad \bar H\text{ cyclic}.
\]
Under the root assumptions of Proposition~\ref{prop:cycpair},
the elementary divisors of the graph inclusion on the twisted
fixed lattice of $2m$ middle slots at that label, for $2m\le n_t$,
are
\[
        \ell^{aj}\quad\text{with multiplicity }q_{m,j},
             \qquad 0\le j\le 3m .
\]
In particular the exponent of its cokernel is $\ell^{3ma}$.
On products, the elementary divisors on a K\"unneth summand
multiply over the labels. Even positions carry only unit factors.
\end{thm}
\begin{proof}\label{proof:loc22}\phantomsection\label{idx:st105}
Replace $F$ by $u^{-1}F$, which gives the same graph lattice.
Write $F'=I+\delta A$ with $\delta=\ell^a$, $A=u^{-1}H$.
Its multiplier is $1+\delta c$ with $c\in\Z_\ell$ by the
similitude identity. The graph order has basis
$1,\delta A,\delta^2 A^2,\delta^3 A^3$ by binomial inversion.
The full centralizer has basis $1,A,A^2,A^3$ by cyclicity of
$\bar A$ and the lifting of a cyclic vector. For any matching
let $B(M)$ denote the product of the pair tensors for $M^{i}$
on the edges, $0\le i\le3$. The degree of this choice of $B$ is
$\sum i$. We must keep track of the factors $\delta^{\deg B}$
when straightening these products.

\emph{Choosing homogeneous representatives.}
Work over the complete unramified valuation ring $\mathcal O$
with residue field $k=\overline{\F}_\ell$. This is a faithfully
flat extension of $\Z_\ell$ with uniformizer $\ell$.
In the notation of Theorem~\ref{red:nil} take $h=4$. On the
symplectic Lie algebra the quotient of the graded covariants by
$f_2,f_4$ evaluates injectively at $N$. Each degree-$j$ matching
evaluates, up to sign, to the indicated product of $T_{3-i}$.
These products span the evaluation image degree by degree. Indeed
the evaluation image is their span and its graded quotient embeds
by \eqref{red:lift}. Choose $q_{m,j}$ such products $B_{j,b}$ in
each degree giving a basis there. Consequently
\[
           f_2^{e_2}f_4^{e_4}B_{j,b},\qquad
           2e_2+4e_4+j=d,
\]
span every space of homogeneous degree-$d$ covariants over $k$
by induction on $d$. They span the integral covariants on the
Lie algebra over $\mathcal O$ as well. In each degree the
equivariance equations cut out a saturated submodule in a finite
free polynomial module. Reduction of this submodule consists
of covariants since every symplectic matrix over $k$ lifts to
$\mathcal O$ by lifting a symplectic basis and correcting pairings
successively. The displayed spanning vectors lift over $\mathcal O$,
so Nakayama gives the integral assertion.

\emph{Deforming the identity in the matrix variable.}
We need this lifting statement for a similitude close to the
identity, including at two. Let $J$ be the integral alternating
Gram matrix. With a variable $s$ and a variable scalar $z$, put
\[
 \mathcal R=\mathcal O[s,z,M]\big/
     (M^{\mathsf t}J+JM+sM^{\mathsf t}JM-zJ).
\]
Here $M$ is a matrix of sixteen variables. The ideal is given
by the six entries above the diagonal of the alternating matrix.
Give $M,z$ weight one and $s$ weight $-1$. The equations are
homogeneous. The symplectic group acts by conjugation on $M$
and fixes $s,z$. Modulo $s$, the six equations are independent
linear equations with a unit minor, since $JM$ is unrestricted
and $JM-(JM)^{\mathsf t}$ has arbitrary upper entries.
Thus $\mathcal R/(s)$ is a polynomial algebra with $z$ as a
free variable, and $\mathcal R/(s,z)$ is the coordinate ring
of the symplectic Lie algebra. Also $s$ is a nonzero divisor
in $\mathcal R$. To see this localize the ambient polynomial
ring at any prime containing $s$ and the equations. Starting
with $s$ and then the six equations gives a regular sequence
by the unit minor. In a Noetherian local ring regular sequences
in the maximal ideal are permutable, so $s$ remains regular
after imposing the equations. Away from $s=0$ it is a unit.

Let $D$ be a homogeneous covariant over $\mathcal R$ of weight
$d\ge0$ with values in the tensor space of $2m$ slots. Modulo
$s,z$ it is a linear combination of the representatives above.
Lift these polynomial expressions to $\mathcal R/(s)$ using
the characteristic coefficients of $M$ and the same matching
products. They are equivariant on all matrices. The difference
is divisible by $z$ in $\mathcal R/(s)$, and its quotient is
equivariant because $z$ is regular and invariant. This lowers
degree by one, so induction expresses the restriction modulo $s$
using $z,f_2,f_4$ and the chosen products. Lifting back to
$\mathcal R$ gives
\[
 D=\sum_{j\le d,b} P_{j,b}(z,f_2,f_4)B_{j,b}(M)+sD',
          \qquad \deg D'=d+1 ,
\]
with integral homogeneous coefficients of weight $d-j$.
Division by $s$ again preserves equivariance by regularity.
Here one can use equivariance under the group scheme throughout.
Its coordinate algebra is flat over $\mathcal O$ by smoothness
of the symplectic group, so both cancellations hold also after
tensoring with it. Smoothness follows as well by lifting symplectic
bases over nilpotent extensions, successively normalizing the
pairings of primitive pairs and passing to their orthogonal
complements.

\emph{Evaluation and integral basis.}
Evaluate at $(s,z,M)=(\delta,c,A)$. Every covariant evaluated
there belongs to the twisted fixed lattice $T$ after extension
to $\mathcal O$. In fact $F'/\sqrt{1+\delta c}$ is a symplectic
element centralizing $A$ after a possible field extension. It
fixes the value, giving the required multiplier power on the
$2m$ slots for $F$ itself. The assertion descends since the
equality holds over a field extension of the fraction field.

In particular, applying the formula to each $B$ modulo $\ell$
shows that the chosen $B_{j,b}(A)$ span the reductions of all
products from the full centralizer. Proposition~\ref{prop:cycpair}
shows that the latter span $T/\ell T$. There are
$\sum_j q_{m,j}=\binom{2m}m^2$ chosen products, exactly the rank
of $T$, so they are an integral basis. Let $T'$ be their span
after multiplying each by $\delta^j$. We have
$\delta^{3m}T\subseteq T'$. For a general homogeneous covariant
$D$ of weight $d$ the displayed formula gives
\[
    \delta^d D(\delta,c,A)
          \equiv \delta^{d+1}D'(\delta,c,A)\pmod {T'} .
\]
For $d\ge3m$ the left side belongs to $T'$ already. Descending
induction now proves the same containment for every $d\ge0$.
Taking $D=B$ proves that every graph product lies in $T'$.
The converse follows because the chosen weighted tensors are
themselves graph products in the binomial basis. This proves
the formula over $\mathcal O$ and therefore over $\Z_\ell$
by invariance of the Smith valuations. At degree $3m$ the only
product up to scale is $e_0^{\otimes 2m}$, so $q_{m,3m}=1$.
The assertion for products follows from the lattice intersection
calculation in Theorem~\ref{aux:finite}.
\label{idx:en105}\end{proof}

For example, on four middle slots the pivot counts of
Theorem~\ref{aux:finite} must be read in reverse order, since
the exponent index $j$ is six minus the basis degree. Thus
\[
 \begin{array}{c|rrrrrrr}
  j &0&1&2&3&4&5&6\\\hline
  q_{2,j}&3&6&8&9&6&3&1
 \end{array}
 \qquad
 [T:\mathcal G]=\ell^{94a}.
\]
Here $\mathcal G$ is the graph lattice in this summand and
$94=6+16+27+24+15+6$. Its quotient has exponent $\ell^{6a}$,
which need not equal the exponent of the cokernel of the full
cycle class map.

\subsection{Two sets of reduction primes}
We now show that both graph saturation and arbitrarily large graph
indices occur on sets of positive density. The statements concern
the same fixed list, and the primes of reduction may vary.

\begin{cor}[A uniform set at five]\label{cor:dense5}
Assume Hypothesis~\ref{input} at one prime for the fixed list
$\Lambda$. There is a set of reduction primes of Dirichlet
density $1/2$ for which integral Tate at $\ell=5$ holds on every
product of powers of this list over every finite extension.
\end{cor}
\begin{proof}\label{proof:loc23}\phantomsection\label{idx:st106}
Exclude the finitely many primes dividing five, a denominator or
a nonzero $t^5-1$, and any remaining bad primes. We give the
short count behind the congruence observed by Candelas, de la
Ossa and Rodriguez-Villegas \cite[pp.~37--38]{CdORV}.
For $q=p^r$ write $U_t$ for the open torus hypersurface with
coordinates $x_1,\ldots,x_5$, product one and sum $5t$.
The cyclic permutation of order five acts freely on $U_t(\F_q)$.
A fixed point would have all coordinates equal to $t$ and hence
$t^5=1$ in $\F_q$. By the split trace formula
\cite[Proposition~2.2]{PM},
\[
  \operatorname{tr}(F_t^r)
   =q^3-4q^2+6q-4-\#U_t(\F_q)
   \equiv 1+q+q^2+q^3\pmod5 .
\]
For $1\le r\le4$ the Newton identities involve division only
by units modulo five. It follows that
\[
        f_t(T)\equiv \prod_{j=0}^{3}(T-p^j)\pmod5.
\]
When $p\equiv2,3\pmod5$ the four roots are distinct, simultaneously
for all labels. These two residue classes have total density
$1/2$ by Chebotarev for $\Q(\mu_5)$. Intersecting with the
density-one set of Corollary~\ref{aux:density} preserves this
density. Theorem~\ref{aux:finite} now applies with $5\nmid D_Z$.
\label{idx:en106}\end{proof}

\begin{cor}[Simultaneous prescribed scalar depths]\label{cor:deep}
Fix a nonempty finite set $P$ of coefficient primes. Use
Hypothesis~\ref{input} at every $\ell\in P$ for the fixed list.
There is an integer $a_0\ge2$ such that for every array
$a_{\ell,t}\ge a_0$ a set of good primes $p\notin P$ of positive
Dirichlet density satisfies \eqref{aux:max} and, for every $\ell,t$,
\[
       F_t= I+\ell^{a_{\ell,t}} H_{\ell,t},
       \qquad
       \bar H_{\ell,t}\text{ regular nilpotent}.
\]
For any such prime, over every finite extension the quotient by
the graph lattice summed over codimensions has exponent
\[
           \ell^{\,3\sum_t a_{\ell,t}\lfloor n_t/2\rfloor}
               \qquad(\ell\in P).
\]
\end{cor}
\begin{proof}\label{proof:loc24}\phantomsection\label{idx:st107}
Use the product of the integral Galois representations for
$\ell\in P$. In its compact image take the kernel $K$ of reduction
modulo $\ell^2$ in every component. It is open of finite index.
It equals the product of its projections $K_\ell$. Indeed each
principal congruence group at $\ell$ is pro-$\ell$ by its filtration
by deeper kernels. Modulo any finite tuple of deeper kernels the
image of $K$ is a subgroup of a product of groups of mutually
coprime orders. Its order is divisible by the order of each
projection and consequently by their product. Equality with the
product follows at finite level and then by closedness.

At each $\ell$ the Zariski closure of $K_\ell$ is the full
connected common-multiplier group, by finite index and
Hypothesis~\ref{input}. The topological closure of the subgroup
generated by commutators is compact inside the symplectic
product, and is Zariski dense there. In fact the commutator
morphism applied to a Zariski dense product has image dense
in the image of the morphism, and all such commutators generate
a Zariski dense subgroup of the derived group. Apply van Hoften
\cite[Lemma~3.1.9]{vH} to the semisimple symplectic product.
Thus $K_\ell$ contains a sufficiently deep principal congruence
subgroup of that product in the chosen lattices. Take $a_0$ at
least two and large enough at each of the finitely many primes.

On each unimodular symplectic lattice take the basis with
antidiagonal form used in Theorem~\ref{red:nil}. Its shift $N$
is skew-adjoint and has one Jordan block. The finite exponential
\[
  g_{\ell,t}=\exp(\ell^{a_{\ell,t}}N)
    =I+\ell^{a_{\ell,t}}N+
       \frac{\ell^{2a_{\ell,t}}N^2}{2}+
       \frac{\ell^{3a_{\ell,t}}N^3}{6}
\]
is symplectic since its adjoint is its inverse. For $a_{\ell,t}\ge2$
the last two terms vanish modulo $\ell^{a_{\ell,t}+1}$, also at
two and three. The resulting tuple belongs to $K$. In the finite
quotient at these prescribed levels, its conjugacy class is
nonempty. Chebotarev \cite[Ch.~VII, Theorem~13.4]{Neukirch}
gives a positive-density set of primes with geometric Frobenius
in that class, using the inverse class if expressed in terms of
arithmetic Frobenius. Conjugation preserves the Jordan type.
Apply Corollary~\ref{aux:density} to impose \eqref{aux:max}
without changing the density. The exponent follows from
Theorem~\ref{thm:scalarF}, using $2\lfloor n_t/2\rfloor$ middle
slots at each label and units on the others. Every other
summand has no more pairs at any label.
\label{idx:en107}\end{proof}

Thus for any repeated label there is no bound independent of
the reduction prime for the exponent of the quotient by these
particular graphs. At every prime of Corollary~\ref{cor:deep},
the test of Proposition~\ref{prop:cycpair} nevertheless applies
to the full centralizer. The remaining cycle question there is
precisely whether integral correspondences on the squares supply
the missing pair operators.

\section{Configurations and short Hilbert schemes}\label{aux:conf}
The availability of all powers allows us to remove diagonals or replace coincidences by geometric data recording the collision. For a compactification built by blow-ups the extra classes come from smaller powers and Tate twists. For a Hilbert scheme one must also account for the degree of a generically finite map. On the open configuration space a weight argument replaces both constructions.

Let $S$ be a smooth projective geometrically connected variety of
positive dimension over a number field or over $\C$. Denote the
ordered configuration space by $F(S,n)$, its Fulton--MacPherson
compactification by $S[n]$ and the length $r$ Hilbert scheme by
$S^{[r]}$. The distinctions between these constructions affect
integral statements.

\begin{prop}[Ordered compactifications and short Hilbert schemes]\label{aux:transfer}
Suppose rational Tate surjectivity, respectively the rational Hodge
conjecture, holds in all degrees of $S^k$ for $1\leq k\leq n$.
The same conclusion holds for $S[n]$ and for $S^{[r]}$ when
$r\in\{2,3\}$ and $r\leq n$. For integral Tate surjectivity at
$\ell$ on those powers the ordered compactification inherits
surjectivity, and the cokernel on $S^{[r]}$ is killed by $r!$.
Equivalently, with $C_\ell^j$ as in Corollary~\ref{int:coker}, the integral assertion over any such number field is
\[
 \left(\forall\,1\le k\le n,\ \forall j,\ C^j_\ell(S^k)=0\right)
 \ \Longrightarrow\
 \begin{cases}
 C_\ell^j(S[n])=0,\\
 r!\,C_\ell^j(S^{[r]})=0 \quad(r=2,3,\ r\le n)
 \end{cases}
 \quad\text{for every }j.
\]

Over $\C$ the Lefschetz standard conjecture for $S$ implies the
Lefschetz and numerical equivalence conjectures for these spaces
and all their powers.
\end{prop}
\begin{proof}\label{proof:loc25}\phantomsection\label{idx:st17}
For $S[n]$, \cite[Definition~2.1, \S3 and Theorem~4.2]{aux:Li} gives a finite decomposition of the Chow motive into summands $h(S^k)(-a)$ with $1\le k\le n$ and nonnegative shifts $a$. Here $k$ counts the free point coordinates of a partial diagonal. The coefficient issue matters. In that definition $\operatorname{Corr}^r$ is the ordinary integral Chow group of the product in the prescribed codimension. Rational coefficients in the enlarged category for singular quotients are unnecessary for the ordered compactification. The correspondences for the decomposition use the diagonals, the blow-ups of the building set and Chern classes of the associated bundles, all defined over the given ground field. In particular both the maps and their inverses act on integral cohomology. At a smooth
blow-up with centre $B$ of codimension $c$ the extra summands of
degree $a$ are
\[
 \bigoplus_{i=1}^{c-1} H^{a-2i}(B)(-i).
\]
The maps to the blow-up are pullback from the centre to the
exceptional divisor, multiplication by the $(i-1)$-st power of its
relative hyperplane class and Gysin pushforward. Together with
ordinary pullback they give the integral splitting by the projective
bundle and blow-up formulas. They commute with cycle classes. Induction
gives the assertion, also in a product with any unchanged factors
provided the corresponding initial products satisfy the hypotheses.
For example the inverse on the ordinary pullback summand is proper pushforward. For the exceptional divisor $j:E\to\widetilde S$ with projection $q:E\to B$ and $\xi=c_1(\mathcal O_E(1))$, one has $j^*j_*=-\xi$ by self-intersection. The terms $j_*(\xi^{i-1}q^*v_i)$ restrict to $-\xi^i q^*v_i$, while an ordinary pullback restricts to a term of $\xi$-degree zero. The projective bundle basis has degrees $0,\ldots,c-1$, so these coordinates are separated integrally. More explicitly, let
$\rho:\widetilde S\to S_0$ be the blow-up of a smooth centre
$\iota:B\to S_0$. If $\eta=\rho^*u+\sum_{i=1}^{c-1}
 j_*(\xi^{i-1}q^*v_i)$, the two recovery formulas are
\[
 \rho_*\eta=u,\qquad j^*\eta=q^*\iota^*u-\sum_{i=1}^{c-1}\xi^i q^*v_i.
\]
The first uses $q_*\xi^{i-1}=0$ for $i-1<c-1$. For the second,
the coefficient of $\xi^{c-1}$ is recovered by $q_*$ since
$q_*\xi^{c-1}=1$. Subtract that term, multiply by $\xi$ and
repeat downwards. These are integral cycle operations. If $c=1$
the blow-up is an isomorphism and the sum is empty. Applying the two inverse motivic maps to cohomology commutes with Galois action, twists and cycle classes. Hence every invariant lifts by taking cycles for each shifted coordinate and composing the inverse correspondences. The same argument for rational Hodge classes uses the corresponding shifts of Hodge bidegrees.

For length two use the degree two morphism from the blow-up of $S^2$
along the diagonal \cite[(20)]{aux:BFR}. For length three use the
resolution in \cite[\S4.2, Propositions~4.1--4.2]{aux:SV}. In dimension
at least two first blow up the small diagonal of $S^3$. Next blow
up the disjoint strict transforms of the three pair diagonals, each
isomorphic to $\operatorname{Bl}_{\Delta}(S^2)$. One further centre
is essential. In the first exceptional divisor $\PP(T_S\oplus T_S)$
the collinear pairs have the description
\[
 \PP^1\times\PP(T_S)\longrightarrow\PP(T_S\oplus T_S),
 \qquad ([a:b],[v])\longmapsto[av:bv].
\]
The three pair centres meet this locus along three disjoint Cartier
divisors given by fixing the first coordinate. Indeed setting the
first vector, the second vector or their sum equal to zero cuts out
$a=0$, $b=0$ or $a+b=0$ in the difference coordinates of
\cite[(33)]{aux:SV}. Its strict transform thus has the same description. Scheme-theoretically,
on a chart where one coordinate of $v$ is a unit the pullback
of the centre ideal is respectively $(a)$, $(b)$ or $(a+b)$.
Blowing up an invertible ideal is the identity. This verifies
that the final centre is a product of projective bundles over
$S$, even after taking the three strict transforms.
Blow up this last smooth centre. The resulting map to $S^{[3]}$
contracts divisors and is proper generically finite of degree six,
as seen by ordering three distinct points. The construction descends
over the ground field since the centres and the rational map on
the dense open are defined there and extension to a morphism can be
checked after base change. For curves the Hilbert scheme is the
symmetric power and the ordering map already suffices.

For the smoothness needed in the degree argument, one can also check the short Hilbert schemes locally. Let $d=\dim S$. A length $r\le3$ local scheme has either embedding dimension one (or length one), or length three with square-zero maximal ideal of dimension two. In the first case formal coordinates give the ideal $(x_1^r,x_2,\ldots,x_d)$, a complete intersection with tangent dimension $rd$. In the second case the ideal is $(x^2,xy,y^2,x_3,\ldots,x_d)$ in suitable parameters. Indeed lifts of a basis of the maximal ideal extend to regular parameters and the other parameters can be chosen in the kernel. The tangent space is $\operatorname{Hom}(I,\mathcal O/I)$, as follows by taking first-order lifts of the equations modulo the ideal. The two syzygies among the three quadrics force their images to have zero constant term. In fact, if the images of
$x^2,xy,y^2$ are $A,B,C$ in $R=k[x,y]/(x,y)^2$, they must satisfy
\[
 yA-xB=0,\qquad yB-xC=0.
\]
Independence of $x,y$ in $R$ kills all three constants. The
quadratic ideal in the two-variable power series ring has
relations generated by $(y,-x,0)$ and $(0,y,-x)$, as follows by
reducing a relation first modulo $x$ and then modulo $y$.
Adjoining the other regular parameters adds only the relations
with those generators, whose coefficients vanish in $R$.
 Conversely any three elements of the maximal ideal work, since the linear syzygies then vanish and the other generators act by zero. There are $6+3(d-2)=3d$ parameters. For disjoint supports these dimensions add. All such schemes are limits of distinct points. In the first case split the monic polynomial into distinct roots, and in the second use $(x(x-u),xy,y(y-u),x_3,\ldots,x_d)$, free with basis $1,x,y$ over the parameter ring and reduced generically. These formal deformations give embedded families over the complete parameter ring by restriction to the local ring of $S$, since the images of the chosen parameters generate the finite free quotient by Nakayama's lemma. Thus each point lies on the closure of the distinct-point locus of dimension $rd$, and equality with its tangent dimension gives smoothness.

The new centre contributes only shifted cohomology of $S$ by the
projective bundle formula. Thus each source has the required
surjectivity. For either proper dominant morphism $f:T\to S^{[r]}$ the projection formula gives
\[
 f_* f^*\alpha=\alpha\cup f_*1=r!\,\alpha .
\]
Indeed $f_*[T]=r![S^{[r]}]$ by the function field degree and the two smooth varieties have equal dimension. Exceptional divisors do not alter this pushforward. At the
level of correspondences one has
\[
 \Gamma_f\circ{}^t\Gamma_f
     =(f,f)_*[T]=\Delta_*f_*[T]=r!\,\Delta_{S^{[r]}}.
\]
Indeed the intermediate point of $T$ determines both outer
coordinates, and the equations for the two outer graphs are
independent. This identity gives the rational motivic retraction
used below. For a fixed integral class $\alpha$, first obtain a cycle representing $f^*\alpha$ by the result on the source, then push it forward. This kills the cokernel by $r!$ even in the presence of torsion. Over $\Q_\ell$ or $\Q$ divide by $r!$.

Finally, the same correspondences and the retraction $(1/r!)f_*$ put the rational motive of each target in the category generated by powers of $S$ and Tate twists. Over $\C$ every polarization on a power can be handled once the Lefschetz standard conjecture holds for the product polarization, by independence of the polarization for this conjecture. Alternatively, for that polarization the sum of the factor lowering operators is algebraic and the Casimir argument of Proposition~\ref{aux:std} supplies the inverse maps. For another polarization, compose its Lefschetz map with the known inverse to obtain an invertible endomorphism on the lower degree. More precisely, let $L_0,L_1:H^i\to H^{2d-i}$ be the two Lefschetz isomorphisms in dimension $d$ and put $A=L_0^{-1}L_1$. If $\det(T-A)=T^s+\sum_{j=0}^{s-1}a_jT^j$ with $s>0$, then $a_0\ne0$ and
\[
 L_1^{-1}=-a_0^{-1}\left(A^{s-1}+\sum_{j=1}^{s-1}a_jA^{j-1}\right)L_0^{-1}.
\]
All terms are algebraic by composition, using the degree projector as identity on $H^i$. For a zero cohomology group the zero correspondence suffices. K\"unneth projectors for this argument follow from the grading operator $[e,f]$. Thus the Lefschetz conjecture holds on all powers of $S$, and the primitive intersection argument of Proposition~\ref{aux:std} gives equality of the two equivalences there. Apply \cite[Lemma~4.2]{aux:Ara} to obtain both statements on the motivated varieties and their powers.
\label{idx:en17}\end{proof}

For a mirror product, the input required on projective powers is now supplied by Theorem~\ref{int:main}. Passing to the open subset introduces a further issue. An invariant in a quotient representation need not lift to an invariant in the original one. Here purity isolates the image of restriction and reductivity splits the relevant quotient on the projective side.
\begin{cor}[Open and compact configurations of mirror products]\label{aux:open}
For $X$ a nonempty product of the rational mirrors of
Theorem~\ref{int:main}, with the same assumptions, integral Tate
surjectivity passes to $X[n]$ at every prime covered there, and to
$X^{[2]}$ and $X^{[3]}$ away from the primes dividing $2$ and $6$
respectively. The rational Tate conclusions persist under products and finite iterations of these operations. Let $U\subset X^n$ be obtained by deleting any collection of pair diagonals, in particular $U=F(X,n)$ when all are deleted. For every $j$ the composite
\[
 \CH^j(X_K^n)\otimes\Q_\ell
    \xrightarrow{\ \mathrm{cl}_\ell\ }
 H^{2j}(X_{\overline K}^n,\Q_\ell(j))^{G_K}
    \xrightarrow{\ \mathrm{res}\ }
 H^{2j}(U_{\overline K},\Q_\ell(j))^{G_K}
\]
is onto.
Rational Tate surjectivity also
holds on the unordered configuration space.
\end{cor}
\begin{proof}\label{proof:loc26}\phantomsection\label{idx:st18}
Proposition~\ref{aux:transfer} gives the compact assertions. Tensoring the motivic retractions in its proof and composing them on a finite iteration reduces the rational assertions to finitely many powers of $X$.

Here is the argument for the full open space. For a finite simple graph $G$ on $m$ vertices let $U_G\subset X^m$ be obtained by deleting the diagonals for its edges. The complete graph gives the ordered configuration. Write $c=\dim X>0$ and $H^i$ for geometric $\Q_\ell$-cohomology. We show that, at any chosen arithmetic place of good reduction for $X$ away from $\ell$ with residue cardinality $q$, eigenvalues of a lift of geometric Frobenius on $H^i(U_G)$ have complex absolute values at least $q^{i/2}$, and those on
\[
 H^i(U_G)/\operatorname{im}\bigl(H^i(X^m)\to H^i(U_G)\bigr)
\]
have absolute values at least $q^{(i+1)/2}$. The claims concern algebraic eigenvalues in every complex embedding. We need no semisimplicity on the open space.

Induct on the number of edges. The empty graph case is smooth proper base change and purity for $X^m$. For an edge $e$, the new deleted diagonal inside $U_{G-e}$ is the smooth closed subvariety $U_{G/e}$, identifying the two endpoints and removing duplicate edges. Its codimension is $c$. The Gysin sequence \cite[\S16]{LEC} gives
\[
 H^i(U_{G-e})\longrightarrow H^i(U_G)
 \longrightarrow H^{i-2c+1}(U_{G/e})(-c).
\]
The last term is zero in negative cohomological degree. Otherwise the inductive bound there is $q^{(i-2c+1)/2}q^c=q^{(i+1)/2}$. The image of the first term is a quotient of it and, modulo the image from $X^m$, a quotient of its corresponding quotient by projective cohomology. Exactness and multiplicativity of characteristic polynomials in a filtration give both bounds. In detail set
$A_G^i=\operatorname{im}(H^i(X^m)\to H^i(U_G))$ and let $J$ be
the image of the first arrow in the Gysin segment. Then
\[
 \begin{gathered}
 A_G^i\subseteq J\subseteq H^i(U_G),\qquad
 H^i(U_{G-e})/A_{G-e}^i\twoheadrightarrow J/A_G^i,\\
 H^i(U_G)/J\hookrightarrow H^{i-2c+1}(U_{G/e})(-c).
 \end{gathered}
\]
The first inclusion and the surjection use the factorization of
restriction through $U_{G-e}$. Thus the two successive quotients
above $A_G^i$ have the stronger bound, whereas $A_G^i$ itself
is a quotient of a pure representation of weight $i$. All maps are Galois equivariant, so the induction works with a single lift of Frobenius throughout.

For $i=2j$, twisting the quotient by $j$ makes its eigenvalues have absolute values at least $q^{1/2}>1$. Thus all Galois invariants belong to the image from $X^m$. The source with its twist is semisimple. Indeed the joint group including the Tate character is reductive, since it lies over the common-multiplier group of Proposition~\ref{ext:aux} with finite kernel given by the equation $\chi_\ell^{-3}=\nu$. The even pieces are Tate, and tensor products are semisimple for a reductive group in characteristic zero. Consequently the surjection onto the image has a Galois-equivariant section. Every fixed class therefore lifts to a fixed class of $X^m$, represented by cycles over $K$ by Theorem~\ref{int:main}. Restricting the cycles proves the assertion. They also extend to $X[n]$ by pullback along the natural map to $X^n$. This proof gives no integral splitting for the open space.
In representation-theoretic terms, set $V=H^{2j}(X^m)(j)$ and $A=A_G^{2j}(j)$. The two steps establish respectively
\[
 H^{2j}(U_G)(j)^{G_K}=A^{G_K},\qquad
           V^{G_K}\twoheadrightarrow A^{G_K}.
\]
The eigenvalue estimate gives the first equality even when the quotient is nonsemisimple. The second arrow uses the splitting of the source and cannot be inferred from the eigenvalue estimate alone.
For the unordered space let $q:F(X,n)\to F(X,n)/\mathfrak S_n$
be the finite \'etale quotient of degree $n!$. If $\alpha$ is
fixed and $q^*\alpha=\mathrm{cl}(z)$ over $K$, then
\[
 \alpha=(n!)^{-1}q_* q^*\alpha
       =\mathrm{cl}\big((n!)^{-1}q_*z\big).
\]
This last step uses rational coefficients, including at primes
dividing $n!$.
\label{idx:en18}\end{proof}

\section{Integral topology of the intermediate diagonal quotients}\label{bk:sec}

There is a useful check on the scope of the torsion argument in
Section~\ref{int:section}. We carry it out for the full interval between
the original and its mirror. Our input consists of the two different
skeleta in \cite[Corollaries~1.9 and 3.9]{BK}. For comparison, the
Hodge pairs also occur in the quotient calculations of
\cite[pp.~43--46]{BGquot}. We include the counts to make the change
of lattice explicit.

Write $D_t=\{\sum_{i=1}^5x_i^5=5t\prod_{i=1}^5x_i\}$ over $\C$,
$t^5\ne1$, and set
\[
 H=\ker\left(\F_5^5\xrightarrow{\ \sum\ }\F_5\right)/
        \langle{\bf1}\rangle,\qquad
 D_t\longrightarrow D_t/J\longleftarrow X_{J,t}\qquad(J\le H).
\]
Here $h$ acts by $x_i\mapsto\zeta_5^{h_i}x_i$ and $X_{J,t}$ denotes
the smooth proper transform for a projective maximal crepant toric
subdivision. The dot product on the sum-zero hyperplane has radical
$\langle{\bf1}\rangle$, so orthogonals in $H$ are unambiguous. Use
$L_A,L_B,L_F$ for lines represented up to permutation by
$(1,-1,0,0,0)$, $(1,1,-1,-1,0)$, $(0,1,2,3,4)$, respectively.

\begin{prop}[The two skeleta and the eight types]\label{bk:types}
In the table, $n$ counts actual subgroups, $e$ and $f$ count interior
lattice points of edges and triangles in total, and $c$ is the
codimension-two correction to $h^{1,1}$. The last two columns give
$\pi_1(X_{J,t})$ and $H^3(X_{J,t},\Z)_{\rm tors}$, with $C_5=\Z/5$.
\begin{center}
\begin{tabular}{@{}lrrrrrrcc@{}}
\toprule
$J$&$n$&$e$&$f$&$c$&$h^{1,1}$&$h^{2,1}$&$\pi_1$&$H^3_{\rm tors}$\\
\midrule
$0$&1&0&0&0&1&101&0&0\\
$L_A$&10&4&0&0&5&49&0&0\\
$L_B$&15&0&4&16&21&17&0&0\\
$L_F$&6&0&0&0&1&21&$C_5$&0\\
$L_A^\perp$&10&12&12&24&49&5&0&0\\
$L_B^\perp$&15&8&8&0&17&21&0&0\\
$L_F^\perp$&6&0&20&0&21&1&0&$C_5$\\
$H$&1&40&60&0&101&1&0&0\\
\bottomrule
\end{tabular}
\end{center}
The counts include every subgroup, since $1+31+31+1=64$. In particular
\[
 H^3(X_{J,t},\Z)\simeq\Z^{\,2+2h^{2,1}}\oplus
     \begin{cases}
       C_5&J\text{ of type }L_F^\perp,\\
       0&\text{otherwise}.
     \end{cases}
\] The endpoints
both have torsion-free cohomology, whereas the six planes of type
$L_F^\perp$ have middle torsion.
\end{prop}

\begin{proof}\label{proof:loc27}\phantomsection\label{idx:st19}
\emph{Step 1. The polytope data and the quotient.}
Put $N_0=\Z^5/\Z{\bf1}$, write $v_i$ for the classes of the standard
basis and let $N_J$ be the inverse image of $J$ under
$\tfrac15N_0\to N_0/5N_0$ given by multiplication by five followed
by reduction. A character $u\in M_0=\{u\in\Z^5:\sum u_i=0\}$ descends
precisely when $u\cdot h=0\bmod 5$ for every $h\in J$. This describes
$M_J=N_J^\vee$. On each invariant affine chart taking invariants
retains exactly those monomials. Hence the toric quotient has the
same real fan, now in $N_J$. Put
\[
 P=\operatorname{conv}(v_1,\ldots,v_5),\qquad
 m_i=5e_i-{\bf1},\qquad
 P^\vee=\operatorname{conv}(m_1,\ldots,m_5).
\]
Indeed $\langle m_i,v_j\rangle=5\delta_{ij}-1$ and $m_i\in M_J$.
Dividing the quintic equation by $\prod x_i$ gives
$\sum_i z^{m_i}-5t=0$ on the torus. This proves reflexivity and identifies
the Newton simplex, also at $t=0$. A proper face polynomial has
affinely independent exponents. Its value and its logarithmic
derivatives cannot all vanish, since their coefficient matrix has
columns $(1,m_i)$ of full column rank on that face. For the full
polynomial the only relation among all $m_i$ has equal coefficients,
so a critical zero would have $z^{m_i}=t$ for all $i$, forcing $t^5=1$.
This gives nondegeneracy. The dimension-four ambient case of
\cite[Corollary~4.2.3]{Batyrev} gives a smooth crepant proper transform.
The linear map $v_i\mapsto m_i$ sends the class of $a/5$ to
$a-(\sum a_i){\bf1}/5$. It identifies $N_{J^\perp}$ with $M_J$:
the displayed image is integral exactly when $\sum a_i=0\bmod5$,
and descent is then precisely orthogonality to $J$. Conversely use
$a=u$ for any $u\in M_J$. Thus the polar calculation replaces $J$
by $J^\perp$.

\emph{Step 2. The lattice points and their images.}
Write a point of $P$ as $\sum_i\lambda_i v_i$ with nonnegative
coefficients of sum one. For a point in $N_J$ the numbers
$b_i=5\lambda_i=1+\langle m_i,\sum_j\lambda_jv_j\rangle$
are integers. Conversely the complete test is
\begin{equation}\label{bk:b}
 b_i\in\Z_{\ge0},\quad \sum_i b_i=5,\quad [b\bmod5]\in J.
\end{equation}
Its image in $N_J/N_0$ is $[b]$, and the minimal face has dimension
$\#\{i:b_i>0\}-1$. The vertices generate $N_0$. Denote by $L_s$
the lattice generated by solutions supported on at most $s$ indices,
viewed as points in $N_J$. Put $J_s=L_s/N_0$. For edges we obtain
\[
 J_2=\sum_{i<j}\bigl(J\cap\langle e_i-e_j\rangle\bigr).
\]
For triangles $J_3$ is spanned by elements of $J$ having two equal
coordinates. In fact subtract a repeated coordinate, then lift all
residues to $[0,4]$. At most three are positive. Unless the class
vanishes, their sum is $5$ or $10$. In the latter case there are
three positive entries and negation gives sum $15-10=5$. The
reverse inclusion follows from the two zero coordinates in
\eqref{bk:b}.

\emph{Step 3. The two topological quotients.}
Apply \cite[Corollaries~1.9 and 3.9]{BK} to the smooth projective
model above. The ambient polytope has dimension four. Faces of
codimension greater than one and greater than two give $L_3$ and
$L_2$, respectively. The result is
\begin{align}
 \pi_1(X_{J,t})&=N_J/L_3=J/J_3,\label{bk:pi}\\
 \operatorname{Br}(X_{J,t})&\simeq
 \operatorname{Hom}\left(\frac{\bigwedge^2 N_J}{N_J\wedge L_2},
                             \Q/\Z\right)
 \simeq\operatorname{Hom}\left(\bigwedge^2(J/J_2),\Q/\Z\right).
 \label{bk:br}
\end{align}
For the last step an alternating map descends precisely when it
vanishes with one input in $L_2$. For groups killed by five this
exterior power is the one over $\F_5$. The exponential sequence,
$H^2(\mathcal O)=0$ and the torsion-freeness of $H^3(\mathcal O)$
identify the cohomological Brauer group with the middle integral
torsion, as in \cite[Corollary~3.2]{BK}. The only possible torsion in $H^2$
is $\operatorname{Ext}^1(H_1,\Z)$ by universal coefficients.
Together with Poincar\'e duality this controls the other degrees.

\emph{Step 4. Classifying the lines and planes.}
Four equal coordinates force the fifth to be equal too. With
exactly three equal coordinates translate them to zero, giving type
$L_A$. If a value occurs twice, translate it to zero. Three distinct
nonzero residues cannot sum to zero, since omitting one of
$1,2,3,4$ gives a nonzero sum. Thus, in the remaining repeated case
the vector has form $(0,0,a,a,-2a)$, equivalent after translation
and scaling to type $L_B$. There are $\binom52=10$ choices for $L_A$,
$5\cdot3=15$ for $L_B$ (the singleton and an unordered pairing),
and $5!/(5\cdot4)=6$ for $L_F$ by the free affine action on distinct
entries. This accounts for $(5^3-1)/4=31$ lines.
On a plane the restrictions of $h_i-h_j$ span its dual, as their
common kernel in $H$ is zero. The kernels of two independent
restrictions therefore span that plane. Hence $J_3=J$ in dimension
two, and also in dimension three by the coordinate differences.
For $J=L^\perp$ an edge direction is present exactly when the two
coordinates on $L$ agree. This gives $3,2,0$ edge lines in planes
of types $L_A^\perp,L_B^\perp,L_F^\perp$. Thus $J/J_2$ has dimension
two only for $L_F^\perp$, and at most one otherwise. For $H$ the
edge differences span. In particular, if $d_i=\dim_{\F_5}(J/J_i)$ for $i=2,3$, the orders are
\[
 |\pi_1(X_{J,t})|=5^{d_3},\qquad
 |H^3(X_{J,t},\Z)_{\rm tors}|=5^{\binom{d_2}{2}}.
\]
For a line $J$, the second order is always one, while $d_3=1$ exactly when every nonzero vector has five distinct entries. For every plane $d_3=0$, and $d_2=2$ precisely in the absence of edge directions. This explains why the two nontrivial groups occur in different rows.
Equations \eqref{bk:pi}--\eqref{bk:br}
give both group columns.

\emph{Step 5. Checking the correction terms.}
Let $f_{ij}$ count solutions of \eqref{bk:b} whose zero set is
exactly $\{i,j\}$. Each admitted edge contributes four interior
points. A triangle has positive entries permuting $(3,1,1)$ or
$(2,2,1)$, thus six candidates. The dual edge has four interior
points if $e_i-e_j\in J^\perp$ and none otherwise. The unique
interior point of $P$ is the origin. After removing facet interiors,
\cite[Corollary~4.5.1]{Batyrev} becomes
\begin{align*}
 e&=4\#\{i<j:e_i-e_j\in J\},\qquad f=\sum_{i<j}f_{ij},\\
 c&=4\sum_{i<j:\ e_i-e_j\in J^\perp} f_{ij},\\
 h^{1,1}&=(1+5+e+f)-5+c,\qquad h^{2,1}(J)=h^{1,1}(J^\perp).
\end{align*}
Every candidate on a triangle is of type $L_B$. On a fixed $L_B$
line either repeated pair can occupy the two zeros, and for each
choice precisely two scales work, giving $f=4$ and $c=16$.
For $L_A^\perp$ require $b_1=b_2$. Their common value $0,1,2$
gives $6,3,3$ possibilities, and only the first six contribute to
$c/4$. For $L_B^\perp$ use $b_1+b_2=b_3+b_4\bmod5$. On three
positive coordinates neither pair can sum to five. Equal pair
sums must be one or two, with $b_5$ equal to three or one,
respectively. This gives $2\cdot2\cdot2=8$ choices. Finally each
of the $10\cdot6$ candidates lies in six planes, since the planes
through a fixed line correspond to lines of a two-dimensional
quotient. By permutation symmetry $f$ is constant on each type,
so $6f(L_F^\perp)=360-10\cdot12-15\cdot8=120$. This proves all
entries. The free rank follows from $h^{3,0}=h^{0,3}=1$ and
Hodge symmetry.
\label{idx:en19}\end{proof}

The group called $B$ in Proposition~\ref{aux:chow} is precisely a
plane of type $L_F^\perp$ here. Its graph average acts on $D_t$.
The entire integral middle cohomology of the resolution cannot be
identified with this free summand. For $L_F^\perp$ we also have
$H^4(X_{J,t},\Z)_{\rm tors}\simeq C_5$. Indeed universal coefficients
identify the middle torsion with $\operatorname{Ext}^1(H_2,\Z)$,
and Poincar\'e duality identifies $H_2$ with $H^4$.

The torsion of an intermediate quotient prevents us from applying the free-lattice argument on all its powers. For the individual threefold there is another route. An integral result on degree-four classes applies directly and includes the torsion computed above. A descent argument then treats all coefficient primes with a single field extension.
\begin{cor}[One threefold, including torsion]\label{bk:pot}
For every $J$ and every smooth complex parameter, all even integral
classes on $X_{J,t}$ are algebraic. For a model over a number field $K$
there is a finite extension $K'/K$ over which cycles generate all
geometric even cohomology with Tate twists at every coefficient prime,
simultaneously. Integral Tate holds for this threefold over every
finite extension of $K'$. Over $K$ the cokernel in Galois invariants is killed by $[K':K]$. More precisely, let $M_\ell^j=H^{2j}_{\mathrm{\acute et}}(X_{J,t,\overline K},\Z_\ell(j))$ and $A_\ell^j(L)$ be the image of cycles over $L$ with $\Z_\ell$ coefficients. For each $0\le j\le3$,
\[
 A_\ell^j(K')=M_\ell^j,\qquad
 [K':K]\,(M_\ell^j)^{G_K}\subseteq A_\ell^j(K)\subseteq(M_\ell^j)^{G_K}.
\]
\end{cor}
\begin{proof}\label{proof:loc28}\phantomsection\label{idx:st20}
Write $X=X_{J,t}$. We have $K_X\simeq\mathcal O_X$ and
$H^1(\mathcal O_X)=H^2(\mathcal O_X)=0$ by the toric Calabi--Yau
construction \cite[\S4.2]{Batyrev}. The exponential sequence gives
$\operatorname{Pic}(X)\simeq H^2(X,\Z)$. By duality $H^4(X,\C)$
has type $(2,2)$. Every integral degree-four class, including torsion,
is a Hodge class. Apply \cite[Theorem~2]{aux:Vo}, whose hypotheses
here are smooth projectivity, dimension three, trivial canonical
bundle and $H^2(\mathcal O_X)=0$. The classes of the variety and
of a closed complex point handle the extreme degrees.

Fix $\overline K\hookrightarrow\C$ and take finitely many cycle
representatives generating these integral groups as abelian groups.
For each irreducible summand consider its point on the projective
Hilbert scheme. The irreducible components over $\overline K$ remain
irreducible over $\C$. Choose an $\overline K$-point on a component
containing the given point after base change. The two fibres have
the same integral cycle class. Indeed connect the points in the
reduced projective component by a chain of integral curves and
normalize each curve. On each smooth connected base curve $C$
the relative cycle on $X\times C$ restricts to the fibre cycle
by flatness, and the inclusions $X\to X\times C$ at complex points
are homotopic. This argument preserves torsion. Descend the finitely
many substituted cycles to a common finite extension $K'$. Integral
Betti--\'etale comparison with cycle classes, first modulo $\ell^a$
and then in the inverse limit, gives
\[
 \CH^j(X_{K'})\otimes\Z_\ell\twoheadrightarrow
 H^{2j}_{\mathrm{\acute et}}(X_{\overline K},\Z_\ell(j))
 \qquad(0\le j\le3).
\]
Here finite generation of the Betti groups makes the integral
comparison their $\Z_\ell$-base change. To see the torsion explicitly, if a cyclic summand is $\Z/m$, its contribution to the base change is $\Z_\ell/m\Z_\ell$, with generator the image of the original generator. Hence generators over $\Z$ reach the entire $\ell$-primary summand even when $\ell=5$. The same cycles work over every finite extension of $K'$. For $\alpha$ fixed by
$G_K$ choose a lift over $K'$ and push it down. Its class is
$\sum_{\sigma:K'\hookrightarrow\overline K\,/K}\sigma\alpha
=[K':K]\alpha$, as asserted.
\label{idx:en20}\end{proof}

The extension depends on the fibre and the chosen cycles. This
single-factor argument gives no claim on integral Tate for mixed
powers or on the minimal extension of definition.

\section{Conclusion and limits}
For products of the split mirrors at nonzero smooth rational parameters, Hypothesis~\ref{input} identifies the fixed subspace. The two unitriangular minors then settle the integral cycle question at every prime. The elementary divisors in \eqref{int:smith-series} measure a different obstruction, namely the failure to extract all coordinates by intersecting with classes from the same ring. The presentation concerns the cohomological image. Relations modulo rational equivalence require further information.

For a product with a fixed auxiliary variety the integral comparison uses torsion-freeness and separation of the mirror factors. With the additional period orbit input, Theorem~\ref{intro:D} identifies the whole integral Hodge lattice, including a transfer assertion for auxiliary varieties with arbitrary complex moduli. The denominator $25$ on an original quintic concerns one specific projector and does not decide integral Tate for powers of that quintic.

At a good reduction satisfying \eqref{aux:max}, the graph calculation gives sufficient local criteria and explicit annihilators. At any coefficient prime different from the residue characteristic, cyclicity on every repeated label suffices in all powers, even at a prime dividing a discriminant. For fixed multiplicities the exact rational graph test of Proposition~\ref{prop:bounded} suffices. When the full pair algebra has a cyclic generator after reduction, Proposition~\ref{prop:cycpair} reduces integral surjectivity to the repeated squares. The argument in characteristic two uses the reduced nilpotent cone and the graded dimensions of its covariants. Even if the graph lattice has positive index, additional correspondences could reduce or remove it. Thus an index for these graphs alone gives no counterexample to integral Tate.
\section{Code and reproducibility}\label{sec:code}
The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions.

The scripts \texttt{toric.py} (standard-library version) and
\texttt{gram.py} run with Python~3. The former builds $350$ rows,
checks all character relations, selects $101$ pivots and verifies
the inverse written to \texttt{toric.json}. Its test for a third
vertex combines adjacency with the joint support condition of
\eqref{toric:cell}. Independently one may count the face incidences
from the rows. There are $300$ edges with two opposite vertices and
$50$ with three, giving $(300\cdot2+50\cdot3)/3=250$ triangles. The latter uses exact determinant arithmetic on zero through eight middle slots. For four slots the determinant has absolute value $2^7 5^2$, for six it is $2^{42}3^4 5^{13}$. For eight slots the $84$ by $84$ basis determinant has absolute value $2^{294}3^{50}5^{83}7^{14}$. These two scripts check signs and examples of the characteristic-zero results. The statements for unbounded multiplicities do not rely on extrapolating from a computation. The powers $5^2$ and $7^{14}$ agree with the Catalan multiplicities $C_2$ and $C_4$ in \eqref{int:smith-series}.
The array-based version of \texttt{toric.py} enumerates the
$126$ barycentric tuples of \eqref{bk:b} in all $64$ subgroups.
The NumPy and CuPy outputs agree on the entire table. The proof of
Proposition~\ref{bk:types} does not require the enumeration.

The supplementary unit-pivot certificate verifies the unit-pivot table in Theorem~\ref{aux:finite}. Every column of a tensor is indexed by its word $i_0,\ldots,i_{2m-1}$ encoded as $\sum_j 4^j i_j$. The dictionary \texttt{B} stores rows with distinct largest nonzero column and pivot one. Each subtraction strictly decreases that column. A candidate with a new leading coefficient different from $\pm1$ is discarded. We need only a lower bound, so such a discard is harmless. Every accepted row is an integral combination of the input rows in the same degree. This proves that the recorded counts certify independence over every field without modular sampling.
The complete verification program is \texttt{unit\_pivots.py} in the computational supplement \cite{ZenodoCode}.

The ten-slot calculation in characteristic two uses \texttt{two.py}, which requires only the Python standard library. Each bit records the coefficient of one word. The leading nonzero bit determines the pivot of a row and bitwise exclusive or performs elimination. No reduction from an odd field is used.

The program \texttt{Replication/wm\_tensor.c} recomputes the matching ranks directly from the antidiagonal tensors. It includes binary tests in dimensions four, six and eight. The program \texttt{Replication/verify.py} checks the full recorded degree profiles. These finite tests play no role in the proof for arbitrary tensor degree.

As a check on Theorem~\ref{red:nil} in dimension four, the files \texttt{rank5.c} and \texttt{rank5\_s5.c} in the directory \texttt{Independent} give ranks $4,36,400,4900,63504$ over $\F_5$. The code uses polynomials. With $e_i$ in slot $u$ represented by $z_u^i/i!$, the tensor $T_d$ becomes $(z_v-z_u)^d/d!$. The factorials are units since $d\le3$. The proof above does not make this substitution in characteristic three.

\subsection*{A separate check of the graph elementary divisors}
A separate supplementary certificate tests Theorem~\ref{thm:scalarF} with
four slots on rational symplectic similitudes. They are formal
matrix examples, with no claim that they occur as Frobenius
operators of varieties. Set $a=2$, $x=1+7\ell^3$, $y=1+11\ell^3$,
and take the shift $N$ of Theorem~\ref{red:nil}. We use
\[
 F=\operatorname{diag}(x,y,p^3/y,p^3/x)\exp(\ell^2N),
 \qquad (\ell,p)=(2,17),(3,109),(5,251).
\]
Each $p$ is $1$ modulo $\ell^3$, so $F\equiv I+\ell^2N$
modulo $\ell^3$. Its triangular diagonal gives the spectrum.
The respective pairs $(x,y)$ are $(57,89),(190,298),(876,1376)$.
They contain distinct prime factors $19,89$ in the first case,
$19,149$ in the second and $73,43$ in the third, each dividing
only its indicated entry and different from $p$. Hence the
balanced word test holds.

The $48$ rows are obtained directly from the four powers of $F$
and the three matchings. The columns are the $256$ basis words.
Up to a common sign on each matching the edge entries are
$(-1)^i(F^b)_{j,3-i}$, obtained by applying $1\otimes F^b$
to $T_3$. At each step a nonzero entry of smallest valuation is a
divisor of all remaining entries over $\Z_\ell$. After clearing
its column, clearing its row by column operations changes no
other row. Thus the row can simply be removed and the cleared
column retained with zero entries. These operations compute the
nonzero Smith factors in the ambient free module, hence those in
the saturated fixed lattice. Each run yields rank $36$, the seven
multiplicities $3,6,8,9,6,3,1$ and total valuation $188$.
The complete verification program is \texttt{graph\_elementary\_divisors.py} in the computational supplement \cite{ZenodoCode}.

\section*{Provenance statement}
A colleague proposed the single-block matching problem and supplied independent low-degree computations. The argument with invariant covariants and the Koszul resolution was developed in the subsequent revision with OpenAI assistance. 
The same exchange contributed questions about auxiliary factors and ideas for the geometric applications, with disclosed assistance from Claude. OpenAI assistance was used to develop and check arguments, search for relevant literature, prepare computational checks and revise the exposition. The joint arithmetic monodromy theorem is used as stated by Pineda Montoya \cite[Theorem~A]{PM}. The Hodge applications use the indicated OpenAI preprints as external results. Their proofs have not been independently verified here. The author is responsible for the mathematical statements and attribution.


\begin{thebibliography}{99}
\raggedright
\bibitem{PM} S.~Pineda Montoya, \emph{Simultaneous arithmetic monodromy and Tate classes for rational mirror quintics}, HexagonMath preprint, \href{https://hexagonmath.org/pdf/2612.02079v1}{2612.02079v1} (2026).

\bibitem{Orbit} OpenAI, \emph{Monodromy and algebraic relations among periods},
\href{https://github.com/openai/math/blob/main/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026/paper.pdf}{OpenAI Math Release preprint, 11 December 2026}, Theorem 7.3 and \S8.1.

\bibitem{BK} V.~Batyrev and M.~Kreuzer, \emph{Integral cohomology and mirror symmetry for Calabi--Yau 3-folds}, Mirror Symmetry V (2006), 255--270. \href{https://arxiv.org/abs/math/0505432}{arXiv:math/0505432}. \href{https://doi.org/10.1090/amsip/038/11}{doi:10.1090/amsip/038/11}.

\bibitem{RW} M.~Rubey and B.~W.~Westbury, \emph{Combinatorics of symplectic invariant tensors}, \href{https://arxiv.org/abs/1504.02586}{arXiv:1504.02586}. \href{https://doi.org/10.46298/dmtcs.2508}{doi:10.46298/dmtcs.2508}.

\bibitem{DDH} R.~Dipper, S.~Doty and J.~Hu, \emph{Brauer algebras, symplectic Schur algebras and Schur--Weyl duality}, \href{https://arxiv.org/abs/math/0503545}{arXiv:math/0503545}. \href{https://doi.org/10.1090/s0002-9947-07-04179-7}{doi:10.1090/s0002-9947-07-04179-7}.

\bibitem{CM} B.~Collins and S.~Matsumoto, \emph{On some properties of orthogonal Weingarten functions}, \href{https://arxiv.org/abs/0903.5143}{arXiv:0903.5143}. \href{https://doi.org/10.1063/1.3251304}{doi:10.1063/1.3251304}.

\bibitem{ZJ} P.~Zinn-Justin, \emph{Jucys--Murphy elements and Weingarten matrices}, \href{https://arxiv.org/abs/0907.2719}{arXiv:0907.2719}. \href{https://doi.org/10.1007/s11005-009-0365-9}{doi:10.1007/s11005-009-0365-9}.

\bibitem{Series03} S.~Pineda Montoya, \emph{Tate classes on powers of Dwork quintics and the integral quotient lattice}, companion preprint, 17 December 2026.

\bibitem{Series06} S.~Pineda Montoya, \emph{Hodge groups and Yukawa values for mirror quintics}, companion preprint, 17 December 2026.

\bibitem{Series09} S.~Pineda Montoya, \emph{Effective finite tests for Hodge coniveau and Tate classes on arbitrary products}, companion preprint, 17 December 2026.

\bibitem{LEC} J.~S.~Milne, \href{https://www.jmilne.org/math/CourseNotes/LEC.pdf}{Lectures on \'etale cohomology}, course notes, v.~2.21, 2013.

\bibitem{Hatcher} A.~Hatcher, \href{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}{Algebraic topology}, Cambridge University Press, 2002.

\bibitem{Fulton} W.~Fulton, \emph{Intersection theory}, 2nd ed., Springer, 1998. \href{https://doi.org/10.1007/978-1-4612-1700-8}{doi:10.1007/978-1-4612-1700-8}.

\bibitem{Batyrev} V.~V.~Batyrev, \href{https://arxiv.org/abs/alg-geom/9310003}{Dual polyhedra and mirror symmetry for Calabi--Yau hypersurfaces in toric varieties}, \emph{J. Algebraic Geom.} \textbf{3} (1994), 493--535. \href{https://doi.org/10.1090/jag/1269718}{doi:10.1090/jag/1269718}.

\bibitem{CLS} D.~A.~Cox, J.~B.~Little and H.~K.~Schenck, \emph{Toric varieties}, Graduate Studies in Mathematics \textbf{124}, American Mathematical Society, Providence, RI, 2011.

\bibitem{Etingof} P.~Etingof, \href{https://ocw.mit.edu/courses/18-755-lie-groups-and-lie-algebras-ii-spring-2024/mit18_755_s24_lec_full.pdf}{Lie groups and Lie algebras I and II}, MIT OpenCourseWare, 2024.

\bibitem{IntroRep} P.~Etingof et al., \href{https://math.mit.edu/~etingof/representationtheorybook.pdf}{Introduction to representation theory}, Student Mathematical Library \textbf{59}, American Mathematical Society, 2011, \S5.17. \href{https://doi.org/10.1090/stml/059}{doi:10.1090/stml/059}.

\bibitem{Alg} J.~S.~Milne, \href{https://www.jmilne.org/math/Books/iAG2022.pdf}{Algebraic groups}, online edition, 2022.

\bibitem{Neukirch} J.~Neukirch, \emph{Algebraic number theory}, Grundlehren der mathematischen Wissenschaften \textbf{322}, Springer, 1999. \href{https://doi.org/10.1007/978-3-662-03983-0}{doi:10.1007/978-3-662-03983-0}.

\bibitem{aux:BC} O.~Brinon and B.~Conrad,
\href{https://math.stanford.edu/~conrad/papers/notes.pdf}{CMI Summer School notes on $p$-adic Hodge theory},
\S2.4, especially Proposition~2.4.4 and Theorem~2.4.6.

\bibitem{Scholze} P.~Scholze, \href{https://arxiv.org/abs/1205.3463}{$p$-adic Hodge theory for rigid-analytic varieties}, \emph{Forum Math. Pi} \textbf{1} (2013), e1. \href{https://doi.org/10.1017/fmp.2013.1}{doi:10.1017/fmp.2013.1}.

\bibitem{aux:SK} T.~Shioda and T.~Katsura,
\href{https://doi.org/10.2748/tmj/1178229881}{On Fermat varieties},
\emph{Tohoku Math. J.} \textbf{31} (1979), 97--115.

\bibitem{CMH} OpenAI, \emph{The rational Hodge conjecture for CM abelian varieties},
\href{https://github.com/openai/math/blob/main/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026/paper.pdf}{OpenAI Math Release preprint, 6 October 2026}, \S1.

\bibitem{CMmt} C.-F.~Yu, \emph{A note on the Mumford--Tate conjecture for CM abelian varieties}, \href{https://arxiv.org/abs/1410.7960}{arXiv:1410.7960}.

\bibitem{GH} C.~Voisin, \emph{Hodge theory and complex algebraic geometry}, vols.~I and II, Cambridge University Press, 2002 and 2003. \href{https://doi.org/10.1017/cbo9780511615344}{doi:10.1017/cbo9780511615344}, \href{https://doi.org/10.1017/CBO9780511615177}{doi:10.1017/CBO9780511615177}.

\bibitem{Loo} E.~Looijenga,
\href{https://arxiv.org/abs/1005.1733}{Fermat varieties and the periods of some hypersurfaces},
\emph{Adv. Stud. Pure Math.} \textbf{58} (2010), 47--67. \href{https://doi.org/10.2969/aspm/05810047}{doi:10.2969/aspm/05810047}.

\bibitem{aux:Vo} C.~Voisin,
\href{https://doi.org/10.2969/aspm/04510043}{On integral Hodge classes on uniruled or Calabi--Yau threefolds},
\emph{Adv. Stud. Pure Math.} \textbf{45} (2006), 43--73.
\href{https://webusers.imj-prg.fr/~claire.voisin/Articlesweb/inthodge.pdf}{Author's version}.

\bibitem{Kleiman} S.~L.~Kleiman, \emph{Toward a numerical theory of ampleness}, \emph{Ann. of Math.} \textbf{84} (1966), 293--344. \href{https://doi.org/10.2307/1970447}{doi:10.2307/1970447}.

\bibitem{Stacks} The Stacks Project Authors, \href{https://stacks.math.columbia.edu/tag/0D2S}{Openness of relative ampleness}, Tag 0D2S.

\bibitem{VoHR} C.~Voisin, \href{https://arxiv.org/abs/math/0703523}{Hodge structures on cohomology algebras and geometry}, arXiv:math/0703523. \href{https://doi.org/10.1007/s00208-007-0181-4}{doi:10.1007/s00208-007-0181-4}.

\bibitem{aux:Mil} J.~S.~Milne,
\href{https://arxiv.org/pdf/1907.04143}{On the Tate and standard conjectures over finite fields},
arXiv:1907.04143.

\bibitem{aux:IK} K.~Ito, T.~Ito and T.~Koshikawa,
\href{https://arxiv.org/pdf/2206.10086}{The Hodge standard conjecture for self-products of K3 surfaces},
arXiv:2206.10086. \href{https://doi.org/10.1090/jag/840}{doi:10.1090/jag/840}.

\bibitem{aux:Hui} C.~Y.~Hui,
\href{https://doi.org/10.4171/JEMS/1438}{On the rationality of algebraic monodromy groups of compatible systems},
\emph{J. Eur. Math. Soc.} \textbf{27} (2025), 3447--3495.

\bibitem{LX} L.~Luo and H.~Xiao, \emph{Vust's theorem and higher level Schur--Weyl duality for types B, C and D}, \href{https://arxiv.org/abs/1601.02119}{arXiv:1601.02119}. \href{https://doi.org/10.1016/j.jpaa.2017.04.006}{doi:10.1016/j.jpaa.2017.04.006}.

\bibitem{MQ} M.~Moakher and J.~Quast, \emph{Symplectic determinant laws and invariant theory}, J. Inst. Math. Jussieu \textbf{25} (2026), 2853--2918. \href{https://doi.org/10.1017/S1474748026101881}{doi:10.1017/S1474748026101881}.

\bibitem{Jan} J.~C.~Jantzen, \emph{Representations of Algebraic Groups}, second ed., Mathematical Surveys and Monographs 107, American Mathematical Society, 2003. \href{https://doi.org/10.1090/surv/107}{doi:10.1090/surv/107}.

\bibitem{ABW} K.~Akin, D.~A.~Buchsbaum and J.~Weyman, \emph{Schur functors and Schur complexes}, Adv. Math. \textbf{44} (1982), 207--278. \href{https://doi.org/10.1016/0001-8708(82)90039-1}{doi:10.1016/0001-8708(82)90039-1}.

\bibitem{CdORV} P.~Candelas, X.~de la Ossa and F.~Rodriguez-Villegas, \emph{Calabi--Yau manifolds over finite fields, II},
\href{https://arxiv.org/abs/hep-th/0402133}{arXiv:hep-th/0402133}.

\bibitem{vH} P.~van Hoften, \emph{On the ordinary Hecke orbit conjecture}, Algebra Number Theory \textbf{18} (2024), no.~5,
\href{https://doi.org/10.2140/ant.2024.18.847}{doi:10.2140/ant.2024.18.847}, Lemma 3.1.9.

\bibitem{aux:Li} L.~Li,
\href{https://doi.org/10.1307/mmj/1250169077}{Chow motive of Fulton--MacPherson configuration spaces and wonderful compactifications},
\emph{Michigan Math. J.} \textbf{58} (2009), 565--598.
\href{https://arxiv.org/pdf/math/0611459}{Preprint}.
\pagebreak[4]

\bibitem{aux:BFR} P.~Belmans, L.~Fu and T.~Raedschelders,
\href{https://doi.org/10.1007/s00029-019-0482-y}{Hilbert squares: derived categories and deformations},
\emph{Selecta Math. (N.S.)} \textbf{25} (2019), Paper 37.

\bibitem{aux:SV} M.~Shen and C.~Vial,
\href{https://doi.org/10.1017/fms.2016.25}{The motive of the Hilbert cube $X^{[3]}$},
\emph{Forum Math. Sigma} \textbf{4} (2016), e30.
\href{https://arxiv.org/pdf/1503.00876}{Preprint}.

\bibitem{aux:Ara} D.~Arapura,
\href{https://arxiv.org/pdf/math/0501348}{Motivation for Hodge cycles},
arXiv:math/0501348. \href{https://doi.org/10.1016/j.aim.2006.01.005}{doi:10.1016/j.aim.2006.01.005}.

\bibitem{BGquot} G.~Bini and A.~Garbagnati, \href{https://arxiv.org/abs/1207.7175}{\emph{Quotients of the Dwork pencil}}, arXiv:1207.7175, \S5. \href{https://doi.org/10.1016/j.geomphys.2013.10.001}{doi:10.1016/j.geomphys.2013.10.001}.

\bibitem{ZenodoCode} S.~Pineda Montoya, \emph{Algebraic cycles on products, Dwork quintics and finite tensor tests: computational supplement}, 2026, separate archive. Proposed Zenodo DOI: \href{https://doi.org/10.5281/zenodo.25302368}{10.5281/zenodo.25302368} (deposit of this version not verified).
\end{thebibliography}
\end{document}